\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={All-Points Return Times Can Fail Under Strict Ergodicity and Weak Mixing},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[All-points return times and commuting ergodic averages]{All-Points Return Times Can Fail Under Strict Ergodicity and Weak Mixing}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25839156}{December 31, 2026, 16:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HDGNX.XDJZZ}{mathpreprints.org/HDGNX.XDJZZ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Whether the multiple ergodic averages $N^{-1}\sum_{n=1}^N f_1(T_1^n x)\cdots f_k(T_k^n x)$ converge almost everywhere for all $k\ge3$ commuting invertible measure-preserving transformations and bounded functions remains open. This paper establishes structural obstructions, sharp return-time counterexamples, stationary word-relation criteria, and spectral and return-density tests governing a potential failure. First, on hyperplane-independent sign fields of dimension $k\ge3$, we determine the complete Gram structure outside allowed corners and the coordinate-line laws for the reducing sign fields, prove a layer-occupation criterion for moving starts (sharp when each visited start occurs on one finite interval), and show that arbitrarily infrequent deterministic shifts of the starting point can force almost sure divergence even when every fixed lattice start converges to zero, while in these constructed examples independent stationary increments within the layer restore almost sure convergence to zero. Second, we construct a walk with bounded stationary increments at the critical $N/\log\log N$ return rate whose generic deterministic sign word cancels uniformly against polynomial phases of each fixed degree yet attains extreme correlations $\pm1$ as subsequential limits with almost every sample, determine sharp entropy and progression bounds, and give an $o(N/\log\log\log N)$ sufficient return-count condition for unweighted commuting products while keeping almost every commuting trajectory at upper mean distance at least $1$ from the extreme word. Pushing this mechanism further, we construct a minimal, uniquely ergodic, weakly mixing, zero-entropy sign subshift in which a dense null set of points realizes every invariant joining and every measurable joining path against almost every point of any compact metric system with a homeomorphism and an ergodic invariant probability (and every $1$-Lipschitz correlation path vanishing at $0$ against almost every self-partner); thus a single strictly ergodic weakly mixing example gives negative answers to both all-points return-times questions of Assani and Host (Questions 2.17--2.18 of Assani and Presser), even with zero entropy and uniform polynomial cancellation. A separate minimal uniquely ergodic shift whose sign coordinate has pure point spectrum carries a distinguished point with universal $L^1$ cancellation. Third, we prove that linear dependence or approximation from opposite faces under every compatible invariant coupling of one integrated limit on commuting grids forces pointwise convergence, give necessary constraints and a linear-programming upper bound on pivot cluster laws under line-complement laws (fixed when pointwise convergence holds for $k-1$ maps) with two sharp examples showing that line complements alone allow maximal bound $1$, and prove almost sure convergence of empirical laws at all arities when the full aligned array approaches a common random clock model, and when individual spatial derivatives match independent spatial copies of arbitrary stationary processes assuming pointwise convergence for $k-1$ maps. Finally, at a first failure of $k$ maps given convergence for $k-1$ maps, we prove quantitative spectral overlap on relative squares across every ordering of the slots; over a common invertible factor, we characterize relative compactness by separate frequent approximate returns and, for one extra partitioned slot assuming pointwise convergence for $r$ maps together with a relative-product limit hypothesis (unconditional for $r=2$ unrestricted maps), obtain an exact invariant-projection formula for the maximal tail diameter over post-start unit-disk labelings without joint stationarity.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HDGNX.XDJZZ}{mathpreprints.org/HDGNX.XDJZZ} and \href{https://github.com/david44hello/paper_stationary_words_commuting_ergodic_averages/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 16:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25839156}{doi:10.5281/zenodo.25839156} (latest \href{https://doi.org/10.5281/zenodo.25839155}{25839155}) \textperiodcentered{} \href{https://github.com/david44hello/paper_stationary_words_commuting_ergodic_averages/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_stationary_words_commuting_ergodic_averages/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\begin{table}[t!]
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.56\textwidth}@{}}
\toprule
Section & Setting & Main new results \\
\midrule
Section~\ref{sec:movingstarts} & Hyperplane-independent sign fields ($k\ge3$) & Gram block decomposition outside allowed corners and coordinate-line laws; layer-occupation criterion (sharp for single-interval starts); arbitrarily rare deterministic moves cause a.s.\ divergence while stationary increments restore limit $0$ in these examples. \\\addlinespace[3pt]
Section~\ref{sec:criticalreturns} & Critical $N/\log\log N$ return walks & Walk with bounded stationary increments and a generic word cancelling fixed-degree polynomial phases yet reaching subsequential correlations $\pm1$, sharp entropy/progression bounds, and an $o(N/\log\log\log N)$ sufficient origin-visit condition for unweighted commuting products. \\\addlinespace[3pt]
Section~\ref{sec:strictlyergodic} & Strictly ergodic weakly mixing shifts & Single minimal, uniquely ergodic, weakly mixing, zero-entropy shift whose dense null set realizes all invariant joinings and joining paths against a.e.\ point of any compact metric ergodic homeomorphism (giving negative answers to both Assani--Host Q2.17--2.18 \cite{AP}), plus a separate pure-point-spectrum shift with a universal $L^1$-cancelling point. \\\addlinespace[3pt]
Section~\ref{sec:wordrelations} & Stationary words on commuting grids & Pointwise convergence from linear dependence or approximation from opposite faces under every compatible invariant coupling of one integrated limit; residual subshift dichotomy; approximation by exceptional matching words forces asymptotic constancy under $P(k-1)$. \\\addlinespace[3pt]
Section~\ref{sec:localizedarrays} & Localized array extensions & Retention of the full pivot cluster set with line-complement laws fixed under $P(k-1)$; LP dual upper bound $B_m$; two sharp examples where line complements alone allow $B_m=1$. \\\addlinespace[3pt]
Section~\ref{sec:randomclocks} & Common and separate random clocks & Almost sure empirical-law convergence at all arities from full aligned-grid convergence to a common-clock model (no return-rate hypothesis), plus separate uncoupled clocks under $P(k-1)$. \\\addlinespace[3pt]
Section~\ref{sec:spatialcopies} & Independent spatial row copies & Convergence for independent spatial copies of arbitrary stationary time processes and finite-range block factors under $P(k-1)$, plus unconditional single-slot weighted cancellation for centered-on-Pinsker rows. \\\addlinespace[3pt]
Section~\ref{sec:squareoverlap} & First failure under $P(k-1)$ & Quantitative spectral overlap on relative squares across every ordering of slots via complex interpolation (removing periodicity), orbit-word covering comparisons, and a time-partition joining criterion. \\\addlinespace[3pt]
Section~\ref{sec:frequentreturns} & Common factor & Equivalence of relative compactness and separate frequent approximate returns; simultaneous post-start partition labelings; exact invariant-projection diameter formula for one extra partitioned slot (unconditional for two unrestricted maps, no joint stationarity). \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Summary of the nine main groups of results in this paper. Throughout, $P(k)$ denotes universal almost everywhere convergence of \eqref{eq:intro_averages} for $k$ commuting probability automorphisms; $P(1)$ and $P(2)$ are known, while $P(k)$ for $k\ge3$ remains open.}
\label{tab:overview}
\end{table}

Let $T_1,\ldots,T_k$ be commuting invertible probability-preserving transformations with measurable inverses on a probability space $(X,\mu)$, and let $f_1,\ldots,f_k\in L^\infty(\mu)$. Write $P(k)$ for the statement that the multiple ergodic averages
\begin{equation}\label{eq:intro_averages}
  A_N(x) = \frac{1}{N}\sum_{n=1}^N \prod_{i=1}^k f_i(T_i^n x)
\end{equation}
converge for $\mu$-almost every $x$ as $N\to\infty$, for every probability space, every commuting $k$-tuple of automorphisms, and every bounded measurable tuple $(f_1,\ldots,f_k)$. Norm convergence in $L^2(\mu)$ holds for all $k\ge1$ by Tao \cite{Tao}. Pointwise almost everywhere convergence holds for $k=1$ by Birkhoff's theorem and for $k=2$ by the theorem of Guo, Xiao and Zhang \cite[Theorem~1.1]{GXZ} and the formalization of van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele \cite{VDRST}. For $k\ge3$, the assertion $P(k)$ remains open, and we do not resolve it here.

This paper investigates the structural mechanisms separating genuine commuting product orbits from exceptional deterministic weights, moving starting points, and abstract stationary couplings. It builds on four earlier papers in this series: the reduction of $P(k)$ to hyperplane-independent random sign fields \cite{GoelFlat}, doubly logarithmic jump bounds for multiple ergodic averages \cite{GoelJumps}, return-times theorems for commuting transformations \cite{GoelReturns}, and the path-joining spectral criterion over a common factor \cite{GoelCommon}. What this paper adds is summarized in Table~\ref{tab:overview}: nine interconnected groups of results covering moving starts on hyperplane-independent sign fields (Section~\ref{sec:movingstarts}), critical return-rate generic weights and strictly ergodic all-joining return-time counterexamples (Sections~\ref{sec:criticalreturns}--\ref{sec:strictlyergodic}), stationary word relations, localized pivot laws, random clock models, and independent spatial rows (Sections~\ref{sec:wordrelations}--\ref{sec:spatialcopies}), and relative-square spectral overlap together with frequent approximate returns and exact invariant-projection oscillation bounds over a common factor (Sections~\ref{sec:squareoverlap}--\ref{sec:frequentreturns}).

\section{Idea of the proof}
\label{sec:idea}

The paper develops four complementary analytical mechanisms.

\emph{1. Moving starts, critical return walks, and strictly ergodic all-joining shifts (Sections~\ref{sec:movingstarts}--\ref{sec:strictlyergodic}).}
On hyperplane-independent sign fields from \cite{GoelFlat}, any two mixed subsets of size $k$ admit at most one valid pairing, so outside the allowed corners the Gram matrix on nonconstant square-free monomials of size at most $k$ decomposes into blocks of size at most two with a uniform spectral gap, and the reducing fields of \cite{GoelFlat} have an explicit conditional law along concurrent coordinate lines. Tracking visit counts within a layer yields an occupation criterion (sharp when each visited start occurs on a single finite interval): deterministic shifts moving across distinct starts on sparse dyadic blocks create almost sure oscillation while preserving zero limits at every fixed lattice start, whereas in these constructed examples independent stationary increments average out correlations. To separate exceptional deterministic weights from genuine commuting trajectories, we build a walk with bounded stationary increments whose origin visits reach order $N/\log\log N$ infinitely often; a single generic sign word tracks the walk's excursions to attain subsequential extreme correlations $\pm1$ while cancelling polynomial phases of every fixed degree. By contrast, the doubly logarithmic jump estimate of \cite{GoelJumps} yields a sufficient $o(N/\log\log\log N)$ origin-visit condition for unweighted commuting products, and for the constructed walk almost every commuting trajectory stays at upper mean distance at least $1$ from the extreme generic word. Embedding this conditional-selection mechanism into nested Kakutani--Rokhlin towers with two step lengths produces a single minimal, uniquely ergodic, weakly mixing, zero-entropy shift in which a dense $G_\delta$ null set realizes every invariant joining and every measurable joining path against almost every point of any compact metric system with a homeomorphism and an ergodic invariant probability (and every $1$-Lipschitz correlation path from $0$ against almost every self-partner).

\emph{2. Stationary word relations and localized array limits (Sections~\ref{sec:wordrelations}--\ref{sec:localizedarrays}).}
Rewriting the averages in the coordinate frame of \cite{Tao} places the shifted orbits on a $\mathbb{Z}^k$-grid of starts. Multiple recurrence \cite{FKcorners} transfers closed word relations from any single integrated limit back to almost every actual orbit: repeated words force finite-sheeted extensions of one map, while linear dependence or approximation from opposite faces under every compatible invariant coupling of one integrated limit forces scalar convergence. Conversely, passing to a compact factor recording all spatial translates and applying Austin's moving-interval norm limit \cite{Austin} retains the entire cluster set of empirical limits at a fixed starting point while fixing the law outside every coordinate line through the pivot under $P(k-1)$; linear programming duality and two explicit grid constructions show that line-complement constraints alone allow the maximal dual upper bound $B_m=1$.

\emph{3. Aligned-array clocks and independent spatial rows (Sections~\ref{sec:randomclocks}--\ref{sec:spatialcopies}).}
When the time-averaged distributions of the whole aligned grid approach a common random clock model (preserving spatial labels rather than just a single vertex word), we recover the visit partition and lift the line labels. On the recurrent part, inducing at first returns separates the coordinate fields; on the transient part, an entropy bound yields conditional independence and relative Pinsker replacement via \cite[Theorem~21]{PS} completes convergence without any quantitative return-rate assumption. For independent spatial copies of arbitrary stationary time processes, spaced translates along the zero-sum hyperplane $\sum_i u_i=0$ decouple each spatial array from the mask factor via boundary entropy, and sublinear time-name entropy separates the row Pinsker factors, giving almost sure empirical convergence under $P(k-1)$ and unconditional single-slot weighted cancellation across subexponential weight lists when one row is centered on its time Pinsker factor.

\emph{4. Relative-square spectral overlap and frequent approximate returns (Sections~\ref{sec:squareoverlap}--\ref{sec:frequentreturns}).}
Under $P(k-1)$, selecting lengths near tail extrema produces a stationary joining with proper conditional product marginals \cite[Lemma~33]{PS}. For centered unit-bounded inputs, resampling each adjacent pair twice conditionally on all directional bases and all remaining slots and applying complex interpolation along any ordering of $l$ slots ($2\le l\le k$) replaces the periodicity hypothesis of \cite{GoelCommon} with a lower bound $c^{2(l-1)}$ on the endpoint spectral affinity restricted to the set where every intermediate spectral density is positive, where $c$ is the modulus of the selected product integral. Over a common invertible factor, taking the empirical distribution over time of squared fiber distances on almost every fixed starting fiber yields a limiting joint distance law whose support is bounded below by the squared fiber $L^2$-norms of the orthogonal components outside the maximal compact extension, proving that separate positive-upper-density returns force simultaneous positive-lower-density returns; for one extra partitioned slot under $P(r)$ and a relative-product limit identity (unconditional for $r=2$), finite frame truncations over invariant modules yield the exact invariant-projection formula for the maximal tail diameter over post-start unit-disk labelings without requiring joint stationarity.

\section{Moving starts and coordinate-line laws on hyperplane-independent sign fields}
\label{sec:movingstarts}

We study averages of the products of observations
on the $k$ sites $u_n+ne_i$ of a stationary sign field.
Holding $u_n$ fixed gives the usual common starting
point. In \cite[Theorems~4.1 and~4.2]{GoelFlat} this
case for a special class of fields is equivalent to
the ordinary pointwise problem for arbitrary commuting
probability automorphisms and bounded inputs.
Here we identify configurations that can be discarded
and study the effect of changing the starting point.
The examples of divergence concern moving starts only.
The original fixed-start problem remains open.

\subsection{The complete second moment calculation}
\label{sec:cornergram}

Fix $q\ge k\ge3$ and a stationary sign field
$y$ on $\mathbb Z^k$. Use the notation
\[
    s(t)=\sum_i t_i,\qquad C(u,n)=\{u+ne_i:1\le i\le k\}.
\]
Call a corner allowed if $n\equiv1\bmod q$.
For a finite set $A$ of sites write
$X_A=\prod_{t\in A} y(t)$. Put $Y_n(u)=X_{C(u,n)}$
for $n\ne0$. Assume the following two conditions,
both available by \cite[Theorem~4.1]{GoelFlat}.
\begin{enumerate}
\item Every set of at most $2k-1$ sites has the product
law of independent fair signs.
\item The only possible exceptions at $2k$ sites are
unions of two distinct allowed corners with the same
start.
\end{enumerate}
No particular representation of $y$ is required.

\begin{theorem}\label{thm:cornergram}
The Gram matrix of $X_A$ over nonempty $A$ of size
at most $k$ splits entrywise as a direct sum of the following blocks.
\begin{enumerate}
\item For each $u$ the allowed corners starting at $u$
form a block with entries
$\gamma(n,m)=\mathbb E[Y_n(0)Y_m(0)]$ independent of $u$.
\item For each unordered pair of distinct allowed
corners with a common start, every other unordered
partition of their union into two sets $A,B$ of size
$k$ gives one block
\[
            \begin{pmatrix}1&\gamma(n,m)\\
                            \gamma(n,m)&1\end{pmatrix}.
\]
No index belongs to two such partitions.
\item All remaining indices give single diagonal
entries one.
\end{enumerate}
For distinct allowed $n,m$ we have
\[
          |\gamma(n,m)|\le 1-\frac1{2k}.
\]
Consequently, over all indices other than allowed
corners, every finitely supported scalar family satisfies
\[
 \frac1{2k}\sum_A |a_A|^2\le
     \mathbb E\left|\sum_A a_A X_A\right|^2
      \le \left(2-\frac1{2k}\right)\sum_A |a_A|^2 .
\]
\end{theorem}

\begin{proof}
For $A\ne B$ we have $X_A X_B=X_{A\triangle B}$.
The moment is zero unless $A,B$ are disjoint sets
of size $k$ partitioning the indicated union.
The corners in that union lie in separate layers,
meaning level sets of $s$. If $A$ occupies one
layer it must equal the entire corresponding
corner. A corner has a unique start, the coordinate
values occurring $k-1$ times, and a unique step.

Otherwise $A$ meets two layers and contains two
sites in one layer. The difference of these two
sites must be $n(e_i-e_j)$ for some $i\ne j$
and allowed step $n$. Its nonzero coordinates
determine the pair and the two possible orientations
give opposite steps. At most one is allowed since
$q\ge3$. Hence these sites determine the first
corner, including its start $u$. The other layer's
level determines $m$ by subtracting $s(u)$. This
determines the whole union and the complement $B$.
The same argument works starting from $B$.
This proves the description, including the absence
of overlaps in the second list.

For $E=C(0,n)\cup C(0,m)$ use the identity
\[
        \prod_{t\in E} X_{t+E}= X_{2E},
               \qquad 2E=\{2t:t\in E\}.
\]
Indeed terms with two distinct indices occur in
equal pairs. The doubled union has steps $2n,2m$,
both forbidden. Uniqueness of the corner in each
layer implies $\mathbb E X_{2E}=0$. Fix a sign
$\sigma$ agreeing with the sign of $\gamma(n,m)$,
choosing one at zero. If every factor on the left
is $\sigma$, the product is one. By stationarity
and the union bound,
\[
      \tfrac12=\Pr(X_{2E}=-1)
                   \le 2k\,(1-|\gamma(n,m)|)/2 .
\]
This proves the strict gap. The final bounds follow
by diagonalizing the two by two blocks.
\end{proof}

In particular let $A_j$ be a fixed sequence of
nonempty sets of size at most $k$ which are not
allowed corners, each set used at most $B$ times.
For each fixed scalar sequence $|a_j|\le1$,
\[
             \frac1N\sum_{j=1}^N a_j X_{A_j}
                          \longrightarrow0
                        \qquad\text{almost surely}.
\]
Indeed the mean square is at most $2B/N$ by
Cauchy--Schwarz on each group of equal indices.
Use squares and boundedness between squares.
For an arbitrary list of $k$-site sets of bounded
multiplicity the same argument discards exactly
the terms outside the allowed corners. Terms on
different starts in the remainder are orthogonal.

\subsection{Observations along coordinate lines}
\label{sec:crosslaw}

We now use the actual construction in
\cite[Theorem~4.1]{GoelFlat}. We recall the needed features.
The sites of each layer have labels in $\{1,\ldots,k\}$,
determined before drawing the independent fair signs
on the cosets. At a selected site $t$ of label $a$
one uses the sign $D_a(t)$ on the coset of $\mathbb Z e_a$
and, for every $b\ne a$, the sign $E_{ab}(t-e_a)$
on the coset of $q\mathbb Z(e_a-e_b)$ for the
unordered pair $\{a,b\}$. At an unselected site one
uses a fresh fair sign at that site. Other inputs
on selected sites are independent of all these
sign families. Selection is constant on each layer.

For $1\le i\le k$ let $\ell_i$ be any translate of
$\mathbb Z e_i$ in the lattice and let $U=\bigcup_i\ell_i$.
The following assertions concern the restrictions to
each $U$ separately.

\begin{theorem}\label{thm:crosslaw}
If the lines have no common point, $y|_U$ has the
independent fair law on the set of distinct sites.
If they meet at $u$, then conditional on the
\emph{entire} sequence
\[
              (Y_n(u))_{n\in\mathbb Z,\ n\equiv1\bmod q}
\]
the following description holds.
\begin{itemize}
\item On each allowed corner $C(u,n)$ use the uniform
law on $k$ signs with the indicated product.
\item On the remaining sites use independent fair signs.
\item The corner vectors and the remaining signs are
conditionally independent across these groups.
\end{itemize}
\end{theorem}

\begin{proof}
Consider a nonempty finite set $A\subset U$ with
$\mathbb E X_A\ne0$. By the proof of
\cite[Theorem~4.1]{GoelFlat}, every occupied layer has
at least $k$ distinct sites and there are at least
two such layers. Each line has exactly one site on
any layer. Thus every occupied layer has precisely
$k$ sites and the layer analysis in that proof
shows these sites form an allowed corner. In that
analysis only the pair signs are needed once the
layer has size $k$. Indeed a repeat of a pair sign
must occur within the same layer, since its coset
index has layer one less than the site.

Take any two occupied layers, giving $C(v,n)$
and $C(w,m)$. In coordinate $a$ the two multisets
of projected values have at least $k-1$ common
entries with multiplicity, since only $\ell_a$
varies in this coordinate. Those multisets consist
of $k-1$ copies of $v_a$ and one of $v_a+n$, and
$k-1$ copies of $w_a$ and one of $w_a+m$.
If $v_a\ne w_a$ they overlap in at most two entries.
For $k\ge4$ this is impossible. For $k=3$ it would
require $v_a=w_a+m$ and $w_a=v_a+n$, hence $m=-n$,
impossible for two allowed steps since $q\ge3$.
Thus $v=w$. Now $m\ne n$ and the coordinate that
changes on $\ell_a$ must go from $v_a+n$ to $v_a+m$.
So $\ell_a$ passes through $v$ for each $a$.
All occupied corners have this same start.

This proves independence in the first case by
vanishing of every nonempty product moment.
In the second case sample the indicated sequence
from its actual law and then use the displayed
conditional construction. Every finite product
moment is zero unless the set is a union of whole
allowed corners. Indeed a proper nonempty subset
of a corner has mean product zero under either
parity by flipping one inside and one outside sign.
For a union of whole corners the expectation is
the corresponding moment of the sampled sequence.
All moments thus agree with the original law,
which proves the conditional description since
the sequence is itself a function of the signs.
\end{proof}

\begin{theorem}\label{thm:missedpaths}
On each of the indicated unions $U$ take a fixed
list of finite nonempty sets $A_1,\ldots,A_N\subset U$
of size at most $k$ with no $A_j$ an allowed corner.
Suppose every site belongs to at most $b$ of the
sets. Let $a_j$ be complex coefficients of modulus
at most one, allowed in the concurrent case to depend
measurably on the entire sequence in
Theorem~\ref{thm:crosslaw}. Then for $\delta>0$,
\[
 \Pr\left(\left|\sum_{j=1}^N a_j X_{A_j}\right|
                      \ge\delta N\right)
      \le 4\exp\left(-\frac{\delta^2 N}{4 k^2 b}\right).
\]
The bound holds also conditionally on that sequence.
\end{theorem}

\begin{proof}
Use the independent groups of Theorem~\ref{thm:crosslaw},
using singleton groups in the nonconcurrent case.
Every term is centered since it contains some
proper nonempty part of a corner or a singleton.
Join two indices if their terms use the same group.
The graph has maximum degree at most $k^2b-1$,
so greedy coloring gives $d\le k^2 b$ independent
classes, meaning independence within each class.
For the real part of the sum apply H\"older with
exponents $d$ to the expectation of the product of the class
exponentials. Within each class use
$\mathbb E e^{tZ}\le e^{t^2/2}$ for any centered
$-1\le Z\le1$, by convexity and $\cosh t\le e^{t^2/2}$.
This gives the bound $\exp(dt^2N/2)$ for the
exponential moment of the real sum. Apply the same
calculation to both signs of both parts with threshold
$\delta N/\sqrt2$ and optimize in $t$.
\end{proof}

For instance, allow at each $N$ any fixed family of
$\exp(o(N))$ such lists and weights, even on different
unions, with $b$ bounded uniformly. The maxima of the
absolute normalized sums tend to zero almost surely by
a union bound and Borel--Cantelli. Each list is fixed
before sampling the field. A choice among them can be
made after sampling.

In particular take $b_i\in\mathbb Z^k$ and nonconstant
integer polynomials $p_i$ and test
$\prod_i y(b_i+p_i(n)e_i)$. Almost surely the averages
tend to zero simultaneously for all these tests except
possibly when there are $u\in\mathbb Z^k$ and a single
polynomial $p$ with
\[
               b_i+p_i(n)e_i=u+p(n)e_i
                   \quad\text{for every }i,n .
\]
Indeed distinct lines meet in at most one site per
pair and polynomials assume each value at most their
degree many times. Omit the finitely many collisions.
In the nonconcurrent case the theorem applies using
singleton groups even if a set is an allowed corner.
In the concurrent case write the positions relative
to the common point. Unless the adjusted polynomials
are identical, equality of all their values occurs
only finitely often. Also omit any visits to the
common point. In the remaining list no term is a
whole allowed corner based there. The same proof
of the bound applies. Take a countable intersection.

\subsection{Moving the start within a layer}
\label{sec:movingcorner}

Use the construction of \cite[Theorem~4.1]{GoelFlat},
with $q\ge k\ge3$ and $0\le h<\log 2$. Put
$\Gamma=\{u\in\mathbb Z^k:\sum_i u_i=0\}$.
Write $W_n(z)=\prod_i f_i(T_i^n z)$ for the original
lattice action in that construction, with residue
adjustment $1\le r\le q$.
For a deterministic sequence $u_n\in\Gamma$, $n\ge1$,
and $0<\delta<1$, let
\[
 I_j=[2^j,2^{j+1})\cap\mathbb Z,\qquad
 M_j(\delta)=\min\{|F|:\#\{n\in I_j:u_n\in F\}
                                       \ge\delta 2^j\}.
\]
Thus the count is over distinct starts, with all times
in a block used when measuring their occupation.
Consider the condition
\begin{equation}\label{eq:heavyvisits}
       \sum_{j\ge0}2^{-M_j(\delta)}<\infty
                            \qquad(0<\delta<1).
\end{equation}

\begin{theorem}\label{thm:movingcorner}
Under \eqref{eq:heavyvisits}, for every choice of
the base and inputs of the construction and every
fixed deterministic sequence $|a_n|\le1$,
\[
          \frac1N\sum_{n=1}^N a_n Y_n(u_n)
                    \longrightarrow0\qquad\text{almost surely}.
\]
The conull set can depend on the weights and the path.
For the converse suppose each start occurs on just
one finite interval of consecutive times. If
\eqref{eq:heavyvisits} fails, even the unweighted
averages diverge almost surely for the construction
on the one-point base with all inputs one.
\end{theorem}

\begin{proof}
For $u\in\Gamma$ put $D(u)=\prod_i D_i(u)$ in the
notation of \cite[Theorem~4.1]{GoelFlat}. These are
independent fair signs on the entire subgroup,
since distinct starts there are in distinct cosets
of each coordinate axis. Write
$\lambda=(1-h/\log 2)\lfloor q/k\rfloor/q>0$.
Conditional on the base and all axial signs, the
products at the moving starts are independent and
have means
\begin{equation}\label{eq:movingmean}
    \lambda\mathbf1_{\{n\equiv1\bmod q\}}
            D(u_n)W_{n+r-1}(T^{u_n}z).
\end{equation}
Indeed the tested layer is still $n$ at time $n$,
and translating its uniform color by the fixed
residue from $u_n$ preserves its law. Distinct times
use disjoint layers of all remaining random families.
The variance bound along squares and boundedness
between squares give the assertion for the centered
weighted averages.

For sufficiency we prove cancellation for
$D(u_n)b_n$ with any unit-ball coefficients fixed
given the base, allowing in particular the residue
restriction. It suffices to use real coefficients
by splitting into real and imaginary parts. First,
\eqref{eq:heavyvisits} implies
$\sum_j\exp(-cM_j(\delta))<\infty$ for every $c>0$.
Indeed the largest $\lceil M_j(\delta)/p\rceil$
occupation counts account for at least a fraction
$\delta/p$ of the block for any integer $p\ge1$.
Use \eqref{eq:heavyvisits} at $\delta/p$ with
$(\log 2)/p\le c$.

In $I_j$ discard the $M_j(\delta)-1$ most frequent
starts. They account for less than $\delta 2^j$
terms. Each remaining start occurs at most
$2^j/M_j(\delta)$ times. On any prefix of the block
the sum over the remaining starts is a sum of
independent fair signs times coefficients with sum
of squares at most $2^{2j}/M_j(\delta)$. Hence the
probability of absolute value above $\delta 2^j$
is at most $2\exp(-\delta^2 M_j(\delta)/2)$ by
the exponential moment bound for signs. Test a
grid of $O(1/\delta)$ prefixes with gaps at most
$\delta 2^j$ for all large $j$. Summability and
boundedness give an almost sure bound $3\delta 2^j$
for every prefix eventually, including the discarded
terms. Send $\delta$ down to zero along a sequence
and sum the geometric block lengths. This proves
sufficiency.

For necessity use the constant base example. By
\eqref{eq:movingmean} it suffices to consider
$\mathbf1_{\{n\equiv1\bmod q\}}D(u_n)$. Convergence
is a tail event for the independent signs since every
start is used finitely often. If it holds with positive
probability it holds almost surely and the limiting
value is a constant, necessarily zero by boundedness
and centering. The sum over each $I_j$ divided by
$2^j$ must then tend to zero almost surely and in
mean square. Its variance is the sum of the squared
normalized counts on the allowed progression.
Consequently the largest normalized count tends to
zero, also counting all times because each start
occupies an interval.

Delete the starts intersecting $I_j$ that are also
used outside $I_j$. At most two are deleted, with
normalized counts tending to zero. The remaining
block sums are independent across $j$. Choose
$\delta$ for which \eqref{eq:heavyvisits} fails.
Restrict to $j$ with $M_j(\delta)\le\delta 2^j/(4q)$,
losing only a summable part of that series.
Of the $M_j(\delta)$ busiest starts, the retained
ones still account for at least $\delta 2^j/2$
terms for large $j$. Each interval loses at most
one relative to its length divided by $q$ when
counting the allowed progression. Thus these starts
contribute at least $\delta 2^j/(4q)$ allowed terms.
With probability at least $2^{-M_j(\delta)}/2$ their
signs are all positive and the other retained starts
give a nonnegative sum, by independence and symmetry.
The second Borel--Cantelli lemma contradicts the
assumed convergence of the normalized retained sums
to zero. This proves the converse.
\end{proof}

For example if $I_j$ is split as evenly as possible
among $m_j$ new successive starts, then
$M_j(\delta)\ge\delta m_j/2$. Thus
$m_j/\log(j+2)\to\infty$ suffices. If instead
$m_j\le C\log(j+2)$ for all large $j$, then
$M_j(\delta)\le\lceil\delta m_j\rceil$ by the
average of the largest counts. A sufficiently small
fixed $\delta$ gives divergence of the series.

\subsection{Divergence with zero limits at all fixed starts}
\label{sec:movingdivergence}

\begin{theorem}\label{thm:movingdivergence}
For each $j\ge0$ divide $I_j$ into $m_j\ge1$ nonempty
consecutive intervals of arbitrary lengths. Use
$v=e_2-e_1$, assign the successive starts $0,v,2v,\ldots$
to all these intervals in chronological order, and
write $u_n$ for the start in use at $n$. Suppose
$m_j\le C\log(j+2)$ for all sufficiently large $j$.
There is a free ergodic law from the construction
of \cite[Theorem~4.1]{GoelFlat}, at any prescribed
$q\ge k$ and $0\le h<\log 2$, such that almost surely
\[
   \frac1N\sum_{n=1}^N Y_n(u)\longrightarrow0
                   \quad\text{for every }u\in\mathbb Z^k,
   \qquad
   \frac1N\sum_{n=1}^N Y_n(u_n)
                   \quad\text{does not converge}.
\]
The sign also satisfies the vanishing seminorms in
\cite[Theorem~10.1]{GoelFlat} and hence the correlation
estimates there. In particular one can take
$m_j=\lceil\log(j+2)\rceil$ with the lengths within
each block differing by at most one.
\end{theorem}

\begin{proof}
\textbf{Base fields.}
We use $k$ independent copies $X_i$ of a stationary
mixing sign field on $\mathbb Z^2$ with mean zero.
The action at $t\in\mathbb Z^k$ shifts copy $i$ by
\[
  (L(t)-i s(t),s(t)),\qquad
       L(t)=\sum_l l t_l,\qquad s(t)=\sum_l t_l .
\]
Take $f_i=X_i(0,0)$ and residue adjustment $r=1$.
Thus at start $av$ the original product is
$\prod_i X_i(a,n)$. Every coordinate and every
pair difference shifts every copy by a nonzero
vector, so these transformations are mixing.
All the base seminorms in the proof of
\cite[Theorem~10.1]{GoelFlat} vanish, by the independent
cube argument of \cite[Theorem~10.4]{GoelFlat}.
The joint names have entropy per site zero since
only $O_k(R^2)$ positions per copy enter a cube of
radius $R$. At a fixed start the original products
form a centered mixing process in $n$ under the
common vertical shift. Their averages on the allowed
progression tend to zero almost surely. The conditional
mean formula and square subsequence argument give the
fixed-start conclusion at zero, hence simultaneously
at all fixed starts by stationarity and countability.

\textbf{The random rectangles.}
Choose integers $J_b$ for $b\ge1$ sufficiently large
and increasing, with $J_{b+1}>2J_b$. Put
\[
   M_b=\lceil C\log(2J_b+2)\rceil,\qquad
   W_b=4M_b,\qquad H_b=2^{2J_b+2}.
\]
Stage $b$ uses $J_b\le j<2J_b$. It involves at most
$J_b M_b$ consecutive first coordinates and second
coordinates between $1$ and $2^{2J_b}$. Choose
$W_{b+1}\ge J_b M_b$ as well. All these requirements
are lower bounds on the next choice of $J_b$.

At scale $b$ place a possible rectangle of size
$W_b$ by $H_b$ at each lattice point as its lower
left corner. Mark it with probability
$2^{-b-3}/(W_bH_b)$ and assign it a fair sign.
All marks and signs are independent over all positions
and scales. At each site read the sign of the
highest-scale marked rectangle covering it, breaking
ties by lexicographically least lower left corner.
Use a separate independent fair sign per site if
uncovered. The expected number of marks covering
a fixed site is finite, so this is well defined
almost surely. The field is centered and mixing as
a factor of independent identically distributed data
at the lattice sites.

For each $j$ in stage $b$ let $Q_j$ be the product
of the interval of its first coordinates and $I_j$.
It has width at most $W_b/4$ and height at most
$H_b/4$. In a single copy, with probability at least
$2^{-b-5}$ one scale-$b$ mark covers $Q_j$ and no
other mark of this scale meets it. Indeed at least
$(3/4)^2W_b H_b$ starts cover it, and at most
$(5/4)^2W_b H_b$ meet it. Given any specified covering
mark, the union bound for the others costs at most
$(5/4)^2 2^{-b-3}$. Sum over the disjoint successes.
Higher scales will be treated separately.

\textbf{Trials within a stage.}
Use only the data of scale $b$ and the signs $D(av)$
for now. Require the covering event in each of the
$k$ copies. Write $P_j$ for the product of the
covering signs. Fix a small $\delta\in(0,1)$ with
$\delta C\log 2\le 1/4$. For either specified
$\sigma\in\{-1,1\}$, require
$\sigma P_j D(av)=1$ on the $\lceil\delta m_j\rceil$
starts with the largest counts of allowed times
in $I_j$, breaking ties deterministically. Require
the signed sum on the remaining allowed times
to be nonnegative after multiplication by $\sigma P_j$.
Given the covering data these two sign conditions
have joint probability at least
$2^{-\lceil\delta m_j\rceil}/2$. Indeed the signs at
distinct starts are independent, and the remaining
sum is symmetric. The chosen starts cover at least
a fraction $\delta$ of the allowed times.

Each trial for a given orientation therefore has
probability at least $c_C\,2^{-k(b+5)}J_b^{-1/4}$
of success including all covering requirements.
Take every $(2W_b+2)$-nd block of the stage.
The scale-$b$ rectangles that can meet the respective
$Q_j$ have disjoint sets of possible starts because
the first coordinates advance by at least one per
block. Thus these trials are independent, including
the axial signs. For each orientation the probability
of no success is at most
\[
   \exp\left(-c_C\,2^{-k(b+5)}
                    J_b^{3/4}/\log(2J_b+2)\right)
\]
for large $J_b$, using $m_j\le C\log(2J_b+2)$.
Choose the $J_b$ large enough to make this summable.

The probability that any rectangle of scale $l>b$
in any copy is marked and meets the bounding box
of stage $b$ is at most $4k\sum_{l>b}2^{-l-3}$,
since both dimensions of that box are at most
the corresponding dimensions of every later rectangle.
This too is summable in $b$. By Borel--Cantelli,
eventually each stage gives successes of both signs
with no higher-scale interference.

On each such success $\prod_i X_i(a,n)=P_j$ for
all the tested sites of that block. By
\eqref{eq:movingmean}, the block average of the
conditional means, multiplied by $\sigma$, is at
least $\lambda\delta/(2q)$ for all sufficiently
large successful blocks. The centered block averages
tend to zero almost surely by the conditional variance
bound $2^{-j}$. Thus the dyadic block averages do
not converge. Convergence of ordinary prefix averages
would imply convergence on these blocks, proving
the claim.
\end{proof}

\subsection{What happens with stationary increments}
\label{sec:stationarymoves}

The products $Y_n(u_n)$ can be read along commuting
transformations when the displacements come from an
independent stationary process of increments. For the
example just given this change restores convergence.

\begin{theorem}\label{thm:stationarymoves}
Take the law constructed in Theorem~\ref{thm:movingdivergence}.
Independently take any two-sided stationary process
$(c_j)_{j\in\mathbb Z}$ in $\Gamma$ and set
$u_n=\sum_{j=0}^{n-1}c_j$. Then
\[
             \frac1N\sum_{n=1}^N Y_n(u_n)\longrightarrow0
                        \quad\text{almost surely}.
\]
No integrability or ergodicity condition on the
increments is needed.
\end{theorem}

\begin{proof}
Let $R$ be the shift of the increment path, and
write $T$ for spatial translation of the sign name.
On the product space define
\[
       S_i(c,y)=(Rc,T^{e_i+c_0}y),\qquad 1\le i\le k .
\]
These maps are invertible and measure preserving,
since each fiber operation preserves the stationary
sign law. They commute because the two-step displacement
is $e_i+e_j+c_0+c_1$ in either order. The time products
of the observation at zero are precisely $Y_n(u_n)$.
This observation alone would not justify pointwise
convergence.

Use the independent plane fields $X_i$ in the proof of
Theorem~\ref{thm:movingdivergence}. By
\eqref{eq:movingmean} with $r=1$ it suffices to prove
almost sure cancellation of
\[
          \mathbf1_{\{n\equiv1\bmod q\}}F_n,\qquad
          F_n=D(u_n)\prod_i X_i(L(u_n),n).
\]
Indeed after fixing the increment path the same
conditional variance bound applies. For the displayed
sequence it suffices to keep the marginal law of
$(c,D,(X_i)_i)$, a product of stationary laws.
This uses independence of the chosen path from the
sign name, since the product law can be realized by
drawing the entire construction independently of it.

On these data a single transformation shifts $c$
by $R$, shifts the $\Gamma$-field $D$ by $c_0$, and
shifts each plane field by $(L(c_0),1)$. It preserves
the law by the same fiber argument. The sequence
$F_n$ is therefore stationary, and its averages
on the progression converge almost surely by
Birkhoff for the $q$-th power. They tend to zero
in mean square. Indeed the absolute correlation
at lag $b$ is at most
\[
     \sup_{a\in\mathbb Z}
           |\mathbb E[X_1(0,0)X_1(a,b)]|
                         \longrightarrow0
                         \qquad (|b|\to\infty),
\]
by conditioning on the path and using independence
of the fields, followed by mixing in the plane.
This identifies the almost sure limit as zero.
\end{proof}

There is also a direct obstruction to representing
the deterministic paths in Theorem~\ref{thm:movingdivergence}
by stationary increments, even up to a set of times
of density zero. Those paths change at a set of
times of density zero and eventually leave every
fixed site. On an event of positive probability
of such agreement, the empirical fraction of
nonzero increments would tend to zero. By Birkhoff
this fraction converges to the conditional probability
of a nonzero increment given the invariant sigma field.
On the invariant event where the latter is zero,
almost surely every increment is zero, by stationarity
and countability. A constant path cannot have the
required agreement.

\subsection{A return test at one origin}
\label{sec:localreturns}

Keep the stationary increments $c$ and path $u_n$
of Theorem~\ref{thm:stationarymoves}. Define the
forward count
\[
       L_N(c)=\#\{1\le a\le N:u_a=0\}.
\]
No uniformity over other origins will be assumed.

\begin{theorem}\label{thm:localreturns}
For each fixed sequence $|a_n|\le1$, the averages
of $a_nY_n(u_n)$ tend almost surely to zero under
either of the following hypotheses. In both cases
the field and increments are independent.
\begin{enumerate}
\item The field satisfies the two moment conditions of Section~\ref{sec:cornergram}, and $\sum_{j\ge1}2^{-j}L_{2^j}(c)<\infty$ almost surely.
\item The field comes from \cite[Theorem~4.1]{GoelFlat},
and almost surely $L_N(c)\log\log N/N\to0$.
\end{enumerate}
In particular the first case applies when the path
returns to zero only finitely often almost surely.
\end{theorem}

\begin{proof}
Write $R$ for the shift of increments. The number of
visits after time $n$ to $u_n$ in the next $N$ steps
is $L_N(R^n c)$.

In the first case call an origin good at level $K$
if the sum in the hypothesis is at most $K$ there.
By Birkhoff the proportion of other origins among
the first $N$ times tends to a limit going to zero
almost surely as $K\to\infty$. Indeed these limits
are the conditional probabilities of decreasing
exceptional events with null intersection.

Fix $K$ and keep just good origins, writing $Z_n$
for the retained weighted terms and zero elsewhere.
Conditional on the path the Gram calculation gives,
for any prefix $J$ of $I_j$,
\[
  \mathbb E_y\left|\sum_{n\in J} Z_n\right|^2
    \le \sum_{n\in I_j}\mathbf1_{\mathrm{good}}(R^n c)
                          (1+2L_{2^j}(R^n c)).
\]
Indeed a distinct later term can contribute only at
the same start. Divide by $2^{2j}$, integrate over
the path and sum in $j$. By stationarity the result
is at most $2+2K$, counting the term $j=0$ separately
by its trivial bound. For any fixed integer $p\ge1$
apply this to prefixes of lengths
$\lfloor b2^j/p\rfloor$, $0\le b\le p$.
Almost surely each normalized sum tends to zero.
Boundedness fills gaps with error at most
$1/p+2^{-j}$. Let $p$ increase, sum the geometric
block lengths, and finally let $K$ increase to
restore the discarded terms.

In the second case fix a rational $\delta\in(0,1)$
and any rational $\eta>0$. Declare an origin good
if for every $j\ge K$ it has
$L_{2^j}\le\eta 2^j/\log(j+2)$.
Again the limiting proportion of bad origins tends
to zero as $K$ increases. Take almost any path and
choose $K$ so that eventually at most $\delta 2^j/2$
origins in $I_j$ are bad, using Birkhoff on consecutive
dyadic blocks. For each start with a good visit in
the block, count from its first good visit. There are
at most $1+\eta 2^j/\log(j+2)$ good visits to that
start. Covering a fraction $\delta$ of the block
therefore needs at least $\delta\log(j+2)/(4\eta)$
starts for all large $j$. Taking countably many
$\eta$ shows $M_j(\delta)/\log(j+2)\to\infty$.
Monotonicity extends this to every $\delta>0$ below
one. Now \eqref{eq:heavyvisits} holds almost surely.
Apply Theorem~\ref{thm:movingcorner} at fixed path
and integrate.
\end{proof}

\subsection{Moving arbitrarily infrequently}
\label{sec:sparsemoves}

The next construction uses independent columns in
place of the rectangles in Theorem~\ref{thm:movingdivergence}.

\begin{theorem}\label{thm:sparsemoves}
Fix a deterministic sequence $u_n\in\Gamma$.
Suppose there is a $\delta>0$ such that infinitely
many distinct starts $u$ satisfy, for some $N=N(u)$,
\[
   \#\{1\le n\le N:u_n=u,\ n\equiv1\bmod q\}\ge\delta N .
\]
At any prescribed $0\le h<\log 2$ there is a free
ergodic sign law from \cite[Theorem~4.1]{GoelFlat}
with the same vanishing seminorms as in
Theorem~\ref{thm:movingdivergence}, for which all
fixed-start averages tend to zero almost surely,
while the moving averages converge to zero in mean
square and diverge almost surely.
In particular one may start at zero and move by
$e_2-e_1$ only at the beginning of the blocks $I_j$
on any prescribed infinite subsequence of block indices,
however sparse.
\end{theorem}

\begin{proof}
Choose an integer linear form $\ell$ with distinct
coefficients whose values on the indicated starts form
an infinite set. Indeed the $k$ forms with coefficients
$2i+\mathbf1_{\{i=d\}}$, $1\le d\le k$, jointly separate
points. Select a sequence of these starts $w_j$ with
increasing witnessing lengths $N_j$ such that
$\ell(w_j)$ does not occur among $\ell(u_n)$ for
$n\le N_{j-1}$. This is possible since each of the
earlier prefixes is finite.

In the base action of Theorem~\ref{thm:movingdivergence}
shift copy $i$ at $t$ by
\[
            (\ell(t)-\ell(e_i)s(t),s(t)).
\]
Thus the displacement $ne_i$ shifts that copy vertically
by $n$, and each $u\in\Gamma$ shifts all copies
horizontally by $\ell(u)$.
Take independent columns in each $X_i$, each column
a copy of the marked interval process of
\cite[Theorem~10.4, proof]{GoelFlat}. Choose the lengths
so that, at any specified column and all large $j$,
with probability at least $1/j$ each of the $k$
copies is constant on $[1,N_j]$.
Indeed, at scale $b\ge1$ take intervals of length
$2N_{J_b}$ where $J_b=2^{k(b+6)}$, with the marking
probability $2^{-b-3}$ divided by that length.
The same covering count gives probability at least
$2^{-k(b+5)}$ for all $k$ copies when
$J_{b-1}<j\le J_b$. This is at least $1/j$.
The plane fields remain centered and mixing since
they are factors of independent lattice data.
The argument for fixed starts and the vanishing
seminorms is unchanged.

By \eqref{eq:movingmean} it remains to treat the averages
of
\[
     Z_n=\mathbf1_{\{n\equiv1\bmod q\}}D(u_n)
                                      \prod_i X_i(\ell(u_n),n).
\]
The averages of $Y_n(u_n)-\lambda Z_n$ tend to zero
almost surely and in mean square by the conditional
variance bound. The absolute correlations
of $Z_n,Z_m$ are bounded by
$\sup_a|\mathbb E X_1(0,0)X_1(a,m-n)|$, which tends
to zero with $|m-n|$ by plane mixing. Thus the averages
converge to zero in mean square.

By the end of step $j$ reveal all the columns and
axial products $D(u)$ used by the prefix through $N_j$. Conditional
on the preceding step the covering event for column
$\ell(w_j)$ still has probability at least $1/j$.
On that event reveal everything in the current prefix
except $D(w_j)$. In the normalized sum of $Z_n$ the
coefficient of this independent fair sign has absolute
value at least $\delta$, by the choice of $w_j$ and
constancy in the column. Whatever the other terms,
at least one choice of sign gives absolute average
at least $\delta$. Hence the conditional probability
of this deviation given the preceding step is at
least $1/(2j)$. Iterating conditional expectations
bounds the probability of no deviation from steps
$p$ to $r$ by $\prod_{j=p}^r(1-1/(2j))$ for large $p$.
Deviations occur infinitely often almost surely.
A subsequence tends to zero almost surely by mean
square convergence, proving divergence.

In the stated example each new start occupies its
whole first dyadic block. Taking the prefix ending
there gives the required condition with
$\delta=1/(4q)$ for all sufficiently late moves.
\end{proof}

As with the rectangle construction, for this law
independent stationary increments in $\Gamma$ give
zero almost surely by the proof of
Theorem~\ref{thm:stationarymoves}, using $\ell$
for the horizontal shift.

\section{Critical return rates and exceptional generic weights}
\label{sec:criticalreturns}

For a walk $u_n$ and signs $D(a)$ the observations are
$D(u_n)$. The same sign is read on every return to a site.
The return test in Theorem~\ref{thm:localreturns} uses
$L_N=o(N/\log\log N)$ almost surely, where $L_N$
counts returns to the origin. It gives cancellation for
each fixed bounded weight in a construction for commuting
maps. We show why mere boundedness of the normalized
counts fails for such weights. For unweighted products
a different sufficient condition follows by choosing
a short list of coefficient vectors before sampling the
signs. Compare Tal \cite[\S5]{Tal} and Hochman's example in \cite[\S6.2]{Tal}, which construct a generic point of a weakly mixing law with mean cancellation and failed pointwise cancellation; here our explicit bounded-step stationary path reaches the sharp $N/\log\log N$ return rate and both extreme correlations with prescribed entropy and residue constraints. These results leave the unrestricted pointwise
problem for commuting transformations open.

\subsection{A stationary path at the return threshold}
\label{sec:criticalpath}

Write $L_N=\#\{1\le n\le N:u_n=0\}$ for the number
of returns to the initial position $u_0=0$.
We first construct the path in $\mathbb Z$.
Throughout, logarithms without a subscript are natural.
We will also need a small set of periodic words that
approximate a sign read along this path.

\begin{lemma}\label{lem:criticalpath}
There are stationary ergodic increments in
$\{-1,0,1\}$ with partial sums $u_n$, $n\ge1$, such that
almost surely
\begin{equation}\label{eq:logreturn}
 0<\limsup_{N\to\infty}\frac{L_N\log\log N}{N}
 \ \le\ \limsup_{N\to\infty}
 \max_{a\in\mathbb Z}\frac{\log\log N}{N}
           \#\{1\le n\le N:u_n=a\}<\infty .
\end{equation}
There are deterministic periods $P_j$, each dividing
the next, and deterministic sets $\mathcal W_j$ of
$P_j$-periodic sign words with
\[
          |\mathcal W_j|\le 2^{2^j+2j^2},\qquad
          P_j=2^{2^{2^{j+4}}}.
\]
For almost every path, for all sufficiently large $j$
and every function $D:\mathbb Z\to\{-1,1\}$, the word
$(D(u_n))_{1\le n\le\sqrt{P_{j+1}}}$ is $P_j$-periodic
on its domain. It disagrees on at most $\eta_j P_j$
sites of its first period with some member of
$\mathcal W_j$, where $\eta_j\to0$ is deterministic.
\end{lemma}

\begin{proof}
Use compatible uniform residues $x_j\bmod P_j$,
each reducing to the preceding one, with the product
of the successive uniform choices of lifts. Addition
of one is an ergodic probability automorphism $R$.
On each finite quotient the invariant functions are
constant, and conditional expectations on those
quotients exhaust the space.

\paragraph{Constructing the increments.}
At level $j$ put $A_j=2^{j-1}$ and $B_j=16\cdot 2^j$.
Construct an integer-valued function $g_j$ on the
period $P_j$ that differs from the square wave
$A_j\mathbf1_{[P_j/2,P_j)}$ only during the first
$B_j$ sites of each half-period. Start each half
at the preceding height and move one unit toward
the new height on each of the first $A_j$ available
edges of its initial $B_j$ edges. Here an edge
$t\to t+1$ is available if no earlier $g_r$ changes
on it, using the periodic lifts. Stay at the new
height once it is reached. This defines a cyclic
function with values in $[0,A_j]$.
Indeed in any interval of $B_j$ edges the number
already used is at most
\[
           \sum_{r<j} 2 A_r(B_j/P_r+1)<B_j/2 .
\]
The inequality follows from $\sum_{r\ge1}2^r/P_r<1/8$
and $\sum_{r<j}2^r<2^j$. Both half-periods are longer
than $B_j$. Thus the construction is possible.

Now set
\[
 c(x)=\sum_{j\ge1}\big(g_j(x_j+1)-g_j(x_j)\big),
 \qquad
 u_n=\sum_{a=0}^{n-1}c(R^a x).
\]
At most one summand of $c$ is nonzero at each point.
The increments are stationary ergodic and bounded.

\paragraph{Visits.}
On a period of length $P_j$ write
$G_j=\sum_{r=1}^j g_r$, taking periodic lifts.
Every value in $\{0,\ldots,2^j-1\}$ occurs with
frequency between $2^{-j}/2$ and $2\cdot2^{-j}$.
To check this, replace the last $g_j$ by its square
wave. Each preceding value then gives two values
of half its frequency on disjoint ranges, since
$P_{j-1}$ divides $P_j/2$ for $j>1$. Restoring the
ramps changes each frequency by at most $2B_j/P_j$.
Starting with the constant zero, the total error
in the frequencies multiplied by $2^j$ is at most
$\sum_{r\ge1}2^r 2B_r/P_r<1/2$.

Except for finitely many $j$ almost surely, no level
above $j$ changes on the first $\sqrt{P_{j+1}}$ steps,
and no level above $j+1$ changes on the first
$P_{j+1}$ steps. Indeed the probability of a change
at level $r$ in $M$ steps is at most $2M A_r/P_r$.
The two corresponding double sums converge by the
displayed periods. Apply Borel--Cantelli. In the
first window we thus have
\begin{equation}\label{eq:periodwalk}
        u_n=G_j(x_j+n)-G_j(x_j).
\end{equation}
At the end of this window, an integer multiple of
$P_j$, the return proportion is at least $2^{-j}/2$.

For $P_j\le N\le P_{j+1}$ the only additional level
that can move is $j+1$. Remove its ramp windows, of
total length at most $4B_{j+1}$. On each of at most
five remaining intervals the path equals a translate
of the periodic list $G_j$. In an interval of length
$M$ each value occurs at most
$2\cdot2^{-j}(M+P_j)$ times. Hence the maximum visit
proportion through $N$ is $O(2^{-j})$, since
$B_{j+1}/P_j=O(2^{-j})$. On this range $\log\log N$
is bounded above and below by fixed positive multiples
of $2^j$. This proves \eqref{eq:logreturn}.

\paragraph{Approximating words.}
For each $r\le j$ round the initial residue $x_r$
down to a multiple of $P_r/\min(P_r,2^{2j})$.
Use the resulting shifts of $g_r$ independently
without enforcing compatibility. There are at most
$2^{2j^2}$ choices. On one period of length $P_j$,
a nontrivial rounding in digit $r$ changes at most
a fraction $4(B_r/P_r+2^{-2j})$ of the values.
Indeed outside the ramp windows and their enlargements
by the rounding length, both arguments are on the
same constant piece. The sum of these bounds over
$r\le j$ with $P_r>2^{2j}$ tends to zero, by summability
of $B_r/P_r$ and $j2^{-2j}\to0$.
Apply any sign table of length $2^j$ to the sum of the
rounded functions. The unrounded table needed for
\eqref{eq:periodwalk} is $a\mapsto D(a-G_j(x_j))$,
one of the $2^{2^j}$ choices. This gives the claimed
set $\mathcal W_j$ and error.
\end{proof}

\subsection{A generic sign weight at the threshold}
\label{sec:criticalweight}

Let $D(a)$, $a\in\mathbb Z$, be independent fair
signs independent of the path of Lemma~\ref{lem:criticalpath}.
Write $Z_n=D(u_n)$, extending the walk to all integer
times by the same increment rule. A sign word on the
positive integers is generic for a stationary law
if every finite consecutive sign pattern has its
prescribed limiting frequency.

\begin{theorem}\label{thm:criticalweight}
The process $Z$ is stationary ergodic. There is one
deterministic sign word $w$ generic for its law
such that almost surely
\begin{equation}\label{eq:criticalmatch}
 \limsup_N\frac1N\sum_{n=1}^N w_n Z_n=1,\qquad
 \liminf_N\frac1N\sum_{n=1}^N w_n Z_n=-1.
\end{equation}
Nevertheless the same averages tend to zero in
mean square, uniformly over deterministic weights
of modulus at most one. For every fixed nonnegative
integer $d$,
\[
      \lim_{N\to\infty}\sup_{\deg P\le d}
       \left|\frac1N\sum_{n=1}^N w_n e^{2\pi\mathrm i P(n)}\right|=0
\]
with the supremum over real polynomials. In fact this
last conclusion holds for every generic word of the
same law.
\end{theorem}

\begin{proof}
\textbf{The underlying process.}
Use the measure-preserving map taking $x$ to $Rx$
and shifting the sign field through $c(x)$, so its
new value at $a$ is $D(a+c(x))$. This gives
stationarity. For each fixed finite set $E\subset\mathbb Z$,
\[
      \frac1N\sum_{n=1}^N\Pr(u_n\in E)\longrightarrow0
\]
by \eqref{eq:logreturn} and bounded convergence.
For a tensor of a bounded base function and a
centered cylinder in $D$, its correlation with
its $n$-th translate is bounded in modulus by a
constant times the probability above with $E$
the finite difference set of the cylinder indices.
Indeed condition on the base and use disjointness.
Thus the tensor averages tend to zero in $L^2$ by
expanding the square. Tensors constant on the sign
coordinate have the base ergodic limit. Density
gives ergodicity of the skew system and hence of $Z$.
The mean-square assertion follows directly from
$\mathbb E[Z_nZ_m]=\Pr(u_{|n-m|}=0)$, including
the diagonal convention $u_0=0$.

\textbf{A deterministic word.}
For a periodic word $v$ let $d(v)$ be the distance
of its periodic pattern frequencies from the law
of $Z$, measured by the sum over $l\ge1$ of $2^{-l}$
times the maximum absolute discrepancy for a pattern
of length $l$. A change on a fraction $\eta$ of
the period costs at most $\sum_l 2^{-l}l\eta=2\eta$.
For each $j$ consider the random periodic repetition
of the first $P_j$ values of $Z$. Its distance tends
to zero almost surely by Birkhoff applied to the
countably many patterns, since wrapping the word costs
at most $l/P_j$ per pattern of fixed length $l$.
Consequently we can choose deterministic $b_j\downarrow0$
so that these distances are at most $b_j$ eventually
almost surely. For instance choose increasing $j_l$
so the probability of any distance above $1/l$ from
$j_l$ onward is below $2^{-l}$, and take successive
constant thresholds.

From $\mathcal W_j$ keep the words with distance at
most $b_j+2\eta_j$ and include also their negatives.
The law of $Z$ is invariant under negating the whole
word. Thus the same distance bound holds throughout
this list, of size at most $2^{1+2^j+2j^2}$.
Almost surely for all sufficiently large $j$ the list
contains approximations with error fraction at most
$\eta_j$ to both signs of the actual periodic sample
in Lemma~\ref{lem:criticalpath}. In particular the
deterministic lists are nonempty for all large $j$.

Use one stage on the integers in
$[P_j^2,P_{j+1}^2)$. In its first part, up to
$\sqrt{P_{j+1}}$, put one consecutive block per
listed word, starting at $P_j^2$ and multiplying
the left endpoint by $2^j$ for each next endpoint,
using half-open blocks. There is room because
\[
      2\log_2 P_j+j\,2^{1+2^j+2j^2}
               \le \tfrac12\log_2 P_{j+1}
\]
for all large $j$, by the displayed periods.
On each block use the corresponding periodic word
at its \emph{absolute} indices $n$. Fill the rest
of the stage with any one word of that same list,
and use arbitrary signs on the initial finite prefix.

This defines $w$ independently of the sampled path
and signs. For almost every sample each stage
eventually includes a matching and an opposite
block. Their lengths are multiples of $P_j$ and
all their indices lie in the window of periodicity.
Thus the block means of $w_nZ_n$ for the two choices
are at least $1-2\eta_j$ and at most $-1+2\eta_j$,
respectively. The earlier prefix has relative size
tending to zero since the ratio of endpoints is $2^j$.
This proves \eqref{eq:criticalmatch}.

For genericity fix a pattern length $l$. On any
portion of any block the pattern count differs from
the predicted count by at most $2^l(b_j+2\eta_j)$
times its length plus $2P_j+2l$ to account for
partial periods and boundaries. The sum of these
additive errors, even for all blocks of stage $j$,
is $o(P_j^2)$ by the list bound. Thus the total
error through any prefix is sublinear, by summing
the preceding stages and using $P_j^2$ as a lower
bound on the current prefix length. This proves
genericity.

\textbf{Polynomial phases.}
For any generic word the time mean of a product of
finitely many fixed shifts equals the corresponding
moment of $Z$. For an integer list $a=(a_1,\ldots,a_d)$
of positive steps consider the product of shifts
over the subset sums of $a$, counting multiplicity.
The absolute value of its time mean is at most
\[
        \sum_{\varnothing\ne I\subseteq\{1,\ldots,d\}}
                    \Pr\left(u_{\sum_{i\in I}a_i}=0\right).
\]
Indeed $D(0)$ must recur to give nonzero expectation
conditional on the walk. The iterated averages of
this bound over the positive steps vanish. For each
summand use the first averaged index belonging to $I$
and the Ces\`aro return bound with a fixed shift.

For precision, let $B_t(a)$ denote the upper limit
of the supremum of the absolute modulated mean for
this product with polynomial degree at most $t$.
For the empty list the product is just $w_n$.
For $t\ge1$ the block form of van der Corput gives
\[
 B_t(a)^2\le \frac1H+\frac2H\sum_{h=1}^{H-1}
                            (1-h/H) B_{t-1}(a,h).
\]
Indeed replace each term by its length-$H$ forward
average at boundary cost $2H/N$, apply Cauchy--Schwarz
in the time index and expand. The phase difference
has degree at most $t-1$ and the signs are real.
At $t=0$ the modulus is just the absolute time mean.
For any fixed $a$ the preceding return bound on
$B_0(a,h)$ splits into a part for subsets of $a$
and a part of vanishing Ces\`aro mean in $h$.
Let $H$ grow in the inequality. Inductively
$B_t(a)^{2^t}$ is bounded by the displayed return
sum for $a$, using the power mean inequality with
weights summing to at most one. For the empty list
this sum is zero, since $\mathbb E D(0)=0$.
\end{proof}

\subsection{The sharp size of the oscillation at prescribed entropy}
\label{sec:genericentropy}

For $0\le h\le\log 2$ define $\rho_h=1-2H_2^{-1}(h)$
using binary entropy with its inverse in $[0,1/2]$.
Entropy of a stationary sign process means the limit
of its consecutive block entropies divided by length,
which exists by subadditivity.

\begin{theorem}\label{thm:genericentropy}
For almost every realization of $Z$, simultaneously
for every sign sequence $a$ generic for any stationary
sign law of entropy $h$,
\[
    \limsup_N\left|N^{-1}\sum_{n=1}^N a_n Z_n\right|
                                                \le \rho_h .
\]
Conversely for each $h$ there exists a fixed deterministic
sign sequence $a$ generic for an ergodic sign law of
entropy $h$, with the uniform polynomial cancellation
of Theorem~\ref{thm:criticalweight}, such that almost surely
the upper and lower limits of these signed averages
are $\rho_h$ and $-\rho_h$ respectively.
The same chosen sequence satisfies, almost surely
for every integer $q\ge1$ and every residue $r$,
\[
 \limsup_N \frac1N\sum_{\substack{1\le n\le N\\n\equiv r\bmod q}}
      a_n Z_n=\frac{\rho_h}{q},\qquad
 \liminf_N \frac1N\sum_{\substack{1\le n\le N\\n\equiv r\bmod q}}
      a_n Z_n=-\frac{\rho_h}{q}.
\]
The universal upper bound in the first display
concerns the full sequence.
\end{theorem}

\begin{proof}
First $Z$ has zero entropy. The increment process is
a factor of addition on the compatible residues and
has zero entropy. A finite-level approximation has
only finitely many names of any length with a common
bound independent of length. The conditional entropy
of an increment given that approximation can be made
arbitrarily small, controlling the remaining block
entropy by subadditivity. Also $c$ has mean zero since
the partial sums defining it are bounded by one and
have mean zero. Thus $u_n/n\to0$ almost surely by
Birkhoff, so $\max_{n\le N}|u_n|=o(N)$ almost surely
and in mean after division by $N$, using $|u_n|\le n$.
Given the first $N$ increments the cost in entropy
of the observed signs is bounded by $\log 2$ times
the expected number of visited sites. This is
$o(N)$ by the maximum estimate.

Fix any realization generic for this zero entropy law
and any generic word $a$ of entropy $h$. Along a
subsequence attaining a limiting signed correlation
$u$, take a further weak limit of the joint empirical
measures on one-sided words. The limit is stationary
by the boundary estimate. Its marginals have the
prescribed laws. For the two coordinate signs $A,B$
in this joining, $B$ of entropy rate zero, the length
$M$ block of $A$ is recovered from the corresponding
blocks of $B$ and $AB$. Consequently
\[
            h\le H( A_1 B_1)=H_2((1-u)/2).
\]
Indeed the block of products costs at most $M$ times
its single-symbol entropy. This gives $|u|\le\rho_h$.
Only genericity of the realization was needed, an
almost sure property independent of $a$.

Take $a_n=w_n\xi_n$, using the fixed word of
Theorem~\ref{thm:criticalweight} and independent signs
of mean $\rho_h$, independent of $Z$.
Almost every such word is generic for the law
of $Z$ multiplied by independent signs of this bias.
For each fixed pattern, its expected frequency has
the desired limit by genericity of $w$. Its variance
is $O(1/N)$ for fixed pattern length by disjointness
of separated noise windows. Use squares and bounded
interpolation. This law is ergodic: adjoining independent
noise to an ergodic system preserves ergodicity by
the same centered cylinder argument as before.
Its entropy is $h$ by conditioning on the zero
entropy process and bounding the cost of forgetting
it by its block entropy. The polynomial argument in
Theorem~\ref{thm:criticalweight} applies to this law
too, since conditional on the walk and the added
noise the initial scenery sign still has to recur.

Given $Z$, on each prescribed progression the mean of
$w_n Z_n(\xi_n-\rho_h)$ tends to zero almost surely
by the same variance argument. Fix a realization of
$\xi$ with all the stated properties using Fubini
and countability of the progressions. On positive
prefixes approaching the upper limit in
\eqref{eq:criticalmatch}, the fraction of disagreements
of $w_n$ and $Z_n$ tends to zero, so each progression
has signed average normalized by $N$ tending to $1/q$.
The negative subsequence gives $-1/q$. These are
the extreme possible limits before the independent
noise, proving all the assertions.
\end{proof}

\subsection{Joint correlations on arithmetic progressions}
\label{sec:residueprofile}

For $q\ge1$ and $1\le r\le q$ write
\[
   U_{N,r}(a,Z)=\frac qN
      \sum_{\substack{1\le n\le N\\n\equiv r\bmod q}}a_n Z_n ,
   \qquad
   H(u)=H_2((1-u)/2)\quad(-1\le u\le1).
\]
Here we study simultaneous limits, so all $q$ coordinates
must use the same subsequence.

\begin{theorem}\label{thm:residueprofile}
For almost every realization of $Z$, simultaneously
for all $q$ and every sign word $a$ generic for
a stationary law of entropy $h$, every limit point
$u$ of $(U_{N,r}(a,Z))_{r=1}^q$ satisfies
\begin{equation}\label{eq:residueentropy}
       u\in[-1,1]^q,\qquad
                  qh\le\sum_{r=1}^q H(u_r).
\end{equation}
For odd $q$ every vector satisfying
\eqref{eq:residueentropy} is attainable. More precisely,
for each fixed $q,h,u$ as above with $q$ odd there is
a single deterministic sign word $a$, generic for an
ergodic sign law of entropy $h$, with uniform polynomial
cancellation in every fixed degree, such that almost
surely both $u$ and $-u$ are limit points.
\end{theorem}

\begin{proof}
\textbf{Upper bound.}
Fix any realization generic for the zero entropy law
of $Z$. Along the indicated subsequence take a limiting
stationary empirical joining of the two words and the
cyclic coordinate $n\bmod q$. Write $A,B$ for the
two sign coordinates and $C$ for the cyclic one.
Then $\mathbb E(AB\mid C=r)=u_r$. The entropy of
$M$ consecutive letters of the first word in this
joining is at most the block entropy of the second,
plus $\log q$, plus $M H_{\rm Sh}(AB\mid C)$, where the last
quantity denotes conditional Shannon entropy times $M$.
Indeed the initial residue specifies all residues and
the signs are recovered using the products. Divide by
$M$ and let $M$ increase to get \eqref{eq:residueentropy}.
This argument uses only genericity of the realization,
so the exceptional set is common.

\textbf{Genericity on blocks.}
Write $\mu$ for the law of $Z$ and $S$ for its shift.
If $q$ is odd the $q$-th power of the base rotation
is ergodic on every finite quotient and hence on the
inverse limit. The centered cylinder proof of
Theorem~\ref{thm:criticalweight} applies to the $q$-th
power as well, since restricting the nonnegative
return probabilities to multiples of $q$ increases
their Ces\`aro means by at most a factor $q$ at the
corresponding lengths. Thus $\mu$ is ergodic for $S^q$.

Take the fixed matching word $w$ from that theorem.
Its consecutive nonoverlapping blocks of length $q$
starting at $1,1+q,\ldots$ are generic for the
corresponding block law $\nu$ of $\mu$.
Indeed any limiting empirical measure at these starts
is $S^q$-invariant and the average of its first $q$
translates is $\mu$. Extremality for $S^q$ forces
each translate to be $\mu$. Here and below one may
extend the deterministic word arbitrarily to negative
indices, since a fixed finite window sees a vanishing
boundary fraction.

\textbf{Choosing the entropy.}
We construct a deterministic word $\xi$ of sign blocks
of length $q$ whose coordinates have time means $u_r$.
The joint sequence of blocks of $w$ and $\xi$ will
be generic for a product law $\nu\times\theta$ which
is ergodic, with $\theta$ of entropy $qh$ per block.

For $h>0$ let $\pi$ be the product law of $q$ signs
of means $u_r$. Use a stationary Markov chain of
blocks, keeping the current block with probability
$1-t$ and drawing independently from $\pi$ otherwise.
Its entropy per step is
\[
        \sum_x\pi(x) H_{\rm Sh}((1-t)\delta_x+t\pi),
\]
by the chain rule, where $H_{\rm Sh}$ denotes Shannon
entropy on the block alphabet. This continuous
function goes from zero to $\sum_r H(u_r)$, so some
$t>0$ gives $qh$. The chain is mixing by independent
refreshment. Its product with the ergodic block law
$\nu$ is ergodic. Almost every sample of the chain
works with the fixed block sequence of $w$. For a
joint cylinder the expected frequency converges to
the product probability by genericity of $w$ on blocks.
The variance is $O(1/N)$ over $N$ starts, since the
covariance of separated finite windows is bounded
by the probability of no refresh in their gap.
Use squares, bounded interpolation and countability.

For $h=0$ take a circle rotation by an irrational
$\alpha$ such that no $e^{2\pi\mathrm i l\alpha}$,
$l\ne0$, is an eigenvalue of the block shift on
$\nu$. This is possible by separability.
In coordinate $r$ read a sign equal to one on an
interval of length $(1+u_r)/2$ and negative otherwise.
The resulting block law has entropy zero, since $N$
readings cut the circle at at most $2qN$ endpoints.
Any rotation orbit is jointly generic with the
given block word of $w$ for the product law before
this coding. Indeed any limiting joining projects
to Haar measure by equidistribution and to $\nu$
by genericity. Conditioning a nonconstant circle
character on the block process gives an eigenfunction
with its rotation eigenvalue or zero, so the joining
is the product. The same Fourier argument applied to
invariant functions proves ergodicity of the product.
Cylinder tests after the coding have boundary of
measure zero. This gives the required $\xi$ also
at zero entropy.

\textbf{Returning to letters.}
Take $a_n=w_n\xi_n$ after unpacking the blocks.
Its block law is ergodic and has entropy $qh$,
since the other independent block process has zero
entropy and the product together with that process
recovers $\xi$. The word is generic in letters for
the law obtained by averaging the $q$ possible shifts
of this concatenation. Indeed for each residue every
fixed letter window is a block cylinder. The averaged
law is ergodic for the single shift since an invariant
event is invariant for the block shift and has the
same probability in each phase. Its entropy per
letter is $h$ by the chain rule, as recording the
initial phase and including at most two boundary
blocks has bounded cost for fixed $q$.

This law is the law of $Z$ multiplied by an independent
sign process, since the law of the unpacked first
factor is $\mu$ in every phase. Thus the polynomial
cancellation argument of Theorem~\ref{thm:criticalweight}
applies unchanged. Finally on prefixes where $w$ agrees
with $Z$ up to a vanishing fraction, the same holds
inside each of the $q$ progressions. Their simultaneous
correlations for $a$ tend to the means $u_r$. The
opposite prefixes give $-u$. The word is fixed before
the sample of $Z$ is drawn.
\end{proof}

In particular the largest possible absolute coordinate
for odd $q$ is $\rho_{h_*}$ with
$h_*=\max(0,qh-(q-1)\log 2)$, by taking every other
coordinate zero.

\paragraph{Any prescribed modulus with adapted periods.}
For any fixed $q$, including even $q$, the same
conclusions hold for a path constructed using a prime
$p$ coprime to $q$ and periods
$P_j=p^{2^{2^{j+4}}}$ instead. Here the path law may
depend on $q$. We record the changes for odd $p$.
Cut each period at $\lfloor P_j/2\rfloor$ and use
the same two ramps. The unused-edge estimate is
unchanged. In counting visits before restoring
the ramps, the frequency of each old value on
either piece, divided by the full period length,
differs from half its old frequency by at most
$2P_{j-1}/P_j$, with $P_0=1$, by counting full
periods and the remainder. The accumulated normalized
error is still less than $1/2$, since
\[
 \sum_{j\ge1}2^j(2B_j+2P_{j-1})/P_j<1/2
\]
by the same growth, using $P_j\ge P_{j-1}^2$ for
$j\ge2$. The square roots are integral multiples
of the preceding periods. For the rounding, when
$P_r>2^{2j}$ partition the residues into $2^{2j}$
successive intervals of lengths differing by at
most one and use their left endpoints. This at most
doubles the former rounding length and leaves the
cardinality bound unchanged. The two exceptional
window sums still converge, and the available
base-two logarithms of periods in the stage estimate
have only increased by the common factor $\log_2 p$.
All arguments thus apply, now with the $q$-th power
ergodic by coprimality.

\subsection{An obstruction to removing the weights}
\label{sec:jumpreturns}

For this section let $\Gamma$ be a countable abelian group, $R$ the
shift on a two-sided stationary process of increments
$c=(c_j)_{j\in\mathbb Z}$ in $\Gamma$, and put
\[
    u_n=\sum_{j=0}^{n-1}c_j,\qquad
    L_N(c)=\#\{1\le n\le N:u_n=0\}.
\]
Independently take a probability space with a
measure-preserving action $V$ of $\Gamma$ commuting
with probability automorphisms $T_1,\ldots,T_k$,
which also commute with each other. Independently
of everything else take independent fair signs
$(D(a))_{a\in\Gamma}$.

\begin{theorem}\label{thm:jumpreturns}
Suppose $k\ge3$ and
\begin{equation}\label{eq:thirdlog}
       L_N(c)\frac{\log\log\log N}{N}\longrightarrow0
                                 \quad\text{almost surely}.
\end{equation}
For any fixed real unit-ball inputs $f_i$, positive
integer $q$ and residue $r$, almost surely
\[
 A_N=\frac1N\sum_{n=1}^N \mathbf1_{\{n\equiv r\bmod q\}}
            D(u_n)\prod_{i=1}^k f_i(T_i^n V^{u_n}z)
                           \longrightarrow0.
\]
In particular for the sign construction of
\cite[Theorem~4.1]{GoelFlat}, independent stationary
increments in the subgroup of coordinate sum zero
satisfying \eqref{eq:thirdlog} give almost sure
convergence to zero of the unweighted averages of
the corner products at starts $u_n$.
\end{theorem}

\begin{proof}
\textbf{Few large coefficients.}
Write $p_N(a)=N^{-1}\#\{1\le n\le N:u_n=a\}$ and
$\ell_N=\log\log\log N$ for sufficiently large $N$.
For each $\eta>0$ almost surely
\begin{equation}\label{eq:largemass}
       \sum_{p_N(a)>\eta/\ell_N}p_N(a)\longrightarrow0.
\end{equation}
Call an origin good if $L_M\le\eta M/(4\ell_M)$ at
all $M\ge K$. By \eqref{eq:thirdlog} and Birkhoff,
the limiting proportion of bad origins among $R^n c$
tends almost surely to zero as $K$ increases.
For a given site, count good visits up to $N$ from
its first good visit. There are at most
$1+\eta N/(4\ell_N)$, since later visits are returns
of the path from that origin. Thus for large $N$ at
least half the visits to each site in \eqref{eq:largemass}
are bad. Let $K$ increase to obtain the claim.

\textbf{Jumps before sampling the signs.}
Conditional on $c,z$, write $A_N=\sum_a b_N(a)D(a)$,
so $|b_N(a)|\le p_N(a)$. For any finite length menu
meeting $B$ dyadic ranges and $0<t\le1$ let $J_t(b)$
be the largest number of disjoint ordered intervals
of lengths in the menu on which the endpoint vectors
differ in $\ell^2(\Gamma)$ by more than $t$.
Intervals may share endpoints. Then for some $d_k$
\begin{equation}\label{eq:coefficientjumps}
      \mathbb E J_t(b)\le C_{k,q}
                  \big((1+\log(2B))/t\big)^{d_k}.
\end{equation}
Indeed any such jump yields, with conditional
probability at least $3/16$, a scalar jump of $A_N$
larger than $t/2$. The sign sum has second moment the
squared vector norm and fourth moment at most three
times its square. Apply Cauchy--Schwarz on the event
where its square exceeds a quarter of the second
moment. Select an attaining list before sampling
$D$, then sum these probabilities. No independence
between jumps is required.

For the resulting scalar jump count use
\cite[Theorem~4.1]{GoelJumps}. To check its hypotheses
adjoin a uniform residue $a_0$ modulo $q$. Map $i$
advances $c$ by $R$, shifts the sign array by $c_0$,
acts on $z$ by $T_i V^{c_0}$ and adds one to $a_0$.
The maps preserve the product measure and commute
since both orders use displacement $c_0+c_1$.
Use the indicated inputs, multiplying the first by
the sign at zero and the indicator that the residue
equals $r$. On $a_0=0$ the averages are precisely
$A_N$. Conditioning costs at most a factor $q$ in
the first moment of the jump count. The cited bound
is polynomial in $1/t$ and $1+\log(2B)$, giving
\eqref{eq:coefficientjumps}.

\textbf{Testing representatives.}
Group lengths by $2^s\le\lfloor\log_2 N\rfloor<2^{s+1}$.
In each dyadic range of this group use a grid of
$O(s)$ lengths including the first, with gaps at most
twice the lower endpoint divided by $s$, also to
the end of the range. On the ordered grid choose
the first vector, then the first later vector at
distance greater than $1/s$ from the last chosen,
and repeat. Every grid vector is within $1/s$ of
a chosen representative. The number selected is at
most $1+J_{1/s}(b)$ on this menu. By
\eqref{eq:coefficientjumps} with $B=2^s$, Markov's
inequality and Borel--Cantelli, almost surely in $c,z$
it is at most $s^A$ eventually for some fixed $A$.

Fix such $c,z$ also satisfying \eqref{eq:largemass}
for every positive rational $\eta$. For a fixed
$\epsilon>0$ the conditional probability that a
grid sum differs from its representative by more
than $\epsilon$ anywhere in the group is at most
\[
         O(s2^s)\exp(-\epsilon^2 s^2/2)
\]
by the exponential bound for sums of independent
fair signs. This is summable. At the representatives
discard sites with $p_N(a)>\eta/\ell_N$. This costs
$o(1)$ uniformly in the group by \eqref{eq:largemass}.
The remaining squared coefficient norm is at most
$\eta/\ell_N$, as the sum of absolute coefficients
is at most one. For large $s$, $\ell_N\ge(\log s)/2$.
The conditional probability of a remaining sum
larger than $\epsilon$ in modulus anywhere on the
representative list is at most
\[
                  2s^A\exp(-\epsilon^2\log s/(4\eta)).
\]
Choose a positive rational $\eta$ sufficiently small
to make this summable. Borel--Cantelli and a countable
sequence $\epsilon\downarrow0$ give convergence on
the grids. The bound on the summands fills the gaps
with error $O(1/s)$. Integrate over $c,z$.

Finally, for the stated corner construction condition
on the independent increment path. By
Theorem~\ref{thm:movingcorner} and \eqref{eq:movingmean} the corner
products have independent centered errors given the
path, base and axial signs. Their averages tend to
zero by the square subsequence argument. Their means
are a constant times the summands treated above with
the residue adjustment absorbed in the inputs and
$V$ the restricted lattice action. This proves the
last assertion.
\end{proof}

\subsection{Weights along commuting trajectories}
\label{sec:weightdistance}

For bounded scalar sequences put
\[
 d_1(a,b)=\limsup_N\frac1N\sum_{n=1}^N|a_n-b_n|.
\]
Let $\mathcal G$ be the class of fixed bounded complex
sequences $b$ such that $N^{-1}\sum_{n=1}^N b_n Z_n$
converges almost surely for the stationary process of
Theorem~\ref{thm:criticalweight}.

\begin{theorem}\label{thm:weightdistance}
For any finite family of commuting probability
automorphisms $S_i$ and bounded measurable functions
$f_i$, almost every starting point $x$ gives a word
\[
                b_n(x)=\prod_i f_i(S_i^n x)
\]
in $\mathcal G$. This class contains every fixed
polynomial phase, all their finite linear combinations
and all bounded limits in $d_1$ of such combinations.

For every $0\le h\le\log 2$ the deterministic word $a$
of Theorem~\ref{thm:genericentropy} can be chosen to
satisfy
\[
                  \min_{b\in\mathcal G}d_1(a,b)=\rho_h .
\]
For $d_1$ this minimum can be attained by a sign word
generic for independent fair signs. The minimum also
equals $\rho_h$ for the supremum norm and for every
upper Ces\`aro $L^p$ pseudometric
$d_p(a,b)=\limsup_N(N^{-1}\sum_{n\le N}|a_n-b_n|^p)^{1/p}$,
$1\le p<\infty$, using a bounded real minimizer. In particular for $h<\log 2$
and each fixed system and tuple as above, almost surely
in $x$ the distance from $a$ to $b(x)$ is at least
$\rho_h$. In contrast almost every sample from the
stationary law for which $a$ is generic belongs to
$\mathcal G$.
\end{theorem}

\begin{proof}
Use Theorem~\ref{thm:jumpreturns} with $\Gamma=\mathbb Z$,
the increments from Lemma~\ref{lem:criticalpath},
trivial action $V$ and modulus one. The return
hypothesis holds because $\log\log\log N=o(\log\log N)$.
Pad the tuple with identity maps and constant inputs
if necessary, normalize, and split into real and
imaginary parts. Fubini gives the first assertion.
In particular this applies to almost every sample
of a stationary sign process, using the two-sided
shift. Every member of $\mathcal G$ has limit zero
by the uniform mean-square bound after scaling.
The class is linear and closed among bounded sequences
for $d_1$ by the triangle inequality.

To see the statement about a prescribed phase, realize
$\exp(2\pi\mathrm i \alpha n^d)$ for $d\ge1$ on the
Haar torus of lower coefficients of the polynomial
\[
        Q(t)=(\alpha/d!)t^d+\sum_{j=0}^{d-1} x_j t^j .
\]
The maps translating the argument by $l$, $0\le l\le d$,
are commuting triangular affine automorphisms
preserving Haar measure. Use the characters of $x_0$
with exponents $(-1)^{d-l}\binom dl$. Their product
at time $n$ gives the desired phase at every point
by the finite difference identity. Constant phases
and products on separate tori give all polynomials.
The almost sure assertion already proved suffices
since the trajectory here is deterministic.

For any $b\in\mathcal G$, evaluate on a realization
where its limit is zero and the extremal limits for
$a$ hold. The triangle inequality gives $d_1(a,b)\ge
\rho_h$. For equality, in the choice of noise in
Theorem~\ref{thm:genericentropy} also draw fair signs
$\zeta_n$ by the same independent uniform thresholds
as $\xi_n$, so $\Pr(\zeta_n\ne\xi_n)=\rho_h/2$.
The word $b_n=w_n\zeta_n$ has independent fair law,
hence is almost surely generic for that law and in
$\mathcal G$. The strong law gives $d_1(a,b)=\rho_h$.
For the other distances also put
$b'_n=w_n(\xi_n-\rho_h)$. Almost surely in the noise,
$b'\in\mathcal G$ by Fubini and the same conditional
variance estimate as in Theorem~\ref{thm:genericentropy}.
Now $|a_n-b'_n|=\rho_h$ for every $n$. Each of the
indicated distances dominates $d_1$ by the power
mean inequality. Fix one joint realization satisfying
all these conclusions.
\end{proof}

\subsection{Consequences for repeated signs}
\label{sec:applythreshold}

\begin{theorem}\label{thm:applythreshold}
Fix $k\ge3$, $q\ge k$, $0\le h_0<\log 2$ and
$0\le h<\log 2$. Take the free ergodic stationary sign
field $y$ of entropy per site $h_0$ from
\cite[Theorem~4.1]{GoelFlat} with one-point base
and all inputs one. Independently take the stationary
ergodic increments of Lemma~\ref{lem:criticalpath}
and displace each start by $u_n v$, $v=e_2-e_1$.
For the resulting products
\[
        Y_n=\prod_{i=1}^k y(u_nv+ne_i),\qquad
        \lambda=(1-h_0/\log 2)\lfloor q/k\rfloor/q,
\]
the unweighted averages tend to zero almost surely.
For the deterministic word $a$ from
Theorem~\ref{thm:weightdistance} at entropy $h$,
almost surely the upper and lower limits of
$N^{-1}\sum_{n=1}^N a_nY_n$ are $\lambda\rho_h/q$
and $-\lambda\rho_h/q$. These weighted averages
converge to zero in mean square.

The products $Y_n$ are ordinary products from one
common start for $k$ commuting probability
automorphisms. Thus the weighted conclusion concerns
a fixed repeated observation on a commuting system.
The entropy $h_0$ refers to the field before the
displacements.
\end{theorem}

\begin{proof}
Use the maps of the proof of Theorem~\ref{thm:stationarymoves}:
on the path and field they shift the increment
sequence by one and translate the field by
$e_i+c_0 v$, where $c_0$ is the initial scalar
increment. They commute since the increments are
shared, and each preserves the product law.
By Theorem~\ref{thm:movingcorner} and \eqref{eq:movingmean} conditional
on the path and axial signs, the products are
independent with means
$\lambda\mathbf1_{\{n\equiv1\bmod q\}}D(u_n)$,
where $D(m)$ is the axial sign product at $mv$.
The latter are independent fair signs indexed
by $m\in\mathbb Z$, independent of the path.
For each fixed bounded weight the centered error
averages vanish in mean square and almost surely
by the variance estimate along squares and bounded
interpolation. The unweighted conclusion now follows
from Theorem~\ref{thm:jumpreturns}. The weighted
conclusions follow from Theorems~\ref{thm:criticalweight}
and~\ref{thm:genericentropy}.
\end{proof}

For these constructed fields the almost sure zero
limit for \emph{every fixed} bounded weight, with
weight-dependent null set, under the condition
$L_N\log\log N/N\to0$ from
Theorem~\ref{thm:localreturns} therefore cannot be
extended to mere boundedness of that expression.
The unweighted assertion has the weaker sufficient
hypothesis \eqref{eq:thirdlog}. The ordinary
unrestricted pointwise convergence problem remains open.

\section{Strictly ergodic weakly mixing return times with arbitrary joinings}
\label{sec:strictlyergodic}

Bourgain's return times theorem gives universal weights
at almost every source point. Can one use every point
for continuous observations in a uniquely ergodic system
or under weak mixing? These are Questions 2.17 and 2.18
of \cite{AP}, attributed there to Assani and Host,
respectively. We give a negative answer even with both
hypotheses, minimality and zero entropy. Our target can
be the very same system with the same continuous sign
observation. The combination matters. Under unique ergodicity
alone Robinson's example, recalled in \cite[p.~3]{Fan},
already gives a divergent exponential twist, hence a
rotation partner witnessing failure. Under weak mixing
alone a full Bernoulli shift even contains points with
divergent unweighted means. Our example has uniform
polynomial cancellation, consistent with
\cite[Theorem~A]{Fan}, and still fails the return
times test.

\paragraph{The exceptional points.}
For the sign shift $S$ with support $K$ constructed
below, there is a single dense $G_\delta$ set $E\subset K$,
$\nu(E)=0$, such that for every $a\in E$ and
$\nu$-almost every $z$,
\[
       \limsup_N\frac1N\sum_{n=1}^N a_n z_n=1,\qquad
       \liminf_N\frac1N\sum_{n=1}^N a_n z_n=-1.
\]
Theorem~\ref{thm:supportmatch} builds one such point.
Theorems~\ref{thm:supportall} and~\ref{thm:timelimits}
give the joint laws and the normalized paths. The
exceptional null set of partners may depend on $a$ and
the partner system. The subsequence may depend also
on the sampled partner and the prescribed law.

In fact with the same $a$ and almost every $z$, for
\emph{every} nonconstant continuous complex $f$ on $K$
the averages of $f(S^n a)\overline{f(S^n z)}$ diverge.
The diagonal and product joinings respectively give
the distinct limits $\int|f|^2\,d\nu$ and
$|\int f\,d\nu|^2$ since $\nu$ has full support.

\paragraph{Comparison with earlier examples.}
Hochman's tall covers in \cite[\S6.2, Theorem~11]{Tal}
give distinct empirical limits for a generic point paired
with almost every sample. Tal \cite[\S5]{Tal} uses this
method to separate mean and pointwise cancellation for
a generic point of a weakly mixing law. These statements
do not require a minimal uniquely ergodic support. The
lifting theorem of \cite[Theorem~1.3]{DW} starts with
a joining and a prescribed second point, assuming weak
specification on the first system. Here one first point
works for all joinings with almost every second point.

We adapt the stationary walk of
Lemma~\ref{lem:criticalpath} and Theorem~\ref{thm:criticalweight}.
An irregular clock removes eigenvalues while retaining
long intervals of periodic approximation. We copy lists
of sample trajectories into words of two consecutive
lengths and modify a sign observation on small sets to
put these words in the support. The distance estimate
following Theorem~\ref{thm:oddtests} uses the jump bound
of \cite{GoelJumps}. Compare also the example of Thouvenot and Weiss as reported by Brokering Pinilla and Krause \cite[pp.~6--7]{BPK} (which also investigates quantitative uniformity-norm rates; we make no rate claim here), the general F\o{}lner lifting theorem of Downarowicz \cite[Theorem~1.4]{Dow} alongside \cite[Theorem~1.3]{DW}, and \cite[Theorem~2.20]{AP} showing that our minimal example lacks Lebesgue spectrum. The unrestricted almost everywhere
convergence question for unweighted commuting products of three or more maps
remains open. Theorem~\ref{thm:atomic} treats the opposite
phenomenon of pointwise cancellation at an exceptional
point with an atom in the coordinate spectrum.

\subsection{A weakly mixing system with short lists of trajectories}
\label{sec:tracking}

We change both the periods and the clock in
Lemma~\ref{lem:criticalpath} and Theorem~\ref{thm:criticalweight}.
The larger periods allow arbitrarily many trajectories
to be matched on consecutive pieces. The clock ensures
weak mixing and provides nested partitions of each orbit.

\paragraph{The clock.}
Let $s$ consist of compatible residues $s_j$ modulo
\[
            P_j=2^{2^{(j+1)2^{j+4}}},\qquad j\ge1 ,
\]
with uniform marginals and law $\sigma$. Let $R$ add one.
The rotation is ergodic by its finite cyclic factors.
Choose two interleaved sequences of indices
\[
       r_1<l_1<r_2<l_2<\cdots,\qquad
       l_i>r_i+1,\qquad \log_2 P_{r_i+1}\le 2^{l_i}.
\]
Choose each $l_i$ sufficiently large after $r_i$.
Write $\mathcal R=\{r_i:i\ge1\}$ and call the $l_i$
the selected indices. Represent residues by integers
starting at zero. For $r\in\mathcal R$ put
\[
    E_r=\{s:s_r=P_r-1,\ s_{r+1}<P_{r+1}/2\},
       \qquad H(s)=1+\sum_{r\in\mathcal R}\mathbf1_{E_r}(s).
\]
These events are disjoint, since a higher event forces
$s_{r+1}=P_{r+1}-1$. Their probabilities are $1/(2P_r)$.
Over $s$ put $H(s)$ levels $h=0,\ldots,H(s)-1$, giving
the resulting space the normalized product of $\sigma$
and counting measure restricted to these levels.
Write $x=(s,h)$ and let $U$ go up one level or, from the
top, move to $(Rs,0)$. This is a probability automorphism.

Here is a direct weak mixing check. The return map to the
bottom level is $R$, so $U$ is ergodic. An eigenfunction
of eigenvalue $\xi$ may be taken of modulus one. Its
restriction $b$ to the bottom satisfies
\[
 \frac{b(R^{P_r}s)}{b(s)}
         =\xi^{\sum_{i=0}^{P_r-1} H(R^i s)} .
\]
The left side tends to one in probability as $r$ tends
to infinity in $\mathcal R$, by approximation on finite
quotients. The exponent from the constant and levels
below $r$ is a deterministic integer $p_r$, by periodicity.
The level $r$ contributes zero or one with equal probabilities,
since it occurs at most once and has expected count $1/2$.
Higher levels intervene with probability at most
$P_r\sum_{t>r}1/(2P_t)=o(1)$. Hence both $\xi^{p_r}$
and $\xi^{p_r+1}$ tend to one. This forces $\xi=1$,
proving weak mixing.

For a selected $l=l_i$ set $Q_l=\sqrt{P_{l+1}}/2$.
It is an integer divisible by $P_l$ and divides $P_{l+1}$.
Cut an orbit of $U$ at every visit to
$h=0,\ s=0\bmod Q_l$. Successive cuts enclose
$Q_l$ base sites with their levels. Events with
$r\le r_i$ contribute exactly $Q_l/(2P_r)$ extra
levels each. A higher event can occur only above the
last site, since it requires $s_r=P_r-1$ and $Q_l$ divides $P_r$.
Thus the two possible lengths are $M_l,M_l+1$, where
\[
     M_l=Q_l\left(1+\sum_{r\in\mathcal R,\ r\le r_i}
                                     \frac1{2P_r}\right),
       \qquad Q_l\le M_l\le\sqrt{P_{l+1}}.
\]
These cuts are measurable, covariant under time translation
and nested as $l$ increases. The probability of being
among the first $b$ positions of a block is at most
$b/M_l$, since the first $M_l$ translates of the cut
set are disjoint.

\paragraph{Sampling independent signs.}
Set $A_j=2^{j-1}$ and $B_j=16\cdot2^j$. On the
$j$-th cycle use the square wave with value zero on
the first half and $A_j$ on the second. Smooth each
transition by starting the half at the previous height
and moving one unit toward the new height on each
of the first $A_j$ edges unused by earlier levels,
lifted periodically. Call the result $g_j$.
The transitions fit in the initial $B_j$ edges of
each half since earlier levels use at most
$\sum_{r<j}2^r(B_j/P_r+1)<B_j/2$ of those edges.
Write $G_j$ for the sum of the first $j$ functions
on the $j$-th cycle. Put
\[
       e(s)=\sum_{j\ge1}(g_j(s_j+1)-g_j(s_j)),
       \qquad v_m(s)=\sum_{i=0}^{m-1}e(R^i s).
\]
The increments are in $\{-1,0,1\}$ since at most one
level moves on an edge. In tower time put
\[
       c(x)=\mathbf1_{\{h=H(s)-1\}}e(s),\qquad
       u_n(x)=\sum_{t=0}^{n-1} c(U^t x)=v_{k_n}(s),
\]
where $k_n$ counts the moves to the next base site
during those $n$ steps. Take independent fair signs
$D(t)$, $t\in\mathbb Z$, independent of $x$, write
$\theta_a D(t)=D(t+a)$, and set
\[
             T(x,D)=(Ux,\theta_{c(x)}D).
\]
This is a probability automorphism for the product
law $\mu$ of $X=(x,D)$. The cuts above are unchanged
by $J(x,D)=(x,-D)$.

For $\sigma$-almost every $s$ and all large $j$,
no ramp above $j$ moves up to $\sqrt{P_{j+1}}$ base
steps and none above $j+1$ moves up to $P_{j+1}$
base steps. Indeed ramp $r$ moves in $M$ steps
with probability at most $2^r M/P_r$. For the two
windows the sums over $j$ and the indicated $r$
converge since $P_{j+1}\ge P_j^2$ and each summand
is at most $2^r/\sqrt{P_r}$. Thus in the shorter window
\begin{equation}\label{eq:shortwalk}
                 v_m=G_j(s_j+m)-G_j(s_j).
\end{equation}
On a full period the maximum frequency of any value
of $G_j$ is at most $2\cdot2^{-j}$. Before smoothing
the last wave the preceding maximum is halved by
divisibility and the disjoint ranges in the two halves.
Smoothing costs at most $2B_j/P_j$ in frequency,
and $\sum_j 2^j 2B_j/P_j<1$.

For $P_j\le N\le P_{j+1}$ discard from $1,\ldots,N$
the ramp windows of level $j+1$, of total length at
most $4B_{j+1}$. The remaining base path comprises
at most five intervals on which it is a translate
of the $G_j$ list. Counting full periods and allowing
one more period per interval bounds the number of
occurrences of any one value by
$4B_{j+1}+2\cdot2^{-j}(N+5P_j)$, including the
discarded sites. The tower marginal on $s$ has
density at most two relative to $\sigma$. The count
$k_n$ lies in $[0,N]$ and takes each value at most
twice. Hence almost surely for all large $j$,
\begin{equation}\label{eq:visitbound}
  \max_t \frac1N \#\{1\le n\le N:u_n=t\}=O(2^{-j})
               \qquad(P_j\le N\le P_{j+1}).
\end{equation}
In particular the left side times $\log\log\log N$
tends to zero since $\log\log\log P_{j+1}=O(j)$.

The skew system is weakly mixing as well. For a
product of a bounded base function and a centered
function of finitely many signs, the absolute
correlation with its $n$-th translate is at most
a constant times the probability that $u_n$ belongs
to the finite difference set of the sign indices.
This follows by conditioning on the base.
These probabilities have vanishing Ces\`aro mean
by \eqref{eq:visitbound} and bounded convergence.
Thus the product is orthogonal to each eigenfunction,
as seen by expanding the squared norm of its averages
modulated by any character. Such products span a dense
subspace of the orthogonal complement of the tower
factor. On that factor we proved weak mixing above.

For a finite-valued measurable function
$F$ on this system, let $F_n(X)=F(T^n X)$.
The distance of two trajectories on a finite integer
interval is the fraction of positions where they differ.

\begin{lemma}\label{lem:tracking}
Fix $F$, $0<\delta<1$ and a set of full measure
from which to choose samples. For every sufficiently
large selected $j=l_i$ there are at most $2^{4\cdot 2^j}$ samples
from that set with the following property.
For $X$ in a set of measure at least $1-\delta$,
one of the samples $X'$ satisfies simultaneously
\[
   \frac{\#\{n\in[L,M]:F_n(X)\ne F_n(X')\}}{M-L+1}
       \le\delta
       \qquad(P_j^2\le L\le M/2,\ M\le\sqrt{P_{j+1}}).
\]
The list and the set may depend on $j$.
\end{lemma}

\begin{proof}
Choose a reading $G$ on a single finite residue
coordinate $s_a$, the level $h$ and the signs $D(b)$ for $|b|\le B$,
with the same alphabet as $F$ and
$\mu(F\ne G)<\delta/16$.
By Birkhoff, except on a set of measure tending to zero,
all prefix disagreement fractions at lengths at least
$P_j^2$ are at most $\delta/8$. Hence $F,G$ differ
on a fraction at most $\delta/4$ on any of the
indicated intervals.
Also require \eqref{eq:shortwalk} for the first
$\sqrt{P_{j+1}}$ base steps and exclude any event
$E_r$ with $r>r_i$ at the initial base site or
over those steps. These restrictions lose measure
tending to zero. For the events this follows from
\[
  2(1+\sqrt{P_{j+1}})\sum_{r\ge j+1}1/(2P_r)\to0 .
\]
Record $s_{r_i+1}$ and $h$ exactly, with $r_i+1\ge a$.
They determine the trajectory of the level and the
residue $s_a$ and all the counts $k_n$ in the window
by using the roof truncated through $r_i$. Over
$P_j$ successive base sites the truncated clock uses
a fixed number of steps in $[P_j,2P_j]$, since its
base period divides $P_j$. After that many steps
the truncated clock returns to its initial phase
and the base count has increased by $P_j$.
Record in addition the table
\[
          t\longmapsto D(t-G_j(s_j)),
                  \qquad -B\le t\le 2^j-1+B.
\]
Round the initial residues of the $j$ periodic ramps
as in the proof of Lemma~\ref{lem:criticalpath}.
That is, round each $s_r$ down to a multiple of
$P_r/\min(P_r,2^{2j})$, allowing incompatible rounded
residues. There are at most $2^{2j^2}$ choices.
For $P_r>2^{2j}$ this changes a fraction at most
$4(B_r/P_r+2^{-2j})$ of the $r$-th ramp values by
enlarging both transition windows by the rounding
length. The sum over such $r\le j$ tends to zero by
summability of $B_r/P_r$ and $j2^{-2j}\to0$. The sum
of the rounded ramps thus differs from the true sum
at $s_j+m$ on a fraction at most $\eta_j\to0$ of
the base period, uniformly in the initial residues.
Evaluate this approximation at $m=k_n$ and use
the table with center given by the rounded sum.
By \eqref{eq:shortwalk} all signs are then exact
outside the disagreement positions. The resulting
approximation is periodic in tower time with the
truncated period just described. Each base position
occurs at most twice per period, counting also a
possible split of the initial site at the ends.
Hence on any interval in the statement the fraction
of errors for $G$ is at most $2\eta_j+4/P_j$ by
allowing two partial periods. For large $j$ this
is at most $\delta/4$.

The record count is at most
\[
   2P_{r_i+1} 2^{2^j+2B+2j^2}\le 2^{4\cdot2^j}
\]
for large selected $j$ by the choice of $l_i$.
Intersect the retained set with the prescribed conull
set. Select one point in each nonempty record class.
Two points in the class have distance at most $\delta$
by comparison with their common approximation.
The retained set has measure at least $1-\delta$
as claimed.
\end{proof}

\subsection{Odd observations and typical products}
\label{sec:oddtests}

On the system in Section~\ref{sec:tracking} call
an observation $F$ odd if $F(x,-D)=-F(x,D)$
almost surely. Let $F$ be an odd sign and let
$\nu$ denote its two-sided name law. Write $K$
for the support of $\nu$ in the sign shift.
A generic word for $\nu$ is one with the limiting
frequencies prescribed by $\nu$ for every finite pattern.
Uniform genericity means convergence on intervals of
length tending to infinity, uniformly in their positions.

\begin{theorem}\label{thm:oddtests}
The law $\nu$ is weakly mixing and has entropy zero. For any fixed finite
family of commuting probability automorphisms $S_i$
on a probability space $(Y,\lambda)$ and any fixed
bounded measurable inputs $f_i$,
\begin{equation}\label{eq:oddproducts}
  \frac1N\sum_{n=1}^N F_n(X)\prod_i f_i(S_i^n y)
               \longrightarrow0
             \qquad\text{for }\mu\times\lambda\text{-almost every }(X,y).
\end{equation}
Every generic word $a$ for $\nu$ satisfies, for each
fixed integer $d\ge0$,
\[
     \lim_{N\to\infty}\sup_{\deg P\le d}
           \left|\frac1N\sum_{n=1}^N
                         a_n \exp(2\pi\mathrm i P(n))\right|=0
\]
for real polynomials $P$. For uniformly generic
words the same conclusion holds on arbitrary long
intervals. If $K$ is uniquely ergodic this last
conclusion holds uniformly over all words in $K$.
\end{theorem}

\begin{proof}
The name process is a factor of a weakly mixing
system. To see that its entropy is zero fix
$0<\delta<1/2$ and use Lemma~\ref{lem:tracking}
on $[P_j^2,2P_j^2]$ for large selected $j$. Write
$N=P_j^2+1$. Except on mass at most $\delta$ the
length-$N$ name is determined by a sample index and
the disagreement positions, by stationarity. Its
entropy in bits is at most
\[
       1+4\cdot2^j+ N H_2(\delta)+\delta N,
\]
using binary entropy $H_2$ in bits and the bound
$2^{NH_2(\delta)}$ on the size of a Hamming ball
of radius $\delta N$ (sum the Bernoulli probabilities
with bias $\delta$). Divide by $N$ and use subadditivity,
then let $\delta$ tend to zero.

Let $G$ be the conditional expectation of $F$ given
$x$ and the signs on $[-B,B]$. It is odd, bounded
by one and approaches $F$ in $L^1$ as $B$ increases.
Its finite Fourier expansion on signs is a sum of terms
\[
           b(x)\prod_{r\in E}D(r)
\]
with $E$ nonempty and $|b|\le1$. The field
$D_E(t)=\prod_{r\in E}D(t+r)$ consists of independent
fair signs. Indeed in a nonempty finite product over
distinct $t$ the largest index occurs just once,
so every such moment vanishes. This field is
independent of the tower and $Y$.

We give the coefficient argument of
Theorem~\ref{thm:jumpreturns} with a multiplier
$b$ on the same tower that produces the increments.
Normalize the inputs, take real and imaginary parts
and pad to at least three maps by constant inputs.
For one term the averages are
\[
   A_N=\sum_t v_N(t)D_E(t),\qquad
   v_N(t)=\frac1N\sum_{\substack{1\le n\le N\\ u_n=t}}
                    b(U^n x)\prod_i f_i(S_i^n y).
\]
On a finite set of lengths meeting $B'$ dyadic
ranges, denote by $J_\alpha$ the largest number of
ordered disjoint jumps greater than $\alpha$,
allowing shared endpoints. Use the $\ell^2$ distance
for the vectors. For $0<\alpha\le1$,
\[
 \mathbb E J_\alpha(v)\le \tfrac{16}3
       \mathbb E J_{\alpha/2}(A)
    \le C((1+\log(2B'))/\alpha)^p
\]
for constants depending only on the number of maps.
Indeed select the jumps at fixed $x,y$. The conditional
second moment of a scalar difference is the squared
vector distance and its fourth moment is at most
three times the squared second moment. Thus each
selected jump survives at half threshold with
probability at least $3/16$ by Cauchy--Schwarz.
Sum these probabilities. For the second bound apply
\cite[Theorem~4.1]{GoelJumps} using $T\times S_1$
and $\mathrm{id}\times S_i$ for $i>1$, with
$b(x)D_E(0)$ included in the first input.

For integers $s$ growing to infinity use lengths
with $2^s\le\lfloor\log_2 N\rfloor<2^{s+1}$.
In each dyadic range choose a grid of $O(s)$ lengths
with relative gaps at most $2/s$, including both
ends. Select the first vector on the ordered grid,
then the first one at distance greater than $1/s$
from the last selected vector, and continue. The
number selected is at most $1+J_{1/s}(v)$. By the
moment bound with $B'=2^s$, Markov's inequality
and Borel--Cantelli it is almost surely at most
$s^A$ eventually for some fixed $A$.

Fix such $x,y$ satisfying also \eqref{eq:visitbound}.
Each grid vector is within $1/s$ of a selected one.
For fixed $\epsilon>0$ the conditional probability
that any corresponding scalar difference exceeds
$\epsilon$ in modulus is at most
$O(s2^s)\exp(-\epsilon^2s^2/2)$ by the exponential
bound for sums of independent fair signs.
Also $\|v_N\|_1\le1$ and its maximum entry in modulus
is at most the maximum visit proportion. Thus
$\|v_N\|_2^2=o(1/\log s)$ uniformly in the group,
since $\log\log\log N\ge(\log s)/2$ there for large $s$.
The probability that any selected sum exceeds
$\epsilon$ in modulus is consequently at most
$2s^A\exp(-(A+3)\log s)$ eventually. Both bounds
are summable. Borel--Cantelli, a countable sequence
$\epsilon\downarrow0$ and boundedness to fill the
grid gaps prove convergence to zero. Integrating
gives \eqref{eq:oddproducts} for $G$. The mean of
the upper limit of the absolute error is at most
$\|F-G\|_1\prod_i\|f_i\|_\infty$ by Birkhoff,
giving the claim.

For the polynomial assertion use any fixed number
$d$ of positive shifts $h_1,\ldots,h_d$.
The expectation of the product of $G$ over the
$2^d$ subset sums of the shifts, counting repetitions,
has modulus bounded by
\[
       \sum_{\varnothing\ne I\subseteq\{1,\ldots,d\}}
               \Pr(|u_{\sum_{i\in I}h_i}|\le2B).
\]
Indeed outside these events the initial window is
disjoint from every later window, and the initial
factor is centered conditionally on the base.
For $F$ the bound increases by at most
$2^d\|F-G\|_1$ by telescoping. Genericity transfers
these bounds to limiting time means of the word.
All nonempty subset contributions vanish in iterated
averages over the shifts by \eqref{eq:visitbound}
and bounded convergence, since adding a fixed shift
to a time average has vanishing boundary cost.

Explicitly, the upper limit for degree $d$ raised
to $2^d$ is at most $2^d\|F-G\|_1$. Apply the block
van der Corput inequality of
the proof of Theorem~\ref{thm:criticalweight} successively
with a new shift at each step. For a block length
$H$ the diagonal contributes at most $1/H$ and the
positive shifts have weights $2(1-h/H)/H$.
The power mean inequality passes the next square
through these weights. At the final depth use the
moment bound, then let the block lengths grow in
reverse order, removing each subset term at its
first averaged shift. The empty list when $d=0$
uses centering directly. Send $\|F-G\|_1$ to zero.
The same proof uses arbitrary long intervals under
uniform genericity: each fixed block length changes
an interval average only by a vanishing boundary
error. For a uniquely ergodic $K$, pattern frequencies
converge uniformly over intervals and words in $K$,
since every weak limit of empirical measures along
such intervals is invariant and supported on $K$.
\end{proof}

Compare Theorem~\ref{thm:weightdistance} for the earlier
distance result. In the present setting the test point
can be fixed before choosing the exceptional word.
In particular if $a$ has both limiting extremes
$1,-1$ in its correlations with $\nu$-almost every
word, its upper mean absolute distance from
almost every trajectory in \eqref{eq:oddproducts}
is at least one. Indeed fix a test point for which
that equation holds for almost every $X$, intersect
the two full measure sets in $X$ and use the triangle
inequality. The bound is attained by the constant
zero test.

\subsection{An exceptional point in the support}
\label{sec:supportmatch}

\begin{theorem}\label{thm:supportmatch}
Given any odd sign $F^{(0)}$ on the system of
Section~\ref{sec:tracking} and $\epsilon>0$, there is
an odd sign $F$ with $\mu(F\ne F^{(0)})<\epsilon$
whose name law $\nu$ has minimal uniquely ergodic
support $K$. There is a single two-sided word $w\in K$
such that for $\nu$-almost every $z$,
\begin{equation}\label{eq:supportmatch}
 \limsup_{N\to\infty}\frac1N\sum_{n=1}^N w_n z_n=1,
 \qquad
 \liminf_{N\to\infty}\frac1N\sum_{n=1}^N w_n z_n=-1 .
\end{equation}
In particular $w$ itself is uniformly generic for
$\nu$, with the uniform polynomial cancellation of
Theorem~\ref{thm:oddtests}.
\end{theorem}

\begin{proof}
\textbf{Tiles and clocks.}
Write $J(x,D)=(x,-D)$, so $J$ commutes with $T$.
Use the cuts of Section~\ref{sec:tracking} at
successively larger selected indices. At each index
$l$ they partition the integer times into aligned
blocks of lengths $M_l,M_l+1$. A block includes
the time of its left cut and excludes the time of
the next cut. The cuts translate with the point, are
unchanged by $J$ and belong to every earlier selected
cut set. Take common conull sets for all integer
translates and both signs.

At stage $j$ let $m_j$ be the shorter length, and let
$\mathcal T_j$ be a finite collection of sign words
called tiles, of lengths $m_j,m_j+1$. We require both
lengths and closure under negation. There will be
distinguished tiles $W_j,\widetilde W_j$ of these two
lengths respectively and an odd reading $F^{(j)}$
whose aligned blocks belong to $\mathcal T_j$.
At stage zero put a cut at every integer, $m_0=1$,
take all words of lengths one and two and put
$W_0=(1)$ and $\widetilde W_0=(1,1)$.
Given tiles of lengths $m,m+1$, every integer length
at least $m^2$ can be filled by them. Indeed, on
division by $m$ the quotient is at least the
remainder. Use as many tiles as the quotient, taking
the longer length as many times as the remainder.
Fix one such filling for each needed length.

Fix $\delta_j=2^{-j-6}\min(1,\epsilon)$ for $j\ge1$.
Write $\nu_{j-1}$ for the name law of $F^{(j-1)}$.
The new tiles will all be concatenations of old
tiles, will contain both $W_{j-1}$ and $-W_{j-1}$,
and will have pattern frequencies through length $j$
within $4\delta_j$ of $\nu_{j-1}$. We count occurrences
contained in a word divided by the length of the word.
We also require $W_j$ to begin with $W_{j-1}$ and
\[
            \mu(F^{(j)}\ne F^{(j-1)})\le 2\delta_j^2 .
\]

\textbf{Samples for a new stage.}
Fix $j\ge1$ and abbreviate $m=m_{j-1}$. Choose a
selected index $l$ larger than any used before and
as large as needed. Set
\[
           A=P_l^2,\qquad m_j=M=M_l,\qquad
           \sqrt{P_{l+1}}/2\le M\le\sqrt{P_{l+1}} .
\]
Apply Lemma~\ref{lem:tracking} to $F^{(j-1)}$ with
tolerance $\delta_j$. On a set of measure at least
$1-\delta_j$ its samples approximate each trajectory
on every interval $[L,B]$ with $A\le L\le B/2$
and $B\le M$. We may arrange that all the samples
are tiled in the old alignment and have pattern
frequencies through length $j$ within $\delta_j$
of $\nu_{j-1}$ on every such interval, at the cost
of doubling the tracking tolerance and losing at most
another $\delta_j$ in measure. Indeed Birkhoff gives
these frequency bounds with probability tending to one
as $l$ grows. Subtract two prefix counts, using
$B-L+1\ge B/2$ and the bounded pattern boundary error.
Intersect the covered set with this good set and the
tiling conull set. Assign each retained point to a
witnessing sample and use any retained point of each
nonempty class as the new sample. The triangle
inequality gives the claimed tolerance $2\delta_j$.
Include the negatives of all these trajectories too.
They have the same frequency bounds since the
preceding law is invariant under negation.

\textbf{The distinguished tile.}
There are at most $2^{1+4\cdot 2^l}$ listed trajectories.
Starting at $L=A$, give each one an interval
$[L,B]$ with $B=2^{j+1}L$ and take the next left
endpoint to be $B+1$. For sufficiently large $l$
the last right endpoint is below $\sqrt{P_{l+1}}/8$
and hence below $M/4$.
Indeed the base-two logarithm of the required
length is at most
\[
        2\log_2 P_l+(j+2)2^{1+4\cdot2^l}+2
                     =o(\log_2 P_{l+1})
\]
for fixed $j$. Give the remaining interval through
$M$ to any one listed trajectory. This interval also
satisfies the tracking length conditions.

Start $W_j$ on $[1,M]$ with $W_{j-1},-W_{j-1}$
and fill the rest before $A$ by old tiles. On each
assigned interval copy the designated trajectory
at its \emph{absolute} time indices, keeping complete
aligned old blocks in the middle. Treat the left
edge and the position just after the last letter
as endpoints.
Starting $m^2$ letters inward from each endpoint,
take the first cut of the sample at or farther
inward. Since consecutive old cuts have distance
at most $m+1$, this reserves between $m^2$ and
$m^2+m$ letters at each end. The two cuts are in
order for large $l$ since each interval has length
at least $A$. Fill the reserved ends with old tiles.
This changes at most $2(m^2+m)$ letters per interval
and works for any phase of the sample's cuts.
Make $\widetilde W_j$ identically except for refilling
the last reserved piece at length one greater.

Both words have the required frequency bounds.
On each assigned interval the original sample has
frequency error at most $\delta_j$. For any pattern of length at most
$j$, the additional normalized error is bounded by
\[
 \frac{2A}{M}+
       \frac{(2^{1+4\cdot2^l}+2)\,j(2m^2+2m+4)}{M}.
\]
Here we allow the entire initial portion, the changed
letters and occurrences across joins. This bound tends
to zero. We also take $l$ large enough that on every
assigned interval the fraction of changed letters
is at most $\delta_j$.

\textbf{The measurable reading.}
Let $\mathcal T_j$ consist of all concatenations
of old tiles of lengths totaling $M$ or $M+1$
that contain both required words and satisfy the
frequency bounds. This collection is symmetric and
contains the two words just built.

Consider a new aligned block of length $M$ or $M+1$
in the old name. It consists of complete aligned old
tiles by nesting. Write $\tau$ for its first sign.
If its frequencies through length $j$ are within
$\delta_j$ of $\nu_{j-1}$, take the first old cut
at distance $p\ge 2m+m^2$ from its left cut. Then
\[
          2m+m^2\le p\le m^2+3m<M .
\]
Replace the first $p$ letters by the concatenation
of $W_{j-1},-W_{j-1}$ and the fixed old filling of
length $p-2m$, multiplying the whole concatenation
by $\tau$. Keep the remaining old tiles unchanged.
The effect on any tested frequency is at most
$j(m^2+3m)/M$, which we take below $\delta_j$.
If the test fails, use $\tau W_j$ or
$\tau\widetilde W_j$ according to the block length.
The outputs belong to $\mathcal T_j$. The test is
unchanged by negation, and so is the choice of cut.
The replacement, including its filling, changes sign.
The rule is measurable and commutes with time
translation, so reading the result at zero defines
the odd $F^{(j)}$.

For large $l$ the probability that the aligned block
containing zero fails the frequency test is at most
$\delta_j^2$. Indeed two-sided Birkhoff gives the
limiting frequencies on all intervals containing zero
as their lengths tend to infinity. Split at zero and
bound the contribution of a short side by its relative
length. No independence of the alignment is used.
By the cut estimate of Section~\ref{sec:tracking},
zero belongs to the first $m^2+3m$ positions with
probability at most $(m^2+3m)/M\le\delta_j^2$ for
large $l$. Together these estimates prove the
modification bound. The choice of $l$ can meet all
the preceding requirements simultaneously.

\textbf{The limit and its support.}
The readings stabilize almost surely by summability,
defining an odd $F$ within the claimed error.
For each $j$, all later names are tiled by $\mathcal T_j$.
The set of two-sided names admitting such a tiling is
closed, by compactness of the choices of cuts and tiles.
Thus it contains the support $K$ of the limiting name
law. For any fixed pattern of length $b\le j$ and
interval of length $N$, the frequency on any name
in $K$ differs from the $\nu_{j-1}$ frequency by at most
\[
       4\delta_j+2b/m_j+4(m_j+1)/N
\]
by counting tile boundaries and the two partial tiles.
Let $N$ and then $j$ grow. The laws $\nu_{j-1}$
converge to $\nu$ on cylinders by stabilization.
This proves uniform genericity throughout $K$ and
unique ergodicity. Every nonempty closed invariant
subset supports an invariant probability by empirical
averaging, so $K$ is minimal.

Every tile of the next level contains $W_j$. Hence
some point of $K$ has $W_j$ at positions $1,\ldots,m_j$,
by shift invariance. The prefix property and compactness
give one $w\in K$ realizing all these prefixes at once.

\textbf{Matching.}
Since $\mu(F\ne F^{(j-1)})\le\sum_{a\ge j}2\delta_a^2$,
the maximal ergodic inequality bounds the probability
of a prefix error above $\delta_j$ by
$\sum_{a\ge j}2\delta_a^2/\delta_j=8\delta_j/3$.
By Borel--Cantelli almost surely for all large $j$ the error
fraction of these readings on \emph{every} positive
prefix is at most $\delta_j$. Hence on each assigned
interval it is at most $2\delta_j$. Also the tracking
exception probabilities $2\delta_j$ are summable.
For almost every $X$, eventually at each stage one
assigned interval therefore has disagreement fraction
at most $5\delta_j$ between $w$ and the $F$-name of
$X$, and another has this bound with its negative.
Use the two intervals assigned to the witnessing
trajectory and its negative. In each prefix ending
at the corresponding right endpoint the earlier part
has fraction at most $2^{-j-1}$. This proves
\eqref{eq:supportmatch}.
\end{proof}

\subsection{Realizing invariant joinings}
\label{sec:supportjoinings}

Write $S$ for the shift on $K$. For a compact metric
space $Y$ with homeomorphism $R$ and ergodic invariant
probability $\lambda$, let $\mathcal J(\nu,\lambda)$
be the set of all $(S\times R)$-invariant probabilities
with the indicated marginals, and let
\[
   \mathcal V(a,y)=
    \left\{\text{weak limit points of }
       \frac1N\sum_{n=1}^N\delta_{(S^n a,R^n y)}
         \text{ as }N\to\infty\right\}.
\]

\begin{theorem}\label{thm:supportergodic}
For the system of Theorem~\ref{thm:supportmatch},
the set of $a\in K$ satisfying \eqref{eq:supportmatch}
in place of $w$ for $\nu$-almost every $z$ is a dense
$G_\delta$ of $\nu$-measure zero. For each such $a$ and
every $(Y,R,\lambda)$ as above, for $\lambda$-almost
every $y$,
\[
     \{\text{ergodic members of }\mathcal J(\nu,\lambda)\}
                \subseteq \mathcal V(a,y)
                \subseteq\mathcal J(\nu,\lambda).
\]
In particular $S\times S$ is topologically transitive
on $K\times K$.
\end{theorem}

\begin{proof}
For each positive integer $m$, ask for a prefix of
length at least $m$ with disagreement fraction less
than $1/m$, and separately one with agreement fraction
less than $1/m$. Both are open conditions on $(a,z)$.
The measure of the section in $z$ is lower semicontinuous
in $a$. Requiring measure one for all these sections
thus gives a $G_\delta$. It contains $w$ and its whole
orbit by stationarity and the negligible boundary
cost of any fixed shift. Hence it is dense by minimality.
It is null by \eqref{eq:oddproducts} applied to a single
independent copy of the sign process.

Let $\theta$ be an ergodic joining. For $\theta$-almost
every $(z,y)$ the empirical measures converge to
$\theta$ by Birkhoff, and $z$ agrees with $a$ up to
vanishing error along some sequence of prefixes.
Along these prefixes replacing $z$ by $a$ leaves
the limit unchanged. Indeed a fixed finite window
around a position can change on only a vanishing
fraction of positions, and continuous tests can be
uniformly approximated by tests using such windows
in the first variable. This proves membership for
$\lambda$-almost every $y$. Use a countable dense
subset of the ergodic joinings and closedness of the
limit set to obtain simultaneous membership.
The reverse containment in all joinings follows by
the boundary estimate and genericity of the marginals.

Take $Y=K$, $R=S$, $\lambda=\nu$. The graph laws of
$(z,S^l z)$ for $l\in\mathbb Z$ are ergodic joinings.
Their supports together are dense by minimality.
Hence for $\nu$-almost every partner the pair visits
every nonempty open rectangle infinitely often.
This proves transitivity.
\end{proof}

\begin{theorem}\label{thm:supportall}
One can make the choice in Theorem~\ref{thm:supportmatch}
so that for a single dense $G_\delta$ subset of $K$
of measure zero, every $a$ in that subset satisfies
\[
             \mathcal V(a,y)=\mathcal J(\nu,\lambda)
                   \quad\text{for }\lambda\text{-almost every }y
\]
for every $(Y,R,\lambda)$ as above. The conull set of
partners may depend on the point and the system.
The distinguished point $w$ belongs to this subset.
\end{theorem}

\begin{proof}
\textbf{Simultaneous approximation on pieces.}
For $d\ge1$ divide $[1,N]$ into $d$ consecutive
pieces with right endpoints $\lfloor rN/d\rfloor$,
$1\le r\le d$. Given $z_1,\ldots,z_d\in K$, on piece
$r$ read $(z_r)_n$ at its absolute indices.
Call the resulting word $Q_N(z_1,\ldots,z_d)$.
We strengthen the construction so that for a single
conull set $K_*\subseteq K$, every finite tuple from
$K_*$, with repetitions allowed, satisfies
\begin{equation}\label{eq:shift_piecefit}
  \liminf_{N\to\infty}
   \frac1N\#\{1\le n\le N:w_n\ne Q_N(z_1,\ldots,z_d)_n\}=0 .
\end{equation}

Use the proof of Theorem~\ref{thm:supportmatch}
with the following changes at stage $j$. Include all
ordered lists of lengths $1$ through $j$ from the
signed sample list. Give each list one interval
$[L,B]$ by the same rule $B=2^{j+1}L$.
The count is at most $C_{j,l}=j\,2^{j(1+4\cdot2^l)}$.
Here we use the periods
$P_l=2^{2^{(l+1)2^{l+4}}}$ of Section~\ref{sec:tracking}.
For fixed $j$, we have
\[
 \frac{C_{j,l}}{\log_2 P_{l+1}}
       = j\,2^{j+(4j-32(l+2))2^l}\longrightarrow0,
 \qquad
 \frac{\log_2 P_l}{\log_2 P_{l+1}}
       =2^{-16(l+3)2^l}\longrightarrow0.
\]
Thus the base-two logarithm of the last right endpoint
is at most $2\log_2 P_l+(j+2)C_{j,l}+2
=o(\log_2 P_{l+1})$. In particular that endpoint
is below $\sqrt{P_{l+1}}/8\le M/4$ for large
selected $l$, where $M=M_l$.
On an interval assigned to a list of
length $d$, use the $d$ pieces of $[1,B]$ intersected
with $[L,B]$. Each has length at least $B/(2j)$
for sufficiently large $l$, since $L/B=2^{-j-1}$.
On each piece copy the corresponding sample in
its own old alignment. Keep complete blocks between
the inward cuts and fill both ends as before.

For the frequency tests choose the samples with
the additional requirement that all prefixes of
length at least $A-1$ have frequencies through length
$j$ within $\delta_j/(16j)$ of $\nu_{j-1}$.
This again costs arbitrarily little measure by
Birkhoff. Subtracting prefix counts shows that the
frequencies on each piece are within $\delta_j$
for large $l$, since its length is at least $B/(2j)$
and the boundary error per pattern is at most $2j$.
Use a single listed trajectory for the final unused
interval. There are at most $jC_{j,l}+1$ sample
pieces including that interval. For fixed $j$ and
old tile length $m$, the normalized additional error
from the initial portion, end fillings and joins is
at most
\[
 \frac{2P_l^2+(jC_{j,l}+2)j(2m^2+2m+4)}{M}
 \le \frac{2\big(2P_l^2+(jC_{j,l}+2)j(2m^2+2m+4)\big)}
      {\sqrt{P_{l+1}}}\longrightarrow0 .
\]
In the longer distinguished word refill the last
reserved end at length one greater. In both words
we can ensure that the fillings change at most a
fraction $\delta_j$ on each piece. The rest of the
construction, including the modification bound and
the proof of minimal unique ergodicity, is unchanged.
Single-element lists retain the two original matches.

For almost every final name $z$, at all sufficiently
late stages some listed trajectory approximates $z$
to within $4\delta_j$ on every assigned interval
before the end fillings. This follows from the
tracking and maximal estimates in the earlier proof.
This property of $z$ is measurable and defines $K_*$
after intersecting with $K$. For a fixed tuple in
$K_*^d$, take the interval assigned to the list of
its approximating trajectories. Even using the
whole-interval error bound for each piece, the
disagreement fraction through $B$ is at most
$2^{-j-1}+(4d+1)\delta_j$. This proves
\eqref{eq:shift_piecefit}.

\textbf{A residual set independent of the partner system.}
Let $\mathcal C_d$ be the compact set of probabilities
on $K^d$ with each marginal $\nu$, without an
invariance restriction. For fixed $d,m$ let $O_{d,m}$
be the open subset of $K\times K^d$ where some $N\ge m$
gives disagreement fraction less than $1/m$ in
\eqref{eq:shift_piecefit}, using the first coordinate
$a$ in place of $w$. Then
\[
       a\longmapsto \min_{\theta\in\mathcal C_d}
                      \theta\{z:(a,z)\in O_{d,m}\}
\]
is lower semicontinuous. Indeed the expression being
minimized is jointly lower semicontinuous by weak
convergence of $\delta_a\times\theta$ and openness.
Use compactness for the minimum.
Requiring value one for all $d,m$ gives a $G_\delta$
containing $w$, since every coupling gives $K_*^d$
full measure. This set is shift invariant by shifting
the tuple as well, at a cost of only $O_d(|l|)$
indices for a fixed shift $l$. It is therefore dense.
Intersect with the dense $G_\delta$ of the previous
theorem, retaining $w$ and obtaining a null set.

\textbf{All joinings.}
Fix $a$ in this intersection. Take any finite list
of ergodic joinings $\theta_1,\ldots,\theta_d$
of $\nu,\lambda$, allowing repetitions. Draw their
first coordinates independently conditional on the
same second coordinate $y$ of law $\lambda$.
The resulting tuple has law in $\mathcal C_d$.
Thus almost surely we have \eqref{eq:shift_piecefit} with
$a$, and each pair $(z_r,y)$ is generic for $\theta_r$.
The empirical measures for each such pair on its
own piece still tend to $\theta_r$, by subtracting
prefix sums. Along the matching subsequence the
empirical measures for $(a,y)$ therefore tend to
$d^{-1}\sum_r\theta_r$, by the finite-window argument
with only $d-1$ additional boundaries.
Take all finite lists from a countable dense family
of ergodic joinings. Their equal-weight averages are
dense in all invariant joinings, since the ergodic
components of a joining have the same marginals
almost surely by ergodicity of both marginals.
This yields the claim on one conull set of partners.
\end{proof}

\subsection{Keeping the normalized time}
\label{sec:timelimits}

\begin{theorem}\label{thm:timelimits}
For each $a$ in the set constructed in the proof of
Theorem~\ref{thm:supportall} and each $(Y,R,\lambda)$
as there, for $\lambda$-almost every $y$ the set
of weak limit points of
\[
          \frac1N\sum_{n=1}^N
              \delta_{(n/N,S^n a,R^n y)}
\]
consists exactly of the probabilities
$dt\,\theta_t$ on $[0,1]\times K\times Y$ with
$t\mapsto\theta_t$ a measurable family of members of
$\mathcal J(\nu,\lambda)$, where $dt$ is Lebesgue
probability. In particular for $\nu$-almost every
$z\in K$ the uniform limit points on $[0,1]$ of
\[
           t\longmapsto\frac1N
                       \sum_{1\le n\le tN}a_n z_n
\]
are all real $1$-Lipschitz functions vanishing at zero.
\end{theorem}

\begin{proof}
For generic $y$ the two projections retaining time
and just one of the two spatial coordinates converge
to $dt\,\nu$ and $dt\,\lambda$, respectively.
Indeed on every fixed subinterval of positive length
this follows by subtracting prefix sums. Step
approximation in time then suffices. Each limit
is invariant under $\mathrm{id}\times S\times R$
by shifting the sum by one, using uniform continuity
in time and discarding the two endpoints.
Disintegrating over time gives a joining almost
everywhere, by uniqueness of conditional probabilities.

Conversely, take the countable lists of ergodic
joinings used in the proof of Theorem~\ref{thm:supportall}.
For each such list the same subsequence realizes
$dt\,\theta_t$ with $\theta_t=\theta_r$ on the $r$-th
equal piece. Indeed the corresponding pair is
generic for $\theta_r$, hence has that limit on
every fixed subinterval of the piece. The
finite-window comparison costs a vanishing error
even for continuous tests including time.

These piecewise measures are dense in the asserted
set. Partition $[0,1]$ into equal intervals of
arbitrarily small mesh and replace the kernel on
each by its average, a joining. The error against any
finite list of continuous tests tends to zero by
uniform continuity in time. With time frozen at the
left endpoint of each interval, approximate the
average joining by an equal-weight list of ergodic
joinings from the countable family, as above. By
repetition make the list lengths equal on all the
intervals. Assign one entry to each equal subinterval
and unfreeze time, at another error tending to zero.
Closedness of the set of limit points proves the claim.

For $Y=K$ use the continuous test $b_0z_0$ on
$(b,z)\in K^2$. Every $1$-Lipschitz path vanishing
at zero is the integral from zero of a measurable
function $h$ with $|h|\le1$. Take $\theta_t$ to
mix the laws of $(b,b)$ and $(b,-b)$, $b\sim\nu$,
with proportions $(1+h(t))/2$ and $(1-h(t))/2$.
Both are joinings by sign symmetry. Weak convergence
gives the prescribed integral up to each time since
the limiting time marginal has no atoms. Convergence
is uniform by a finite mesh, as the oscillation
between $s$ and $t$ is bounded by $|t-s|+1/N$.
This estimate also gives the reverse inclusion.
\end{proof}

\subsection{A cancellation point with atomic spectrum}
\label{sec:atomic}

We give a complementary example addressing the bounded
case left at the end of \cite[\S4, p.~19]{Tal}.
There the issue is whether a point in the support
of the law for which it is generic can give pointwise
cancellation despite a spectral atom of the coordinate.

\begin{theorem}\label{thm:atomic}
For every $0<\epsilon<1$ there is a minimal uniquely
ergodic sign subshift with a point $a$ such that for
every probability automorphism $R$ on $(Y,\lambda)$
and $g\in L^1(\lambda)$,
\[
         \lim_{N\to\infty}\frac1N\sum_{n=1}^N a_n g(R^n y)=0
                        \quad\text{for almost every }y .
\]
Under the unique law the coordinate has pure point
spectrum with mass greater than $1-\epsilon$ at $-1$.
\end{theorem}

\begin{proof}
Use indices starting at zero for finite words. Choose
integers $q_j>p_j\ge1$ both congruent to one modulo
four, $j\ge0$, with $p_j\to\infty$, $p_j/q_j\to0$
and $\sum_{j\ge0}1/q_j<\epsilon/4$.
Starting with $A_0=E_0=(1)$, form words of length
$m_{j+1}=q_jm_j$, $m_0=1$, by the following concatenation.
\[
  A_{j+1}= E_j\big((-A_j) A_j\big)^{(q_j-1)/2},
   \qquad
  E_{j+1}= E_j^{p_j}
          \big(A_j A_j (-A_j)(-A_j)\big)^{(q_j-p_j)/4}.
\]
Exponents mean repetitions. The tiles of level $j$
are $A_j,E_j$ and their negatives. Take the intersection
over all levels of the sets of two-sided words tiled
at that level. Each set is closed by compactness, and
they are nested. The intersection contains a word $a$
starting at index one with every $E_j$, by taking a
subsequential limit of periodic repetitions.

For a pattern of fixed length $b$, its frequency in
any level $j+1$ tile differs from the average of its
frequencies in $A_j,-A_j$ by at most $p_j/q_j+b/m_j$.
Indeed the two orientations occur equally often among
the prescribed $A_j$ copies and one need only allow
for the remaining copies and boundaries. Count contained
occurrences divided by word length. Long intervals have
the same bound up to another $b/m_{j+1}+O(m_{j+1}/N)$
at length $N$. This proves uniqueness of the invariant
probability by first taking $N$ and then $j$ large.
Every level $j+2$ tile contains $E_j$, since each
contains both $A_{j+1}$ and its negative. Thus each
$E_j$ occurs with bounded gaps and belongs to the
language of the support. By compactness one may take
$a$ in that support. Restrict to it, obtaining minimality
as in Theorem~\ref{thm:supportmatch}. Write $\nu$ for
the law, $S$ for the shift and $f(z)=z_0$.

\paragraph{Periodic structure of the law.}
Put $\tau_j=\sum_{i\ge j}1/q_i$. Inside $A_t$ for
$t>j$ the fraction of discrepancies from the alternating
concatenation $A_j, -A_j,A_j,\ldots$ is at most
$\tau_j$. Indeed the first copy at step $i+1$ costs
at most $1/q_i$, and $m_i/m_j$ is odd so the alternating
phases on the remaining copies are correct. The same
estimate holds after negating both words.

For any fixed $d\ge1$ divisible by $2m_j$ this gives
\[
   \nu\{z:z_0\ne z_d\}\le 2\tau_j .
\]
To see this, count inside level $t+1$ tiles. The
$A_t$ copies and their negatives have at most the
two template errors each, with an additional fraction
$d/m_t$ for crossing their boundaries. Other copies
cost at most $p_t/q_t$. Average over a long interval
and then let $t$ grow. For $j=0$ the template is
the alternating sign, so for \emph{every} $d\ge1$
the same proof gives
$\nu\{z:z_0\ne(-1)^d z_d\}\le2\tau_0$.
By the mean ergodic theorem applied to $S^{2m_j}$,
the squared norm of the projection of $f$ onto its
invariants is at least $1-4\tau_j$. These invariant
spaces are spanned by eigenfunctions of $S$ of orders
dividing $2m_j$, so $f$ has pure point spectrum.
Applying the same argument to the negative of the
shift operator gives the asserted mass at $-1$.

\paragraph{Cancellation at the chosen point.}
Fix $j$ and $q=2m_j$. On every residue modulo $q$
the signed sum of $a$ through $N$ is $o(N)$.
In fact for $t\ge j$ each complete group
$A_t A_t (-A_t)(-A_t)$ cancels exactly in every
residue, at every offset, since $q$ divides $2m_t$.
A prefix of $E_{t+1}$ therefore has residue sum of
modulus at most $(p_t+4)m_t=o(m_{t+1})$.
For $m_t\le N<m_{t+1}$ use this estimate at level
$t-1$ on all the complete and partial $E_t$ copies
in the initial run. Their total cost is
$(N/m_t+1)o(m_t)=o(N)$. A prefix entering the
subsequent groups has a further error at most
$4m_t$ and then $N\ge p_t m_t$. This proves the claim.

Now suppose $|g|\le1$. For fixed $j$ and $L$ we can
replace $g$ in the asserted averages by
$L^{-1}\sum_{i=1}^L g\circ R^{iq}$ at limiting upper
cost at most $4\tau_j$. Indeed shift the sums back
to compare the weights at distance $iq$, with
negligible endpoints, and use genericity of $a$
and the discrepancy estimate. These replacements
converge in $L^1$ to the $R^q$-invariant projection
$g_q$. Choose a subsequence with summable $L^1$
errors. By Birkhoff applied to their absolute values,
almost surely the limiting average errors tend to
zero along this subsequence. The weights cancel
against $g_q(R^n y)$ by the residue assertion.
Intersect the full measure sets and let $j$ grow.
Scaling and truncation with summable $L^1$ errors
give the conclusion for all integrable $g$, with
the null set allowed to depend on $g$.
\end{proof}

\section{Pointwise convergence from relations among stationary words on grids}
\label{sec:wordrelations}

Take bounded observations on a common space and
multiply their values after $n$ iterations of their
respective maps. The question is whether the averages
in $n$ converge at almost every starting point. Two maps are covered by \cite[Theorem~1.1]{GXZ} and the earlier formalization by van Doorn, Durcik, Roos, Slav\'ikov\'a and Thiele \cite{VDRST}. Our results
give tests at arbitrary length, leaving the general
question open.

We use the change of coordinates in which each input
omits one variable, as in \cite[pp.~11--12]{Tao}.
Translating the time origins on a grid of starts
forces a relation among products on its vertices.
Multiple recurrence transfers closed constraints from
an integrated limit back to the original words.
If all compatible grids have repetitions, we count
them along single directions. For linear relations
we instead translate time to each vertex in turn.
A failure gives simultaneous limits in which the
word at that vertex diverges while the other words
satisfy ergodic theorems.

The final subsections of this section compare this obstruction with
exceptional points in return times problems.
A generic point need not act as a typical sample
in such a test, as illustrated by Hochman's example
in \cite[\S6.2]{Tal} and the strictly ergodic system
of Section~\ref{sec:strictlyergodic}. We ask whether a product from
a common starting point can supply such a word.
The statements about generic subshifts use Baire
category, whereas genericity of a word for a law
means convergence of its empirical measures.

\subsection{A criterion on an integrated limit}
\label{sec:integrated}

Let $T_1,\ldots,T_k$ be commuting probability
automorphisms on $(Y,\lambda)$, $k\ge1$, and
$g_i$ bounded complex measurable functions. Use
measurable inverses. Let $S$ be the left shift on
$\Omega=D^{\mathbb Z}$, where $D$ is a closed disk
about zero large enough for the words
\[
      a_y(n)=\prod_{i=1}^k g_i(T_i^n y),
                   \qquad n\in\mathbb Z .
\]
For a measurable $B\subset Y$ of measure $b>0$ take
the finite image measure $\rho=(y\mapsto a_y)_*(\lambda|_B)$.
Choose any weak limit along deterministic lengths $N_j\to\infty$,
\begin{equation}\label{eq:intlaw}
        \gamma=\lim_j \frac{1}{bN_j}
                        \sum_{n=1}^{N_j} S^n_*\rho .
\end{equation}
This is an invariant probability by compactness and
the endpoint estimate. No pointwise limit is assumed.

For an integer $m\ge2$ index a grid of words by
$\omega\in\{1,\ldots,m\}^k$, and put $r=m^k$.
Call the grid compatible if on every subgrid with
two choices in each direction, the product of the
even vertices equals that of the odd vertices at
every integer time. Parity counts how many coordinates
use the second choice. The condition is closed, allows
zero entries, and is unaffected by permuting the
choices in any one direction.

\begin{theorem}\label{thm:intlaw}
Suppose for some $m$ every invariant coupling of $r$
copies of $\gamma$ concentrated on compatible grids
has two identical words almost surely. The pair may
depend on the grid. Then for all Borel sets $C\subset\Omega$
\begin{equation}\label{eq:intbound}
                 \rho(C)^r\le k r(r-1)b\,\gamma(C).
\end{equation}
In particular for almost every $y\in B$ the empirical
measures of $a_y$ converge weakly, so the original
product averages converge. If $\gamma$ is ergodic the
empirical limit is $\gamma$ almost surely on $B$, and
the stronger estimate
\begin{equation}\label{eq:ergbound}
                 \rho(C)^{r-1}\le k r(r-1)\gamma(C)
\end{equation}
holds. The latter estimate holds also without ergodicity
if the words on $B$ are almost surely generic for $\gamma$.
\end{theorem}

\begin{proof}
\textbf{The aligned grid.}
Write $T^u=\prod_i T_i^{u_i}$ and $s(u)=\sum_i u_i$.
For each $i$ fix $m$ integers $u_i^j$, repetitions
allowed. At vertex $\omega$ write $u=u(\omega)$
for the vector with entries $u_i^{\omega_i}$.
Use the aligned words
\[
          A_u(y)=S^{-s(u)} a_{T^u y}.
\]
At index $n$ their $i$-th factor is
\[
       g_i\left(T_i^{n-\sum_{j\ne i}u_j}
                    \prod_{j\ne i}T_j^{u_j}y\right),
\]
independent of $u_i$. Pairing across the $i$-th axis
for each factor proves compatibility.

\paragraph{Completion of a subprobability.}
Restrict $\lambda$ to the event $B'$ that all
$T^{u(\omega)}y$ belong to $B$, and divide by $b$.
Take any subsequential weak limit of its image under
the grid map averaged over simultaneous shifts at
$1,\ldots,N_j$. This measure is invariant and supported
on compatible grids. Each marginal is dominated by
$\gamma$. Indeed enlarge $B'$ to the single condition
$T^u y\in B$ when testing by a nonnegative continuous
function. The enlarged marginal converges to $\gamma$
by invariance of $\lambda$ and \eqref{eq:intlaw}, since
the fixed time offset $-s(u)$ costs a vanishing error.

Average the limit over independent permutations of the
$m$ choices in each direction. The marginals now coincide
with one measure $\eta\le\gamma$. Add the image of
$\gamma-\eta$ on the constant grid, which is compatible.
The resulting probability satisfies the hypothesis.
The event that all words are distinct is unchanged
by the permutations and misses the constant grid.
Thus the original limit gives this event measure zero.

\paragraph{Returning to the starting words.}
For $L\ge1$ put
\[
 D_L(n,y)=\min_{\omega\ne\omega'}\max_{|t|\le L}
 \left|A_{u(\omega)}(y)_{n+t}-
              A_{u(\omega')}(y)_{n+t}\right|.
\]
By continuity, compactness and the preceding conclusion,
\[
         \frac1{N_j}\sum_{n=1}^{N_j}\int_{B'}D_L(n,y)
                                     \,d\lambda(y)\longrightarrow0 .
\]
We claim $D_L(0,y)=0$ almost everywhere on $B'$.
Otherwise choose a positive measure subset $C'\subset B'$
on which $D_L(0,y)\ge\eta>0$. This is a continuous
function of the finite list of observations
$g_i(T_i^{t-s(u)}T^u y)$ on bounded disks. Refine
$C'$ to positive measure so that each such observation
lies in a fixed set of sufficiently small diameter.
Then $D_L(n,y)\ge\eta/2$ on
$C'\cap\bigcap_{i=1}^k T_i^{-n}C'$.
Indeed each time-zero observation of type $i$ evaluated
at $T_i^n y$ is its time-$n$ counterpart at $y$.
By multiple recurrence \cite[Theorem~A]{FKcorners}
for the identity and the $T_i$, the measures of these
intersections have positive lower Ces\`aro mean, a
contradiction. Intersecting over $L$ and taking one
pair occurring for unbounded $L$ gives equality of
two whole words almost everywhere on $B'$. This
holds simultaneously for the countably many grids
of integer choices.

\paragraph{Counting.}
For compact $C\subset\Omega$ take
$B_0=\{y\in B:a_y\in C\}$, $p=\lambda(B_0)=\rho(C)$.
Choose the $km$ integers independently and uniformly
in $\{0,\ldots,H-1\}$, independently of $y$.
The probability of all $T^{u(\omega)}y$ belonging
to $B_0$ is at least $p^r$. Indeed start with one
choice in each direction and successively replace
each single choice with $m$ independent choices.
Conditioning on $y$ and the other choices, the new
probability is the $m$-th power of the old conditional
probability. Jensen gives the bound after $k$ steps.

On this event almost surely some ordered pair of
different vertices with corners $u,v$ satisfies
$A_u(y)=A_v(y)$ and $d=s(v)-s(u)\ge0$. Thus
\[
             S^d a_{T^u y}=a_{T^v y}\in C.
\]
For each ordered pair every value of $d$ has probability
at most $1/H$, conditioning on all but one integer
appearing in the difference. Conditional on the grid,
$T^u y$ has law $\lambda$. Therefore
\begin{equation}\label{eq:countgrid}
    p^r\le r(r-1)\int_{B_0}
       \frac1H\sum_{d=0}^{kH}\mathbf1_C(S^d a_y)\,d\lambda(y).
\end{equation}
Enlarge $B_0$ to $B$, take $H=\lfloor N_j/k\rfloor$
and let $j$ grow. The term at zero vanishes and
closedness of $C$ bounds the upper limit of the
integral by $kb\gamma(C)$ by \eqref{eq:intlaw}.
Inner regularity proves \eqref{eq:intbound}.

Now $\rho\ll\gamma$. Birkhoff for a countable dense
family of continuous tests under $\gamma$ gives
the asserted almost sure convergence on $B$,
with empirical limit $\gamma$ in the ergodic case.
When this last genericity holds we can keep $B_0$ in
\eqref{eq:countgrid}, since the upper limit of the
integral is at most $kp\gamma(C)$ by reverse Fatou.
Divide by $p$ if positive and use inner regularity.
This gives \eqref{eq:ergbound}.
\end{proof}

In particular if on a positive measure set the product
averages diverge, then for each $m$ and every integrated
limit on that set some invariant coupling concentrated
on compatible grids gives positive probability to $r$
distinct words. In fact one may require a coupling with
all words distinct and marginals dominated by a fixed
multiple of $\gamma$, by restricting to distinct grids
and normalizing. The hypothesis of
Theorem~\ref{thm:intlaw} is a sufficient condition
only.

\subsection{Finite extensions of the individual maps}
\label{sec:gridfibers}

There is a stronger conclusion in Theorem~\ref{thm:intlaw}.
One can read each qualifying product word from a finite
extension of just one of the original maps. The map and
the size of the extension may vary with the point.

\begin{theorem}\label{thm:gridfibers}
Under the assumptions of Theorem~\ref{thm:intlaw},
for each $i$ and positive integer $M$ there are measurable
families of sets $L_{i,M}(y)\subset\Omega$ such that
\[
    |L_{i,M}(y)|\le M,\qquad
    L_{i,M}(T_i y)=S L_{i,M}(y).
\]
Measurability means that the members can be enumerated
measurably. Outside a null set every $y\in B$ satisfies
$a_y\in L_{i,M}(y)$ for some $i,M$. In fact
\begin{equation}\label{eq:gridtail}
 \lambda\{y\in B:a_y\notin\textstyle\bigcup_i L_{i,M}(y)\}
       \le \left(\binom r2/M\right)^{1/(r-1)} .
\end{equation}
For almost every $y\in B$ some $i$ has a positive
asymptotic density of $h\ge1$ with
$T_i^h y\in B$ and $a_{T_i^h y}=S^h a_y$.
In both \eqref{eq:intbound} and \eqref{eq:ergbound}
one may replace $k r(r-1)$ by $\binom r2$.
\end{theorem}

\begin{proof}
\textbf{A countable set above each point.}
For each $i$ put
\[
     Z_i(y)=\{S^{-h}a_{T_i^h y}:h\in\mathbb Z,\ T_i^h y\in B\}.
\]
Use the measure $\xi_i$ obtained by integrating counting
measure on this set against $\lambda$. These fibers and
their counts are measurable by enumerating the integers
and skipping repeated words. This gives a countable union
of measurable graphs of finite measure. The map
$U_i(y,z)=(T_i y,Sz)$ preserves $\xi_i$ since
$Z_i(T_i y)=S Z_i(y)$.

For $C\subset B$ measurable let $G_C$ be the indicator
of the graph of $a_y$ above $C$ in this space.
Let $P_i$ be the orthogonal projection onto $U_i$-invariants
in $L^2(\xi_i)$, and set
\[
           w_i=P_iG_B,\qquad p_i(y)=w_i(y,a_y)\quad(y\in B).
\]
By the mean ergodic theorem these projections are limits
of forward averages and are order preserving.
Moreover $w_i\ge0$ and
$\sum_{z\in Z_i(y)}w_i(y,z)\le1$ almost surely.
Indeed each forward average of $G_B$ has this bound
since the fiber maps are bijections. Pass to an almost
everywhere convergent subsequence and use Fatou on each
fiber. Use invariant versions, taking empty sets on the
invariant null exceptions. Put
\[
              L_{i,M}(y)=\{z\in Z_i(y):w_i(y,z)\ge1/M\}.
\]
These sets have the size and equivariance required.
They give finite extensions on the invariant sets where
they are nonempty, with uniform conditional probabilities.
The observation $(y,z)\mapsto z_0$ reads the entire
word $z$ along $U_i$. On each such restricted bundle
the measure $\xi_i$ is finite, so Birkhoff gives
pointwise convergence of the averages of $G_B$ to
$w_i$ there, identifying the limit by $L^2$ convergence.
Thus whenever $p_i(y)>0$, outside null exceptions on
$B$, the return density in the theorem equals $p_i(y)$.

\paragraph{One differing coordinate.}
Fix $C\subset B$ of measure $p$. Use the random grid
in the proof of Theorem~\ref{thm:intlaw} with all
vertices required to return to $C$. This event has
probability at least $p^r$ and forces two identical
aligned words. For each unordered pair of distinct
vertices choose one direction $i$ in which they differ.
Condition on $y$ and all integer choices outside this
direction. Each vertex now gives a subprobability on
aligned words, counting only its own returns to $C$.
The two choices in direction $i$ are independent.
Thus the conditional probability of equality with both
returns is the scalar product of the two mass functions.
It is at most half the sum of their squared norms.

After integration each squared norm equals
\[
   \left\|H^{-1}\sum_{t=0}^{H-1} G_C\circ U_i^t
                       \right\|_{L^2(\xi_i)}^2 .
\]
Indeed for fixed other choices let $u$ be the vertex
vector with its $i$-th entry reset to zero. Change base
to $T^u y$ and remove the common shift $S^{-s(u)}$
from that vertex's list. The mass function now counts
$S^{-t}a_{T_i^t y}$ at visits to $C$, exactly the
displayed average on the fiber. By the mean ergodic
theorem the squared norm tends to
\[
    \|P_iG_C\|_2^2
      =\langle G_C,P_iG_C\rangle
      \le\langle G_C,w_i\rangle=\int_C p_i\,d\lambda .
\]
Sum over pairs and take limits to get
\begin{equation}\label{eq:gridmass}
           p^r\le\binom r2\max_i\int_C p_i\,d\lambda .
\end{equation}
On the exceptional set in \eqref{eq:gridtail} every
$p_i$ is less than $1/M$. This gives the tail bound
and hence the asserted covering and return conclusion.

\paragraph{Image probabilities.}
Let $K_0\subset\Omega$ be compact and take
$C=\{y\in B:a_y\in K_0\}$. By self-adjointness of $P_i$,
\[
 \int_C p_i\,d\lambda
 =\langle P_iG_C,G_B\rangle
 =\lim_j\int_B\frac1{N_j}\sum_{n=1}^{N_j}
     1_C(T_i^n y)\mathbf1_{\{a_{T_i^n y}=S^n a_y\}}\,
                                      d\lambda(y).
\]
Each summand is at most $\mathbf1_{K_0}(S^n a_y)$,
so \eqref{eq:intlaw} bounds the limit by $b\gamma(K_0)$.
For the stronger estimate use instead
$\|P_iG_C\|_2^2$ before the inequality above. Its
limit has the very same expression integrated only
over $C$, hence is at most $p\gamma(K_0)$ when the
individual words are generic for $\gamma$ almost
everywhere on $B$. This includes the ergodic case
by Theorem~\ref{thm:intlaw}. The pair count and
inner regularity give both improved constants.
\end{proof}

\subsection{Linear independence forced by oscillation}
\label{sec:pivots}

Keep $B,b,\rho,\gamma$ of \eqref{eq:intlaw}. For
$f\in C(\Omega)$ put
\[
       M_N(f,z)=\frac1N\sum_{n=1}^N f(S^n z),\qquad
       \operatorname{osc}(f,z)=
          \lim_{L\to\infty}\sup_{N,M\ge L}|M_N(f,z)-M_M(f,z)|.
\]
Write $\gamma^+=\gamma$. Pass to a further subsequence
in \eqref{eq:intlaw} along which
$(bN_j)^{-1}\sum_{n=1}^{N_j} S^{-n}_*\rho$
has a weak limit $\gamma^-$. This is another invariant
probability. We impose no condition on it.

\begin{theorem}\label{thm:pivots}
Suppose $\operatorname{osc}(f,a_y)>\delta>0$ on
a set of positive measure in $B$. For each $m\ge2$
there is a shift-invariant coupling $\kappa$ of $r=m^k$
copies of $\gamma$, concentrated on compatible grids,
with the following property. Number the vertices
$1,\ldots,r$ and let $G^\pm$ be any Borel sets of full
$\gamma^\pm$-measure, respectively. There are grids
$z(j)$ in the support of $\kappa$ and integers
$t_i(j)$ such that for every vertex $i$,
\[
        S^{t_i(j)}z(j)\longrightarrow z^{(i)},\qquad
        \operatorname{osc}(f,z^{(i)}_i)>\delta,\qquad
        z^{(i)}_h\in G^+\cup G^-\quad(h\ne i).
\]
Here $S$ acts on all words of the grid simultaneously.
The grids $z(j)$ can be taken in any prescribed
$\kappa$-conull set. The shifts for distinct vertices
can be taken with pairwise distances tending to infinity.
\end{theorem}

\begin{proof}
\textbf{A common support.}
For each fixed grid of integer choices in the proof
of Theorem~\ref{thm:intlaw} take one completed coupling
as there, without assuming the presence of identical
words. Let $\kappa$ be a convex combination of these
couplings giving every choice positive weight.
Almost every actual grid of aligned words with all
vertices in $B$ lies in the support of $\kappa$.
In fact the subprobability limit before symmetrization
is dominated by a finite multiple of $\kappa$ for
these fixed choices, since the identity permutation
has positive weight. The integral of the distance
to the closed support therefore tends to zero in the
corresponding time averages over $B'$ along the
subsequence used to take this limit. If the distance
at zero were positive on a set of positive measure,
approximate it uniformly by a continuous finite-window
test. Use the recurrence argument for $D_L$ in
Section~\ref{sec:integrated} on a positive measure
set where the distance is bounded below, taking the
approximation error less than a quarter of that bound.
This gives a positive lower limit for the distance
integrals, a contradiction.

\paragraph{Resetting each vertex.}
By inner regularity choose a compact subset $C$ of
$\{z:\operatorname{osc}(f,z)>\delta\}$ such that
$p=\rho(C)>0$. Let $H_j=\lfloor N_j/k\rfloor$ and use
the random grid of Section~\ref{sec:integrated} with
this side length. Condition on every vertex belonging
to $B_0=\{y\in B:a_y\in C\}$, an event of probability
at least $p^r$. Write $z$ for its grid of aligned
words and $t_i=s(u(i))$ for the sum of the integers
at vertex $i$. Pass to a joint weak limit of the
$r$ grids $S^{t_i}z$ with this conditioning. In the
$i$-th grid word $i$ belongs to $C$, also in the limit.

For $h\ne i$ the $h$-th word in this grid is
$S^{t_i-t_h}a_{T^{u(h)}y}$. The law of this word
under the conditioning is bounded as a measure by
\[
        \frac1{p^r H_j}\sum_{d=-kH_j}^{kH_j} S^d_*\rho .
\]
Indeed retain only the requirement $T^{u(h)}y\in B$,
use invariance for the fixed integer choices and the
bound $1/H_j$ on each value of their difference of
sums. The limiting marginal is thus dominated by
$kb p^{-r}(\gamma^++\gamma^-)$, as is seen by testing
nonnegative continuous functions. Consequently there
is a point in the support of the joint limit with
all the asserted properties.

Approximate this point by realizations along a subsequence,
using open neighborhoods of positive limiting mass.
For any fixed separation the probability of violating
it tends to zero even under the conditioning, by the same
difference bound. Thus we can require increasing
separations. By the first paragraph the original aligned
grid is in the support of $\kappa$ almost surely.
Finally at each stage approximate that grid inside
any prescribed conull set closely enough to retain
the simultaneous approximation after the finitely
many shifts, by continuity. Relabel the subsequence.
\end{proof}

\begin{theorem}\label{thm:gridrank}
Suppose for every $\epsilon>0$ there is $m\ge2$ such
that under every invariant coupling of $r=m^k$ copies
of $\gamma$ concentrated on compatible grids, almost
every grid $z$ has complex coefficients $c_i$ with
\[
      \max_i |c_i|=1,\qquad
      \sup_{n\in\mathbb Z}
          \left|\sum_{i=1}^r c_i f(S^n z_i)\right|\le\epsilon .
\]
Then $M_N(f,a_y)$ converges for almost every $y\in B$.
In particular for the coordinate test it suffices that
at some fixed grid size every such coupling almost
surely gives linearly dependent words.
\end{theorem}

\begin{proof}
If convergence fails take $\delta$ as in
Theorem~\ref{thm:pivots} and use $\epsilon<\delta/2$.
Choose $G^\pm$ by Birkhoff for $f$. Along the grids
of the theorem satisfying the displayed bound, pass
to a subsequence with converging coefficient vectors.
The same limiting coefficients work on every $z^{(i)}$
by shifting the bound and passing to limits.
Choose $i$ with limiting coefficient of modulus one.
On $z^{(i)}$ all other terms have convergent averages,
so the oscillation at $i$ is at most $2\epsilon$,
a contradiction.
\end{proof}

In particular a failure forces invertible finite
matrices of differences. For each $m$, each lower
length cutoff and any $\eta>0$, there is a compatible
coupling as above giving positive probability to grids
admitting a matrix
\[
       \left(M_{N_i}(f,S^{t_i}z_h)
                     -M_{N'_i}(f,S^{t_i}z_h)\right)_{i,h=1}^r
\]
with all lengths past the cutoff, diagonal moduli
greater than $\delta$ and off-diagonal moduli less
than $\eta$. Indeed first choose the two lengths
for each row on $z^{(i)}$ using convergence away from
$i$, then use openness and the approximation from
the support. Taking $(r-1)\eta<\delta$ gives
invertibility.

The rank condition may apply when there are no forced
repetitions. Take $k\ge2$ and the law of
$z_n=\exp(2\pi\mathrm i(x+n\alpha))$ with a uniform
circle coordinate $x$ and fixed irrational $\alpha$.
All words in its support are proportional. Yet on any
fixed grid one may use phases
$x+\sum_\ell d_{\ell,\omega_\ell}$ at the vertices
with all the sums distinct modulo one. This gives an
invariant coupling with distinct words. The phases
are compatible since each summand depends on just
one coordinate and $k\ge2$. This law itself occurs
with one rotation input and the remaining inputs
constant.

\subsection{Approximation with compact families of multipliers}
\label{sec:gridmultipliers}

Keep the notation of Section~\ref{sec:integrated}.
For a vertex $i$ with coordinates $(i_1,\ldots,i_k)$
and an axis $\ell$, put
\[
     A(i,\ell)=\{v:v_\ell\ne i_\ell\},\qquad
     q=|A(i,\ell)|=(m-1)m^{k-1}.
\]
Read the subtuple $z_{A(i,\ell)}$ in lexicographic order,
with the simultaneous shift on its $q$ words.
For $m=2$ this is the opposite face. For larger $m$
it includes all parallel faces missing the vertex.

Let $\mathcal M\subset\mathbb C^{\mathbb Z}$ be compact
for coordinatewise convergence, with $S\mathcal M=\mathcal M$.
We require that for every invariant probability $\eta$
on $\Omega^q$ and every $g\in C(\Omega^q)$, for $\eta$-almost
every $x$ the averages
\begin{equation}\label{eq:multiplierWW}
             \frac1N\sum_{n=1}^N c_n g(S^n x)
\end{equation}
converge simultaneously for all $c\in\mathcal M$.
For example one may take any such compact invariant
family of nilsequences by \cite[Theorem~1.5]{EZK}.
This includes all polynomial phases of a fixed bounded
degree, parametrized by the coefficients modulo one.
Only the conull set must be common to the multipliers.
No uniform rate of convergence is needed.

\begin{theorem}\label{thm:gridmultipliers}
Fix $f\in C(\Omega)$. Suppose that for arbitrarily
small $\epsilon>0$ there are integers $m\ge2$,
$L,J\ge1$, a family $\mathcal M$ as above containing
zero, and a compact set $\mathcal F\subset C(\Omega^q)$
in the uniform norm with the following property.
In every invariant coupling of $r=m^k$ copies of
$\gamma$ concentrated on compatible grids, almost
every grid $z$ admits a vertex $i$ and choices
$c^{\ell,j}\in\mathcal M$, $g_{\ell,j}\in\mathcal F$
for $1\le\ell\le k$, $1\le j\le J$, satisfying for every
$t\in\mathbb Z$
\begin{equation}\label{eq:gridmult}
 \frac1L\sum_{n=t+1}^{t+L}
  \left|f(S^n z_i)-\sum_{\ell=1}^k\sum_{j=1}^J
             c^{\ell,j}_n g_{\ell,j}(S^n z_{A(i,\ell)})\right|
                 \le\epsilon .
\end{equation}
Then the prefix averages of $f(S^n a_y)$ converge for
almost every $y\in B$. The choice $f(x)=x_0$ gives
the ordinary commuting product.
\end{theorem}

\begin{proof}
Suppose the tail diameter exceeds $\delta>0$ on a
positive measure subset of $B$. Use the hypothesis
with $2\epsilon<\delta$. We strengthen the choice of
the limiting grids in Theorem~\ref{thm:pivots}.

For each $(i,\ell)$ consider the law of
$(S^{t_i}z)_{A(i,\ell)}$ in the random grid of that
proof \emph{before} conditioning on all the returns.
Fix $y$ and every integer choice except $u_\ell^{i_\ell}$.
None of the aligned words in $A(i,\ell)$ uses that
integer. It enters $t_i$ additively and is uniform on
$\{0,\ldots,H_j-1\}$. Thus the joint distribution of
this subtuple after shifting by $t_i$ is an average
of $H_j$ successive simultaneous shifts. Every weak
limit is invariant by the endpoint bound.

Pass to a common subsequence giving one such
unconditioned limit $\eta_{i,\ell}$ for every pair
and the joint limit of all the conditioned grids in
Theorem~\ref{thm:pivots}. The corresponding face
marginal of the latter limit is dominated by
$p^{-r}\eta_{i,\ell}$ since the conditioning event
has probability at least $p^r$. For each $\eta_{i,\ell}$
take a Borel conull set satisfying
\eqref{eq:multiplierWW} for all $g\in\mathcal F$
and all $c\in\mathcal M$. Indeed take countably many
dense tests first. Compactness and shift invariance
give $\sup_{c\in\mathcal M,n}|c_n|<\infty$, so uniform
approximation suffices. Choose the support point of
the joint limit in that proof also satisfying all these
conull conditions, then approximate it as there.

For each fixed $i$ the condition that some choices
satisfy \eqref{eq:gridmult} is closed by compactness
of the parameter spaces. It is invariant under shifting
the whole grid since the multipliers can be shifted
as well. The finite union over $i$ therefore contains
the support of the coupling supplied by
Theorem~\ref{thm:pivots}. Along a subsequence of its
approximating grids the same $i$ works. Shift those
grids to center this vertex as in that theorem.
The limiting grid still satisfies \eqref{eq:gridmult}
at $i$, and for each $\ell$ the subtuple on $A(i,\ell)$
lies in the chosen conull set for $\eta_{i,\ell}$.
Thus the right-hand sum inside the absolute
value has convergent prefix averages. Partitioning
a prefix into complete blocks of length $L$ and a
remainder, the upper mean absolute error is at most
$\epsilon$. The tail diameter at $i$ is at most
$2\epsilon$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:modulatedpairs}
Suppose that for arbitrarily small $\epsilon>0$ there
are $m\ge2$, $L\ge1$ and a compact shift-invariant
family $\mathcal P$ of unimodular nilsequences such
that almost every grid under each coupling as above
has distinct vertices $i,v$ and $c\in\mathcal P$
satisfying
\[
     \sup_{t\in\mathbb Z}\frac1L\sum_{n=t+1}^{t+L}
                     |(z_i)_n-c_n(z_v)_n|\le\epsilon .
\]
Then the empirical measures of $a_y$ converge weakly
for almost every $y\in B$.
\end{theorem}

\begin{proof}
Take a monomial $f$ of degree $d\ge1$ in coordinates
and their conjugates, repeated factors allowed.
Write $R\ge1$ for a bound on the modulus in $D$.
For the indicated pair choose an
axis $\ell$ where $v_\ell\ne i_\ell$. Use the test
$f$ of the corresponding component of $z_{A(i,\ell)}$,
with multiplier $n\mapsto f(S^n c)$, using the same
monomial on unit complex sequences. The $q$ possible
component tests form a finite family. The multipliers
form a compact invariant family of nilsequences by
closure under products, shifts and conjugation.
Adjoin the zero sequence for the unused axes and
take $J=1$.
Telescoping bounds the error in \eqref{eq:gridmult}
by $dR^{d-1}\epsilon$ since the original error estimate
holds on every translated block. Apply
Theorem~\ref{thm:gridmultipliers} and intersect the
conull sets for the countably many monomials.
Their linear span is uniformly dense in $C(\Omega)$,
which gives the claim.
\end{proof}

\subsection{Absolute continuity on the set of generic products}
\label{sec:cubeexclusion}

Write $S$ for the left shift. Fix an invariant probability
$\nu$ on two-sided sign words. For an integer $k\ge1$ use
the following condition on $2^k$ copies of this process.
For every shift-invariant probability on the tuple of
words $(z_\omega)_{\omega\in\{0,1\}^k}$ with all marginals
$\nu$,
\begin{equation}\label{eq:paritydiagonal}
 \left[\prod_{\omega}(z_\omega)_n=1
           \text{ for all }n\in\mathbb Z\text{ almost surely}\right]
 \ \Longrightarrow\
 \Pr\{z_\omega=z_{\omega'}\text{ for some }\omega\ne\omega'\}=1 .
\end{equation}
The pair can depend on the tuple, but the two entire
words must agree.

\begin{theorem}\label{thm:cubeexclusion}
Assume \eqref{eq:paritydiagonal}. For commuting probability
automorphisms $T_1,\ldots,T_k$ of $(Y,\lambda)$ and bounded
complex measurable functions $g_i$ write
\[
    a_y(n)=\prod_{i=1}^k g_i(T_i^n y),\qquad n\in\mathbb Z .
\]
Regard the words as taking values in a fixed closed disk
containing the signs and all these products. On the set
$B_\nu$ of starts $y$ for which $a_y$ is generic for
$\nu$, the image measure
$\rho=(y\mapsto a_y)_*(\lambda|_{B_\nu})$ satisfies
\begin{equation}\label{eq:cubeimage}
        \rho(C)^{2^k-1}\le k\,2^k(2^k-1)\,\nu(C)
                 \qquad\text{for every Borel set }C .
\end{equation}
In particular $\rho\ll\nu$.
For $k\ge2$ its density belongs to weak $L^r(\nu)$ with
\[
                          r=\frac{2^k-1}{2^k-2}.
\]
Here genericity means weak convergence to $\nu$ of the
empirical laws on positive prefixes.

If $\nu$ is weakly mixing and is not a point mass, let
$E$ consist of all generic sign words $a$ for which
$\liminf_N N^{-1}\sum_{n=1}^N|a_n-z_n|=0$ for a set of
partners $z$ of positive $\nu$-measure. Then
\[
       \inf_{a\in E}\limsup_N \frac1N\sum_{n=1}^N
                 |a_y(n)-a_n|>0\qquad\text{for almost every }y .
\]
The gap may depend on $y$, with infimum over an empty
set interpreted as infinity. No pointwise convergence
assumption at shorter lengths is needed.
\end{theorem}

\begin{proof}
If $\lambda(B_\nu)>0$, use $B=B_\nu$ in
\eqref{eq:intlaw}. Then $\gamma=\nu$ by bounded
convergence. With $m=2$ compatibility for sign
words is exactly the premise in \eqref{eq:paritydiagonal}.
Apply \eqref{eq:ergbound} to obtain \eqref{eq:cubeimage}.
Theorem~\ref{thm:gridfibers} even permits replacing
the constant by $\binom{2^k}2$. The estimate is
trivial when $B_\nu$ is null. Applying the bound
to $\{d\rho/d\nu>t\}$ and using $\rho(C)\ge t\nu(C)$
there gives the weak $L^r$ estimate.

\paragraph{Positive distance.}
A word at zero upper mean distance from the set $E$
in the sense of the infimum in the statement is generic
for $\nu$. Indeed approximate any continuous test by one
depending on a fixed finite window, and use uniform
continuity and the upper mean error on that window.
Such a word $b$ also satisfies
\[
   \mathop{\rm ess\,inf}_{z\sim\nu}\liminf_N
      \frac1N\sum_{n=1}^N |b_n-z_n|=0
\]
by the triangle inequality. This last condition defines
a measurable $\nu$-null set by Birkhoff on the ergodic
product $\nu\times\nu$, since two independent initial
signs disagree with positive probability. Absolute
continuity proves the assertion.
\end{proof}

\subsection{A residual class of subshifts}
\label{sec:genericshifts}

Fix a finite alphabet $\mathcal A$ with at least two
symbols. In the space of nonempty two-sided subshifts on
$\mathcal A$ with the Hausdorff metric, let $\mathcal X$ denote the
closure of the infinite totally transitive subshifts.
Total transitivity means that every positive power of
the shift is topologically transitive.

\begin{theorem}\label{thm:genericshifts}
For a residual set of $K\in\mathcal X$, the system
$(K,S)$ is minimal and uniquely ergodic with a weakly
mixing law $\nu$ of entropy zero. There is a dense
$G_\delta$ of $\nu$-measure zero in $K$ such that each
of its points realizes all the time-dependent joinings
of Theorem~\ref{thm:timelimits} with almost every
point of each given compact metric space $Y$ with
homeomorphism $R$ and ergodic invariant probability $\lambda$.
That is, for each such first point $a$ and $\lambda$-almost
every $y$, the weak limit points of
\[
        \frac1N\sum_{n=1}^N\delta_{(n/N,S^n a,R^n y)}
\]
are exactly $dt\,\theta_t$, with Lebesgue time on
$[0,1]$ and any measurable family of invariant
joinings of $\nu,\lambda$. In
particular for each such $a$ and $\nu$-almost every
$z$, simultaneously for every nonconstant continuous
$f:K\to\mathbb C$, the averages of
$f(S^n a)\overline{f(S^n z)}$ diverge.
\end{theorem}

\begin{proof}
By Pavlov and Schmieding \cite[Theorems~6.5 and~6.9]{Pavlov},
the stated minimality, unique ergodicity, weak mixing
and zero entropy hold on a residual set. We use also
their Theorem~6.4. The conjugacy class of the sign
system from Theorems~\ref{thm:oddtests} and~\ref{thm:supportall} is dense in
$\mathcal X$. Indeed its measure has full support and
is weakly mixing, so every positive power is ergodic
and hence topologically transitive. Its two symbols
have equal mass, so minimality and weak mixing rule
out periodic points. Its topological entropy vanishes
by unique ergodicity and the variational principle.
The fixed alphabet restriction is clopen in the space
of finite-alphabet subshifts used in \cite{Pavlov}.

Here is the matching property used in the proof of
Theorem~\ref{thm:supportall}. For $z=(z_1,\ldots,z_d)$
in the $d$-fold full shift let $Q_N(z)$ on $[1,N]$
use $(z_i)_n$ at its absolute index $n$ on the piece
$\lfloor(i-1)N/d\rfloor<n\le\lfloor iN/d\rfloor$.
Use the condition
\begin{equation}\label{eq:grid_piecefit}
         \liminf_N\frac1N
             \#\{1\le n\le N:a_n\ne Q_N(z)_n\}=0.
\end{equation}
Write $O_{d,m}$ for the open set of pairs $(a,z)$
for which the fraction is below $1/m$ at some $N\ge m$.

Work on the uniquely ergodic subspace, writing $\nu_K$
for the unique measure, which varies continuously
since every limit of such probabilities is invariant
and carried by the limiting subshift. For $a\in K$ set
\[
 H_{d,m}(K,a)=\min_{\theta}
           (\delta_a\times\theta)(O_{d,m}),
 \qquad \theta\text{ a coupling of }d\text{ copies of }\nu_K.
\]
This is lower semicontinuous even as $K$ varies.
Along a subsequence attaining the lower limit extract
a weak limit of minimizing couplings. Its marginals
are $\nu_K$, and openness gives the assertion.

For positive integers $d,m,k$ and a cylinder $U$,
require that $K$ miss $U$ or that some $a\in K\cap U$
satisfy $H_{d,m}(K,a)>1-1/k$. This condition is
relatively open since $U$ is clopen and nearby
subshifts contain points near any specified point
of $K$. It holds on the dense conjugacy class.
Indeed the dense set of first points satisfying
\eqref{eq:grid_piecefit} almost surely for every coupling
passes to every conjugate. Pull back the coupling
and apply the conjugacy, whose output symbol uses
a fixed finite window. Each mismatch affects only
a bounded number of indices and the piece boundaries
cost only $O(1)$ indices for fixed $d$.

Intersect these countably many relatively open dense
conditions. This gives a residual set in $\mathcal X$
since the uniquely ergodic subspace is residual.
For each resulting $K$, Baire's theorem in $K$ gives
a dense $G_\delta$ of points where $H_{d,m}=1$ for
all $d,m$. The arguments of
Theorems~\ref{thm:supportall} and~\ref{thm:timelimits}
now give the asserted joining limits, using only
\eqref{eq:grid_piecefit} for every coupling.
For the self-pair, the diagonal and product laws
give different limits by full support and positive
variance. Such functions exist since singleton shifts
are isolated and excluded from $\mathcal X$.
The set of first points is null by Birkhoff
for the ergodic product law, applied to one fixed
nonconstant continuous function.
\end{proof}

\subsection{No finite sign relations in a generic subshift}
\label{sec:parity}

In the space $\mathcal X$ of Section~\ref{sec:genericshifts}
we have the following additional residual property.

\begin{theorem}\label{thm:parity}
For a residual set of $K\in\mathcal X$ and every
nonconstant continuous sign $f$ on $K$, the product
\[
          n\longmapsto \prod_{i=1}^b f(S^n z_i)
\]
is nonconstant on $\mathbb Z$ whenever $b\ge1$ and
$z_1,\ldots,z_b$ are distinct points of $K$.
In particular each such sign gives an injective coding.
\end{theorem}

\begin{proof}
Every continuous sign on a subshift is a finite-window
function, hence extends to one on the full shift.
Fix such an extension, an integer $b\ge1$ and a
window $[-r,r]$. Require either that the sign be
constant on $K$, or that no tuple with all $b$ windows
distinct have constant product over $\mathbb Z$.
This is open. Constancy on $K$ is open, and the
existence of a forbidden tuple is closed by compactness,
using the clopen finite-window distinctness condition.

To show density use the conjugacy class of the coding
of an irrational circle rotation by $\alpha\in(0,1)$
with the partition $[0,1-\alpha),[1-\alpha,1)$.
Use the closure of the codings of phases outside
$\mathbb Z\alpha$ in the circle. Every point is a
one-sided limit at some phase, by taking a convergent
subsequence of phases approaching from one side.
Every word of this subshift occurs on an open interval
of phases, so minimality of the rotation gives bounded
gaps, also in limits. The subshift has no periodic
points, since a nonzero multiple of $\alpha$ changes
the partition on an open interval and every orbit
meets that interval away from the boundaries. Each
positive power is transitive by density of the orbits
of the corresponding rotation power. Length-$n$ words
come from the intervals between at most $n+1$ boundary
points, giving zero entropy. Thus \cite[Theorem~6.4]{Pavlov}
gives the required density of the conjugacy class.
The assertion for all continuous signs is preserved
by conjugacy.

For a nonconstant continuous sign on the rotation
coding, its values off $\mathbb Z\alpha$ are a step
function of the phase. Its finite jump set is
$\{j\alpha:j\in J\}$ for a nonempty finite
$J\subset\mathbb Z$. Indeed it depends on finitely
many partition names, and off-boundary codings are
dense. Along a one-sided limiting coding all its
values are the corresponding one-sided limits.
A phase has at most two codings, and two codings at
the same phase necessarily come from the opposite sides.

Assign the distinct points in the assertion their
phases and sides. First suppose at least one phase
occurs just once. Away from finitely many times
the product is given by a step function evaluated at
$n\alpha$, with paired phases cancelling. In one
class of singleton phases modulo $\mathbb Z\alpha$
write the phases as $t+d_i\alpha$ with distinct
integers $d_i$. The potential jumps in this class
are at $-t+(j-d_i)\alpha$. The largest index
$\max J-\min_i d_i$ occurs exactly once, and other
classes cannot cancel it. Hence there is a genuine
jump, so the product takes both signs infinitely often.

Otherwise all phases are paired and must belong to
$\mathbb Z\alpha$. Write the distinct paired phases
as $d_i\alpha$. The product of the two one-sided
limits at each such phase is negative precisely at
times in $J-d_i$. The largest time in these finite
sets occurs just once. Thus the product is negative
there and positive outside their union. This treats
also the exceptional codings. Intersect the countably
many open dense conditions to finish the proof.
\end{proof}

Thus on a residual class from the two preceding
theorems every nonconstant continuous sign observation
simultaneously has the following properties.
The coding is a conjugacy onto its image. The image
law satisfies \eqref{eq:paritydiagonal} for every $k$,
since a tuple of distinct coded words cannot have
constant product. Theorem~\ref{thm:cubeexclusion} thus
applies at all arities. Yet in this same coding a
dense $G_\delta$ of first points matches almost every
sample on subsequences, using the diagonal joining
and the continuous mismatch indicator.
The positive distance from that set holds at almost
every start for each fixed commuting product. It does
not require pointwise convergence at any lower arity.

\subsection{Windows chosen before the commuting system}
\label{sec:windows}

There is an additional separation valid for every
uniquely ergodic weakly mixing system. It uses a
smaller residual set and gives a numerical bound.
Put $\overline d(b,a)=
\limsup_N N^{-1}\sum_{n=1}^N|b_n-a_n|$.

\begin{theorem}\label{thm:windows}
Let $S$ be a homeomorphism of a compact metric space
$K$ with a unique invariant probability $\nu$, weakly
mixing. There is a dense $G_\delta$ set $G\subset K$
and for each $a\in G$ a sequence of integer intervals
$[L_j(a),U_j(a)]$ with $L_j(a)\to\infty$ and
$U_j(a)/L_j(a)\to\infty$, with the following property.
For any given finite commuting tuple and bounded
inputs as in Section~\ref{sec:integrated}, for almost
every $y$ simultaneously for all $a\in G$ and all
centered continuous $f$ on $K$,
\[
        \max_{L_j(a)\le N\le U_j(a)}
       \left|\frac1N\sum_{n=1}^N f(S^n a)a_y(n)\right|
                                     \longrightarrow0 .
\]
For any nonconstant continuous sign observation $v$
of mean $m$ this gives, on the same set,
\[
       \inf_{a\in G}\overline d\big(a_y,(v(S^n a))_n\big)
                                                    \ge 1-|m|.
\]
The constant is sharp, by taking a constant product
equal to a more frequent sign when the points are
generic, as they are here.
\end{theorem}

\begin{proof}
First, for fixed $f$ and number $k$ of maps the
$L^2(\lambda)$ norm of the indicated average at $N$
tends to zero uniformly over $a\in K$, the systems
and inputs bounded by one. We spell out the uniform
version of the induction in \cite[\S6]{GoelReturns}.
For zero maps it is uniform ergodicity. For $k\ge1$
apply Hilbert space van der Corput with fixed averaging
block length $H$. At lag $h>0$ the inner product
uses $(f\circ S^h)\bar f$ and the $k$ inputs
$(g_i\circ T_i^h)\bar g_i$. Substitute $T_k^n y$
for $y$ to leave one fixed input and $k-1$ maps
$T_i T_k^{-1}$. For each fixed $h$, subtract the
mean of the new $f$ test. The centered contribution
tends to zero uniformly by induction and
Cauchy--Schwarz. The rest is bounded by the modulus
of the mean. Thus the upper limit of the squared
norm, after taking the supremum, is at most
\[
       \frac{\|f\|_\infty^2}{H}
       +\frac2H\sum_{h=1}^{H-1}
               \left|\int f\circ S^h\,\bar f\,d\nu\right|.
\]
The endpoint errors for fixed $H$ tend to zero
uniformly by boundedness. Let $H$ grow and use weak
mixing.

Choose a dense sequence $(f_i)$ of centered
continuous tests in their unit ball and a sequence
$(a_j)$ visiting each nonempty open set infinitely
often. Choose $L_j$ increasing to infinity so that
for $N\ge L_j$, the uniform norm estimate above is
at most $2^{-j}$ for the first $j$ tests and
$k\le j$. Use $U_j=(j+1)L_j$ and $L_j\ge j$.
On this interval take a grid with gaps at most
$2L_j/j$, including both endpoints, of size $O(j^2)$.
For each fixed system and unit inputs the probability
that any grid average at $a_j$ with the first $j$
tests exceeds $1/j$ in modulus is $O(j^5 4^{-j})$.
By Borel--Cantelli and interpolation, almost surely
all these averages are $O(1/j)$ throughout the interval
eventually.

Choose an open neighborhood $V_j$ of $a_j$ on which
all the first $j$ test values at times $1$ through
$U_j$ differ from those at $a_j$ by less than $1/j$.
The limsup of these neighborhoods is a dense $G_\delta$.
For each point therein use the subsequence of all
its membership indices. Uniform approximation and
scaling give the assertion. For the distance bound
use $f=v-m$. Along the selected intervals the average
of $(v(S^n a)-m)v(S^n a)$ tends to $1-m^2$.
Divide by $\|v-m\|_\infty\le1+|m|$ when $|m|<1$.
For $|m|=1$ the bound is trivial.
\end{proof}

\subsection{Excluding a commuting product at a first failure}
\label{sec:productexclusion}

Let $P(r)$ denote almost sure convergence of the ordinary
prefix averages of every bounded product for $r$ commuting
probability automorphisms from a common start on any
probability space. Write $S$ for the two-sided sign shift.
For a fixed weakly mixing invariant sign law $\nu$ other
than a point mass, let $E_\nu$ consist of its generic words
$a$ such that
\begin{equation}\label{eq:perfectmatch}
 \liminf_N \frac1N\sum_{n=1}^N |a_n-z_n|=0
       \quad\text{for a positive $\nu$-measure set of }z .
\end{equation}
Genericity here uses all finite patterns on positive
prefixes.

\begin{theorem}\label{thm:productexclusion}
Let $k\ge2$ and assume $P(k-1)$. For fixed commuting
probability automorphisms $T_1,\ldots,T_k$ on
$(Y,\lambda)$ and fixed bounded complex measurable $g_i$,
put $b_y(n)=\prod_i g_i(T_i^n y)$. Then
\[
           \inf_{a\in E_\nu}\overline d(b_y,a)>0
                     \qquad\text{for almost every }y ,
\]
with infimum of the empty set interpreted as infinity.
In particular this holds unconditionally through three
maps by \cite[Theorem~1.1]{GXZ}. It holds also at the
first arity where $P(k)$ might fail.
\end{theorem}

\begin{proof}
For the fair independent sign law the set $E_\nu$ is
empty by the strong law for the independent fair signs
$a_nz_n$ at fixed $a$. Otherwise there is a nonempty
finite $D\subset\mathbb Z$ such that
\[
        F(z)=\prod_{r\in D}z_r,\qquad
        0<|m|<1,\qquad m=\int F\,d\nu .
\]
Indeed some nonempty moment is nonzero since these
moments determine every finite distribution. If one
has modulus one then the corresponding sign product
is constant almost surely at every translate. The two
extreme indices of this relation determine either end
from the remaining signs, so only finitely many full
words can occur. Weak mixing would force a point mass.

Put $u_i=g_i/|g_i|$ where $g_i\ne0$ and $u_i=1$
elsewhere. Set
\[
  c_y(n)=\prod_i u_i(T_i^n y),\qquad
  v_i=\prod_{r\in D}u_i\circ T_i^r,\qquad
  M_y(n)=\prod_i v_i(T_i^n y)=\prod_{r\in D}c_y(n+r).
\]
For $|a_n|=1$ one has $|c_y(n)-a_n|\le2|b_y(n)-a_n|$,
also at zeros. Thus if the infimum in the theorem is
zero, $y$ belongs to the measurable set $B$ given by
\begin{equation}\label{eq:matchset}
  \frac1N\sum_{n=1}^N M_y(n)\to m,\qquad
  \mathop{\rm ess\,inf}_{z\sim\nu}\liminf_N
      \frac1N\sum_{n=1}^N |M_y(n)-F(S^n z)|=0 .
\end{equation}
Indeed for $a\in E_\nu$ the upper mean distance between
$M_y(n)$ and $F(S^n a)$ is at most
$2|D|\,\overline d(b_y,a)$ by telescoping, with fixed
shifts costing a vanishing boundary error. Use genericity
for the first assertion and \eqref{eq:perfectmatch} for
the second. The sets of partners realizing arbitrarily
small errors may depend on the tolerance.

\paragraph{Dropping one map.}
For $h\ge1$ let $B_h=B\cap T_1^{-h}B$. The first
factor cancels in the ratio
\[
 R_h(n,y)=M_{T_1^h y}(n-h)\overline{M_y(n)}
         =\prod_{i=2}^k
          \big((v_i\circ T_i^{-h}T_1^h)\overline{v_i}\big)(T_i^n y).
\]
By $P(k-1)$ the averages
\begin{equation}\label{eq:shortmatch}
        \frac1N\sum_{n=1}^N R_h(n,y)F(S^n z)
\end{equation}
converge for $\lambda\times\nu$-almost every $(y,z)$.
Use $T_2\times S$ and $T_i\times\mathrm{id}$ for $i>2$,
including $F$ in the first input.
For almost every fixed $y$ the limit is constant in
$z$. Indeed for $F-m$ the squared $L^2(\nu)$ norm of
these averages is bounded by
\[
     \frac2N\sum_{h'=0}^{N-1}
       \left|\int (F-m)(F\circ S^{h'}-m)\,d\nu\right|\to0
\]
by weak mixing. The distance in $L^2$ to constants thus
tends to zero and bounded convergence gives the claim.

For almost every $y\in B_h$ the constant equals $m$.
In fact replacing $F(S^n z)$ by $M_y(n)$ gives averages
tending to $m$ by the first condition in
\eqref{eq:matchset} at $T_1^h y$. By the second condition
at $y$, the lower limit of the absolute replacement
error can be made arbitrarily small inside any conull
set of partners. Integrating \eqref{eq:shortmatch} in
$z$ and using $m\ne0$ now gives
\[
   \frac1N\sum_{n=1}^N R_h(n,y)\to1,\qquad
   \frac1N\sum_{n=1}^N |R_h(n,y)-1|^2\to0 .
\]

\paragraph{Exact equality on returns.}
In fact $R_h(n,y)=1$ for almost every $y\in B_h$ at
every integer $n$. Otherwise, at some $n_0$ restrict
to a positive measure subset $C$ of $B_h$ on which
the factors of $R_h(n_0,y)$ lie in fixed small arcs
whose products stay at positive distance from one.
On $C\cap\bigcap_{i=2}^k T_i^{-t}C$ the same separation
holds for $R_h(n_0+t,y)$. By multiple recurrence
\cite[Theorem~A]{FKcorners} for the identity and
$T_2,\ldots,T_k$, the measures of these intersections
have positive lower Ces\`aro mean over positive $t$.
This contradicts the last display integrated over $B_h$.

Take $h=n$ simultaneously for all positive $n$.
For almost every $y\in B$, whenever $T_1^n y\in B$
we have $M_y(n)=M_{T_1^n y}(0)$. By Birkhoff for
$T_1\times S$, for almost every such $y$ and
$\nu$-almost every $z$,
\[
 \begin{split}
 \liminf_N\frac1N\sum_{n=1}^N |M_y(n)-F(S^n z)|
 &\ge \lim_N\frac1N\sum_{n=1}^N
    1_B(T_1^n y)|M_{T_1^n y}(0)-F(S^n z)|\\
 &\ge (1-|m|)\,\mathbb E_\lambda(1_B\mid\mathcal I(T_1))(y).
 \end{split}
\]
Indeed weak mixing makes the product invariant algebra
the lift of $\mathcal I(T_1)$, and
$\int |u-F|\,d\nu\ge |u-m|\ge1-|m|$ for $|u|=1$.
The right side is positive almost everywhere on $B$.
This contradicts \eqref{eq:matchset} unless $B$ is null.
\end{proof}

Only convergence of \eqref{eq:shortmatch} for each
$h\ge1$ was used from $P(k-1)$. Thus a product
violating the conclusion yields a shorter divergent
product with an independent stationary multiplier
incorporated into one of its inputs.

\subsection{One exceptional set of starts for all laws}
\label{sec:allmatch}

Let $\mathcal E$ be the union of $E_\nu$ over all
nonconstant weakly mixing sign laws. We retain the
notation of Section~\ref{sec:productexclusion}.

\begin{theorem}\label{thm:allmatch}
Suppose $k\ge2$ and $P(k-1)$ holds. For a fixed
commuting tuple and fixed bounded complex inputs,
almost every $y$ satisfies
\[
 \inf_{a\in\mathcal E}\overline d(b_y,a)=0
 \quad\Longleftrightarrow\quad
 \min_{\sigma=\pm1}\overline d(b_y,\sigma)=0 .
\]
For those same starts, for every $0<\delta\le1$,
the infimum restricted to laws with
$|\int z_0\,d\nu|\le1-\delta$ is strictly positive.
In particular no nonconstant matching law can be
chosen after observing the product to obtain exact
agreement up to density zero.
\end{theorem}

\begin{proof}
\textbf{Universal tests.}
We may work on the compact name space recording all
translates of the inputs by the generated action.
This is a standard system, and a conull set there
pulls back to one in the original space.
For each finite nonempty $D$ form $F,M_y$ and $R_h$
as before, now for all nonzero integers $h$.
By \cite[Theorem~2.1]{GoelReturns}, for almost every $y$
each $R_h(\cdot,y)$ has a mean $r_h(y)$ and
simultaneously for every weakly mixing sign law $\nu$,
\[
       \lim_N\frac1N\sum_{n=1}^N R_h(n,y)F(S^n z)
            =r_h(y)\int F\,d\nu\quad\text{for $\nu$-almost every }z .
\]
Use the $k-1$ maps in the formula for $R_h$. When
$k=2$, pad to two maps with one constant observation,
using $P(2)$ from \cite[Theorem~1.1]{GXZ}. Split
into real and imaginary parts, and subtract the mean
of $F$ to use its atomless centered spectrum. The
same conclusion applies to any fixed bounded
one-map test of $T_1^n y$, padding by constants.
Only countably many such tests will be needed.

Write $m(y)$ for the mean of $M_y$ when it exists.
For this $D$ define a measurable set $B$ by requiring
that $m(y)$ exists, is real and $0<|m(y)|<1$, and
that for every nonzero $h$ for which $m(T_1^h y)$
exists one has
\begin{equation}\label{eq:allreturn}
            m(T_1^h y)=r_h(y)m(y).
\end{equation}
Take arbitrary bounded versions for $r_h$ on null sets.

To see how this set arises, suppose that
$a_j\in E_{\nu_j}$ satisfy
$\overline d(b_y,a_j)\to0$. For each $D$ the mean
$m(y)$ then exists and equals $\lim_j\int F\,d\nu_j$,
by the same telescoping estimate used in
\eqref{eq:matchset}. If $m(T_1^h y)$ exists, compare
its averages at $n-h$ with the universal test above
for $\nu_j$. At a partner giving the match with $a_j$
and satisfying the test, the discrepancy along matching
prefixes has upper limit at most
$2|D|\,\overline d(b_y,a_j)$. Let $j$ tend to infinity.
This gives \eqref{eq:allreturn}. Thus whenever
$0<|m(y)|<1$ we have $y\in B$ without any measurable
choice of approximating words.

\paragraph{Return identities.}
For $y,T_1^h y\in B$, use \eqref{eq:allreturn}
in both directions. The moduli of the two means
are equal since $|r_{\pm h}|\le1$. Set
$\sigma(y)=\operatorname{sgn}m(y)$ on $B$ and one
elsewhere. We have $r_h(y)=\sigma(T_1^h y)\sigma(y)$.
As in Section~\ref{sec:productexclusion}, unit modulus
upgrades this mean to mean-square agreement and
multiple recurrence upgrades that to equality at every
integer time for almost every $y\in B\cap T_1^{-h}B$.
In applying recurrence first split the return set
according to the two signs. Thus simultaneously for
all $n\ge1$ and almost every $y\in B$,
\[
      M_y(n)=\sigma(y)\sigma(T_1^n y)M_{T_1^n y}(0)
                      \qquad\text{if }T_1^n y\in B .
\]
Apply the one-map universal test to the fixed function
$\mathbf1_B(y)\sigma(y)M_y(0)$. Write
$p(y)=\mathbb E(\mathbf1_B\mid\mathcal I(T_1))(y)$,
positive almost everywhere on $B$. By the return
identity, Birkhoff, and $|u-v|\ge1-\Re(u\bar v)$
for unit numbers, almost every $y\in B$ satisfies for
every weakly mixing $\nu$ and $\nu$-almost every $z$
\[
  \liminf_N\frac1N\sum_{n=1}^N |M_y(n)-F(S^n z)|
          \ge p(y)\left(1-\left|\int F\,d\nu\right|\right).
\]
Indeed restrict to the visits to $B$. The correlation
on those visits has limiting modulus at most
$p(y)|\int F\,d\nu|$. Taking $\nu=\nu_j$ contradicts
the matching comparison as $j\to\infty$.
Intersecting the countably many conull sets, for any
approximated product the limiting moments for every
nonempty $D$ must be zero or of modulus one.

\paragraph{Limit laws.}
The laws $\nu_j$ therefore converge weakly to an
invariant sign law $\rho$, by compactness and the
determination of finite distributions by sign moments.
For each $j$ there is an invariant coupling of
$\nu_j,\rho$ with coordinate mismatch probability
at most $\overline d(a_j,b_y)/2$. Indeed take a joint
empirical limit of $a_j,a_i$ and then let $i\to\infty$
along a subsequence, using the triangle inequality.

Each $\nu_j$ has entropy zero. To verify this, fix
one of its matching words. Under $\nu_j$ predict
each successive sign from all its predecessors,
including negative times. Write $q$ for the conditional
probability of a positive sign at zero given its past.
At time $n$ the conditional probability of disagreement
with the fixed word is at least
$\min(q,1-q)\circ S^n$. The differences between the
disagreement indicators and their conditional means
are bounded martingale differences. Their averages
vanish almost surely by orthogonality along squares
and interpolation. By ergodicity, matching on a set
of positive measure forces $\int\min(q,1-q)=0$,
so the present sign is determined by its past.
The entropy rate is zero by the chain rule and
convergence of the finite-past conditional probabilities.
The coupling above bounds the entropy rate of $\rho$
by that of $\nu_j$ plus the binary entropy of the
mismatch probability, since a block is recovered
from its partner and the mismatch bits. Letting
$j$ grow shows that $\rho$ has entropy zero.

Thus $\rho$ is not the independent fair sign law.
Some nonempty moment has modulus one, giving finite
support by the recurrence of signs in
Section~\ref{sec:productexclusion}. Choose a common
period $q_0$ for the support. For every $d\ge1$,
\[
  \nu_j\{z:z_{dq_0}\ne z_0\}\le \overline d(a_j,b_y)
\]
by the coupling. Ergodicity of $S^{q_0}$ for $\nu_j$
gives, on averaging over $d$, the left-hand limit
$(1-(\int z_0\,d\nu_j)^2)/2$. Consequently
$|\int z_0\,d\rho|=1$. For the corresponding constant
sign $\sigma$ we get $\overline d(b_y,\sigma)=0$
by genericity of $a_j$ and the triangle inequality.
This also proves the restricted positive gap.

\paragraph{Sharpness at the constants.}
Use the strictly ergodic weakly mixing example of
Theorems~\ref{thm:oddtests} and~\ref{thm:supportmatch}. Its law is nonatomic
since it is weakly mixing with both signs present.
Take a clopen cylinder of arbitrarily small positive
probability, and code by $\sigma$ outside it and
$-\sigma$ inside it. The resulting law is weakly
mixing and nonconstant. Coding the exceptional point
gives a generic word matching almost every coded
partner on a subsequence, since a finite window
enlarges a vanishing fraction of mismatches by only
a fixed factor, up to endpoint errors. The distance
from $\sigma$ is twice the cylinder probability,
proving the converse.
\end{proof}

\section{Localized pivot laws along commuting product orbits}
\label{sec:localizedarrays}

Let $T_1,\ldots,T_k$ be commuting invertible probability
preserving transformations with measurable inverses
on $(Y,\lambda)$ and $g_i$ bounded complex measurable
functions. We consider the word
\[
            a_y(n)=\prod_{i=1}^k g_i(T_i^n y),
                        \qquad n\in\mathbb Z .
\]
Take bounded versions throughout. As in Section~\ref{sec:wordrelations},
let $\Omega$ be the two-sided shift on a closed disk
containing every product, with left shift $S$.
An empirical law is formed by averaging point masses
at $S^n a_y$ over $1\le n\le N$.

The grid in Section~\ref{sec:wordrelations} comes from translating $y$
by $T^u=\prod_i T_i^{u_i}$ and shifting the resulting
word back by $\sum_i u_i$. Each factor then omits
one spatial coordinate. Consequently on every binary
subgrid the two products over vertices of opposite
parity agree at each time. Section~\ref{sec:wordrelations} uses the law obtained by averaging over time and starting points.
Here we localize to individual starting points,
without requiring ergodicity of the original action.

Section~\ref{sec:gridlines} first gives joint
convergence on certain unions of faces in the limiting
grids of Theorem~\ref{thm:pivots}. In
Section~\ref{sec:localized} we keep the canonical
marginals, their supports and every empirical limit
at a starting point. Section~\ref{sec:griddual}
gives a criterion for convergence. The final two subsections of this section show that the stationary constraints can allow deviations that almost every actual average does not have. The general almost sure convergence problem
remains open.

\subsection{Joint tests outside a line through the vertex}
\label{sec:gridlines}

Use the notation of Subsections~\ref{sec:integrated}, \ref{sec:pivots}, and~\ref{sec:gridmultipliers}. In particular, $N_j$ denotes the sequence of deterministic lengths used to obtain the integrated limit, and $S$ acts on grids by shifting all the words together.
Write $P(s)$ for almost sure convergence of ordinary
prefix averages for all bounded products with $s$ commuting
probability automorphisms and a common start. Let $k\ge2$,
let $V=\{1,\ldots,m\}^k$ be the vertices and let
\[
  A(i,\ell)=\{v\in V:v_\ell\ne i_\ell\},\qquad
  D(i,I)=\bigcup_{\ell\in I}A(i,\ell)
         \quad(\varnothing\ne I\subsetneq\{1,\ldots,k\}).
\]
For $|I|=k-1$ this is the complement of the line through
$i$ parallel to the omitted axis.

\begin{theorem}\label{thm:gridlines}
Fix $1\le s<k$ and assume $P(s)$. In the conclusion of
Theorem~\ref{thm:pivots} the limiting grids $z^{(i)}$
can additionally be chosen so that for every $i$ and
every $I$ with $1\le |I|\le s$ the subtuple
$z^{(i)}_{D(i,I)}$ is generic for an ergodic law
$\eta_{i,I}$ under the simultaneous shift $S$.
For the same choices, for every continuous $g$ of
this subtuple and every nilsequence $c$, the averages
\[
       \frac1N\sum_{n=1}^N c_n
            g\big(S^n z^{(i)}_{D(i,I)}\big)
\]
converge. In particular one can take $s=2$ unconditionally
for every $k\ge3$ by \cite[Theorem~1.1]{GXZ}.
At a first failure one can take $s=k-1$.
\end{theorem}

\begin{proof}
Recall the construction of the simultaneous limits.
With $H_j=\lfloor N_j/k\rfloor$ choose $y$ of law
$\lambda$ and all the integers $u_\ell^a$ independently
and uniformly from $0,\ldots,H_j-1$, independently of $y$.
At vertex $v$ put $u(v)_\ell=u_\ell^{v_\ell}$
and $t_v=\sum_\ell u_\ell^{v_\ell}$. The grid after
resetting at $i$ is
\[
       X_i(0)_v=S^{t_i-t_v} a_{T^{u(v)}y}.
\]
The proof in Section~\ref{sec:wordrelations} conditions on every vertex
returning to a fixed set $B_0$ of measure $p>0$,
so the conditional law is dominated by $p^{-m^k}$
times the original law.

For $b\in\mathbb Z^k$ form $X_i(b)$ by replacing
$u_\ell^{i_\ell}$ by $u_\ell^{i_\ell}+b_\ell$
for every $\ell$ in the entire formula, including the
two time offsets. No restriction is imposed on these
perturbed integers. For each fixed $i$, before any
conditioning, this gives a random array on the compact
space $(\Omega^V)^{\mathbb Z^k}$. With $e_\ell$ the
$\ell$-th unit vector and $(R_\ell X)(b)=X(b+e_\ell)$,
the law changes under $R_\ell$ by at most $2/H_j$
in total variation, by translating one uniform choice.
Moreover for every integer $n$,
\begin{equation}\label{eq:arrayface}
     X_i(ne_\ell)_{A(i,\ell)}
             =S^n X_i(0)_{A(i,\ell)} .
\end{equation}
Indeed each vertex in this subtuple avoids
$u_\ell^{i_\ell}$, leaving its only occurrence in $t_i$.

Take a common subsequence with weak limits for the
unconditioned array law for each $i$ and for the
conditioned joint law of all these arrays. Each former
limit is invariant under the commuting homeomorphisms
$R_1,\ldots,R_k$. The corresponding marginal of the
latter is dominated by $p^{-m^k}$ times this invariant
law. The closed identities \eqref{eq:arrayface}
survive the limits.

Fix $i,I$ and write $\mathcal Y=(\Omega^V)^{\mathbb Z^k}$.
Under the unconditioned invariant law for $i$, for almost
every $X\in\mathcal Y$ the empirical measures of
$(R_\ell^n X)_{\ell\in I}$ converge weakly on
$\mathcal Y^I$. Indeed apply $P(s)$ to products of
continuous tests, padding with constants. Take a
countable family whose linear span is uniformly dense
and use compactness. The limiting law is ergodic for
$R_I=\prod_{\ell\in I}R_\ell$ acting coordinatewise
by \cite[Theorem~4.1]{GoelReturns}. The same tuple admits
convergent averages against all nilsequences for every
continuous test. For $s\ge2$ use \cite[Theorem~4.2]{GoelReturns} (together with \cite[Theorem~30]{PS})
on the same countable family with a one-point subsequent
system and a constant test. For $s=1$ use
\cite[Theorem~1.5]{EZK}. Uniform approximation suffices
since each nilsequence is bounded.

For each $v\in D(i,I)$ choose $\ell(v)\in I$ with
$v_{\ell(v)}\ne i_{\ell(v)}$. Define a continuous map
$\Phi:\mathcal Y^I\to\Omega^{D(i,I)}$ by
\[
 \big(\Phi((Y_\ell)_{\ell\in I})_v\big)_t
       =\big(Y_{\ell(v)}(t e_{\ell(v)})_v\big)_0,
                       \qquad t\in\mathbb Z .
\]
It intertwines $R_I$ with $S$ on the whole space.
By \eqref{eq:arrayface} it sends the diagonal tuple
$(X)_{\ell\in I}$ to $X(0)_{D(i,I)}$ almost surely.
Thus the empirical law of this subtuple is the image
of the preceding ergodic law and is itself ergodic.
Composing tests with $\Phi$ gives the weighted assertion.

All these conull conclusions pass to the conditioned
joint limit by domination. Choose a point there satisfying
them and the support and conull requirements in the
proof of Theorem~\ref{thm:pivots} on the zero-index grids.
Projection to index zero gives the required limits, with
the same approximation by simultaneous shifts as there.
\end{proof}

Consequently the approximation criterion of
Theorem~\ref{thm:gridmultipliers} extends under $P(k-1)$ to
continuous tests on complements of lines in place
of opposite faces, with compact shift-invariant
families of nilsequence multipliers. Indeed use the
theorem above at $s=k-1$ in the limiting grid at
the chosen vertex. All terms on the approximating
side have convergent averages. An error of mean
modulus at most $\epsilon$ on every translate of
one block bounds the tail diameter by $2\epsilon$.
As in Section~\ref{sec:wordrelations}, compactness of the allowed tests
and multipliers ensures the approximation survives
the shifts and passage to the limit.

\subsection{Keeping the starting point's canonical law}
\label{sec:localized}

For the words $a_y(n)=\prod_{i=1}^k g_i(T_i^n y)$
take a closed disk $D$ containing all products and put
$\Omega=D^{\mathbb Z}$. For a word $w$ write
$\mathcal V(w)$ for the compact set of weak limit
points of $N^{-1}\sum_{n=1}^N\delta_{S^n w}$.
We first recall what can be fixed without assuming
convergence at arity $k$.

\begin{lemma}\label{lem:canonword}
There is a deterministic subsequence of positive
lengths on which the empirical laws of $a_y$ converge
for almost every $y$ to an ergodic measure $\eta_y$.
Moreover $a_y\in K_y=\operatorname{supp}\eta_y$
almost surely. For every fixed measurable set $B$
of positive probability, the integrated forward
and backward laws both converge along all lengths to
\[
            \gamma_B=\frac1{\lambda(B)}\int_B\eta_y\,d\lambda(y).
\]
\end{lemma}

\begin{proof}
For every continuous test $f$ on $\Omega$ the time
averages of $f(S^n a_y)$ converge in $L^2(\lambda)$,
uniformly in the initial integer of the averaging
interval, to the same function $b_f(y)$.
Indeed this follows from \cite[Theorem~1.1]{Austin}
for a monomial in coordinates and conjugates, by
grouping into one observation for each map.
Use finite sums and uniform approximation.
A common subsequence on a countable dense family
gives $\eta_y$, with $\eta_y(f)=b_f(y)$ almost
surely for each fixed $f$, and proves the integrated
formula. The empirical limits are invariant by
the endpoint estimate.

For ergodicity use the argument of
\cite[Theorem~4.1]{GoelReturns} on this subsequence.
Write $A_H f=H^{-1}\sum_{h=1}^H f\circ S^h$. Then
\[
  \int\!\int |A_H f(z)-b_f(y)|^2\,d\eta_y(z)\,d\lambda(y)
  \le\sup_{n\in\mathbb Z}
        \|(A_H f)(S^n a_y)-b_f(y)\|_{L^2(d\lambda(y))}^2
              \longrightarrow0.
\]
Indeed use the subsequence on the left at fixed $H$.
The mean ergodic theorem and a countable dense family
give ergodicity almost surely.

If $a_y\notin K_y$ on positive measure, choose a
nonnegative continuous finite-window test, from
a countable family of bumps, positive at $a_y$
and of integral zero under $\eta_y$ on a set of
positive measure. On a smaller set of positive measure
the test exceeds a fixed positive number. Restrict
further to small cells for the finitely many readings
$g_i(T_i^t y)$ used by this test. On a simultaneous
return at time $n$ under every $T_i$ the test at
$S^n a_y$ still exceeds half that number. Multiple
recurrence \cite[Theorem~A]{FKcorners} contradicts
the integrated formula on this final set.
\end{proof}

From now on let $V=\mathbb N^k$, starting at one, with distinguished
vertex $o=(1,\ldots,1)$. Write
$D_I=\{v\in V:v_\ell\ne1\text{ for some }\ell\in I\}$.
Call a grid compatible if every finite binary subgrid
has equal products on the two parities at every time.
We use simultaneous time shifts on grids.

\begin{theorem}\label{thm:localized}
Assume $P(s)$ for some $1\le s<k$. For almost every
$y$ there is a nonempty compact family $\mathcal H_y$
of shift-invariant probabilities on compatible grids
of words in $K_y$ such that
\begin{enumerate}
\item the set of marginals at $o$ is exactly
$\mathcal V(a_y)$,
\item every marginal at $v\ne o$ is $\eta_y$,
\item the joint marginal on $D_I$ is the same for
every member of $\mathcal H_y$ whenever
$1\le|I|\le s$.
\end{enumerate}
The members may all be taken invariant under separate
finite permutations of the labels on each axis fixing
label one. In particular one member has marginal
$\eta_y$ at every vertex. For $s=k-1$ the common
projections include the complement of every coordinate
line through $o$.
\end{theorem}

\begin{proof}
\textbf{Localization.}
Work in the compact space of words with Borel laws
and use compatible weak and Hausdorff metrics.
The data
\[
              \big(\eta_y,K_y,\mathcal V(a_y)\big)
\]
are measurable functions of $a_y$ on a conull set.
The first is read along the fixed subsequence. The
support meets an open set exactly when the latter
has positive measure. The cluster set is the decreasing
intersection of closures of countable tails, giving
measurability, for instance by distances to a countable
dense set. Fix any $y_*$ for which the preceding lemma
holds and the displayed data lie in the support of
their distribution. This fixes just one conull set.
Denote the triple by $(\eta_*,K_*,\mathcal V_*)$.

Take $\epsilon>0$. A positive measure set has all
three data within $\epsilon$ of this triple and
satisfies the lemma. These requirements, including
membership of the word in the support of its own
subsequence law, are Borel conditions on words.
By inner regularity choose a compact subset $C$ of
the qualifying words with positive image measure.
Take $B=\{y:a_y\in C\}$. Thus $B$ has positive measure
and both directional integrated limits are $\gamma_B$.
For $\gamma_B$-almost every word the empirical law
converges to a probability within $\epsilon$ of $\eta_*$
supported in the closed $\epsilon$-neighborhood of
$K_*$. Indeed each ergodic law in the mixture has this
property almost surely by Birkhoff.

\paragraph{A finite grid.}
Fix $m\ge2$ and take the random grid in the proof
of Theorem~\ref{thm:gridlines}, conditioning on
all the returns to $B$. We need no oscillation
hypothesis here. The conditioning has probability
at least $\lambda(B)^{m^k}$ by the successive Jensen
argument of Theorem~\ref{thm:intlaw}.
At $o$ the reset word belongs to $C$, even in the
joint weak limit. For each $v\ne o$ the limiting
marginal of its word in that same grid is absolutely
continuous with respect to $\gamma_B$. In fact,
dropping all returns except the one at $v$ bounds
the integral of a nonnegative continuous test $g$
by
\[
 \frac{1}{H\,\lambda(B)^{m^k}}
       \sum_{n=-kH}^{kH}\int_B g(S^n a_y)\,d\lambda(y),
\]
where the choices are uniform on $\{0,\ldots,H-1\}$.
This uses the $1/H$ bound on every atom of the
difference of two sums. The bound passes to the
limit by the lemma.

Choose a realization $z$ in the limiting experiment
with $z_o\in C$, every other word generic for a law
as in the localization step, and all the subtuples
on $D_I$ in this finite grid generic as proved in
Theorem~\ref{thm:gridlines}. All coordinates are
here taken after resetting at $o$. Compatibility
passes to $z$ by closedness. Let $\mathcal H$ be the
compact set of all joint empirical limits of $z$.
Every member is invariant and supported on compatible
grids. Its possible marginals at $o$ form exactly
$\mathcal V(z_o)$, within Hausdorff distance
$\epsilon$ of $\mathcal V_*$. This equality follows
by taking further subsequences in the compact product.
These marginals are supported in the closed
$\epsilon$-neighborhood of $K_*$ since $z_o$ belongs
to its own invariant support within that neighborhood.
At every other vertex the law is within $\epsilon$
of $\eta_*$ and has the same support inclusion.
On each indicated $D_I$ the projection is common
to all members of $\mathcal H$.

\paragraph{All sizes.}
Average each member over the finite group permuting
the nonfirst labels separately on each axis. Take
the weak metric from a summable weighted family of
continuous tests, so its balls are convex and
off-origin marginals stay within the prescribed
error. The origin marginal stays unchanged. The
sets $D_I$ are preserved, so the common projections
are still common. Extend each averaged law to the
infinite grid by repeating the first label for
indices above $m$. The image of this family is
compact.

Take $m\to\infty$, $\epsilon\downarrow0$ and extract
a Hausdorff limit of these nonempty compact families
inside the compact space of probabilities on
$\Omega^V$. Every finite grid constraint and each
fixed finite permutation fixing one hold eventually.
For the equality of projections take any two limiting
members, approximate them along the same subsequence,
and test on finite sets of vertices in $D_I$.
The support conditions pass to the limit by closedness,
and projection to the origin is continuous also on
compact families, giving precisely $\mathcal V_*$.
This proves the theorem. Ergodicity of the proper
projections at the finite approximation stage is
not required to survive this limit.
\end{proof}

\subsection{A variational bound from the canonical process}
\label{sec:griddual}

Fix a shift-invariant probability $\eta$ on $\Omega$,
let $K=\operatorname{supp}\eta$, and let $f$ be real
and continuous on $\Omega$. For $2\le m<\infty$ let
$X_m$ be the compact space of compatible grids on
$V_m=\{1,\ldots,m\}^k$ with entries in $K$. Write $S$
also for the simultaneous shift. The distinguished
vertex is $o$, and $\pi_v$ reads the word at vertex
$v$. For $1\le |I|\le s$ write $\pi_I$ for the
projection to $D_I\cap V_m$. Define
\[
 B_m(f,\eta)=
 \max_{\sigma,\tau}\left(\int f\circ\pi_o\,d\tau
                         -\int f\,d\eta\right),
\]
where $\sigma,\tau$ range over invariant probabilities
on $X_m$ subject to
\[
      (\pi_v)_*\sigma=\eta\quad(v\in V_m),\qquad
      (\pi_I)_*\sigma=(\pi_I)_*\tau\quad(1\le|I|\le s).
\]
The maximum exists by compactness and is nonnegative
by using the same diagonal coupling twice.

\begin{theorem}\label{thm:griddual}
The numbers $B_m$ decrease to the same maximum over
the infinite grid. The latter is unchanged by requiring
invariance under separate finite permutations of each
axis fixing the first label. Under $P(s)$, for almost
every starting point $y$ and every real continuous $f$,
\begin{equation}\label{eq:griddualupper}
  \limsup_{N\to\infty}
  \left(\frac1N\sum_{n=1}^N f(S^n a_y)-\eta_y(f)\right)
                          \le \inf_m B_m(f,\eta_y).
\end{equation}
Thus zero bounds for both signs of the real and
imaginary coordinate tests suffice for convergence
of the original averages.

For fixed $m$ the value $B_m(f,\eta)+\eta(f)$ is the
infimum of
\[
 \sum_{v\in V_m}\eta(h_v)
   +\max_{X_m}\left(U-\sum_{v\in V_m}h_v\circ\pi_v+
                                      q\circ S-q\right)
   +\max_{X_m}\left(f\circ\pi_o-U+p\circ S-p\right),
\]
where
\[
 U=\sum_{1\le |I|\le s} u_I\circ\pi_I ,
\]
over continuous real $h_v$ on $K$, $p,q$ on $X_m$
and $u_I$ on the indicated projections of $X_m$.
All the auxiliary functions may be taken to depend
on only finitely many time coordinates.
\end{theorem}

\begin{proof}
Restriction gives monotonicity. Extend maximizing pairs
to the infinite grid by repeating the first label
beyond $m$ as in Theorem~\ref{thm:localized}. In any
subsequential weak limit the constraints hold, by
testing finite sets of vertices and moving to $m$
beyond those vertices. Averaging over permutations
of the labels $2,\ldots,m$ before this passage
preserves the value and constraints. Thus one may
include the permutation invariance. For
\eqref{eq:griddualupper} take as $\tau$ a member of
the family in Theorem~\ref{thm:localized} realizing
the upper limit and as $\sigma$ one realizing $\eta_y$
at the origin. This uses a family chosen independently
of $f$. Apply also the inequality to $-f$.

For the dual formula, integration against any
admissible pair gives one inequality. For the other
let $b>B_m(f,\eta)+\eta(f)$. On the compact convex
space of pairs of probabilities before constraints,
write all marginal, projection and invariance
conditions as vanishing of continuous affine errors,
one per test function. By compactness some finite
list of errors already excludes a pair with all these
errors zero and $\tau(f\circ\pi_o)\ge b$.
Map to the vector of these errors followed by
$\tau(f\circ\pi_o)$. Its compact convex image and
the ray $\{0\}\times[b,\infty)$ are strictly separated.
The coefficient of the last coordinate in a separator
larger on the ray is positive, since it cannot be
negative and the errors can all vanish. Normalize it
to one. Combining the finitely many test functions
with the remaining coefficients and maximizing over
the two unrestricted probabilities gives the displayed
expression strictly below $b$. This proves equality.
Uniform approximation by finite-coordinate tests
on the compact spaces preserves the infimum.
\end{proof}

\paragraph{Finite alphabets.}
For a finite alphabet and a cylinder test, a decreasing
sequence of finite linear programs gives the same
upper bound in \eqref{eq:griddualupper}. Use grid side
$m$ and time window $[-m,m]$, beginning with $m$ large
enough to read $f$. Require each word block to belong
to the language of $K$, and impose compatibility within
the window. Use two probability vectors on these
finite arrays with the displayed constraints on their
block marginals. Impose equality in law of the two
overlapping windows obtained by deleting the first
or last letter at every vertex, for each probability
vector separately. Maximize the same objective with
the block observations. These finite bounds use the
block probabilities of $\eta$ as data, including which
are zero. They decrease by restriction and dominate
the infinite-grid value. For the reverse inequality
take limiting finite-dimensional distributions along
a common subsequence of optimizers. Consistency gives
two probabilities on the countable array. Every
forbidden block has probability zero, every binary
identity holds, and the overlap conditions give full
shift invariance. The projections agree and the first
marginals have the required laws. Thus this pair is
admissible on the infinite grid.

\paragraph{A test using repeated shifts.}
For a sign law $\eta$ suppose that every tuple of
$2^k$ support words with identically positive product
has its distinguished word equal to a shift of some
other word. Then $B_2(f,\eta)=0$ for every $f$
if $\eta$ is ergodic. Indeed every other vertex of
$\tau$ has marginal $\eta$ by a singleton projection
condition, and a finite choice of vertices and countable
choice of shifts show that its origin marginal is
absolutely continuous with respect to $\eta$.
Invariance and ergodicity identify that marginal.
The same proof allows relations inducing this absolute
continuity outside a null set for the other words.
More precisely it suffices that the shift conclusion
hold whenever the other words all lie in a fixed
$\eta$-conull set. This condition is imposed on the
individual support and law at a start, even if the
mixture over all starts admits further relations.

\subsection{Independent signs on coordinate lines}
\label{sec:independentgrid}

Fix $k\ge2$ and use the entire grid $V=\mathbb Z^k$,
with simultaneous time shift $S$ on the vertex words.
Write $i$ for a distinguished vertex, $L_j(v)$ for
the line through $v$ parallel to axis $j$, and
$\mathcal L$ for all such lines. Write $\beta$ for
the law of independent fair signs on $\mathbb Z$.
Compatibility is imposed on every finite binary subgrid
as in Subsection~\ref{sec:integrated}. With $i=(1,\ldots,1)$
restricting to $\mathbb N^k$ gives the indexing in
Theorem~\ref{thm:localized}.

\begin{theorem}\label{thm:independentgrid}
There is a stationary law $\kappa$ of compatible grids,
with all word marginals $\beta$, such that every
stationary sign law $\alpha$ admits a stationary grid
law $\kappa_{i,\alpha}$ supported on $\operatorname{supp}\kappa$
with the following properties.
\begin{enumerate}
\item The marginal at $i$ is $\alpha$, all other
marginals are $\beta$, and $\kappa_{i,\beta}=\kappa$.
\item On the complement of each $L_j(i)$ the joint
law agrees with the projection of $\kappa$, is ergodic,
and is independent of the word at $i$.
\item One grid in $\operatorname{supp}\kappa$ has
precisely $\{\kappa_{i,\alpha}:\alpha\text{ stationary}\}$
as its empirical limit set. All its projections in
item 2 are generic for the indicated laws.
\end{enumerate}
In particular all the projections on $D(i,I)$ for
proper $I$ agree. The canonical law $\kappa$ arises
from actual aligned products of commuting maps.
\end{theorem}

\begin{proof}
Take mutually independent signs $D_L(t)$ for
$L\in\mathcal L$, $t\in\mathbb Z$, each fair. Set
\[
          z_v(n)=\prod_{j=1}^k D_{L_j(v)}(n).
\]
Each line meeting a binary subgrid meets it twice,
so the product over that subgrid is one. The law
$\kappa$ is a factor of the independent time shift.
To see the common-start representation, write
$s(u)=\sum_j u_j$ and let
\[
       (T^u D)_L(t)=D_{L+u}(t+s(u)),\qquad
       g_j(D)=D_{L_j(0)}(0).
\]
These maps form a probability-preserving action.
Putting $T_j=T^{e_j}$ and $a_D(n)=\prod_j g_j(T_j^n D)$
gives $z_v=S^{-s(v)}a_{T^v D}$, since translating
a line along itself leaves it fixed. In particular
the actual product has law $\beta$ and its empirical
law is $\beta$ almost surely.

Given any word $w$, omit the label of $L_k(i)$
and set it equal to
\[
           D_{L_k(i)}(t)=w_t\prod_{j<k}D_{L_j(i)}(t).
\]
Write $Q_w$ for the resulting grid law. Conditional
on $w$, any $k-1$ of the incident labels still have
independent fair sign laws. Indeed omitting any one
of them gives a bijection from the $k-1$ free signs
at each time, and the other lines are independent.
No vertex outside $L_j(i)$ uses its label. This gives
the asserted projection identities for
$\kappa_{i,\alpha}=\int Q_w\,d\alpha(w)$. The kernel
commutes with shifts and taking $w$ independent with
law $\beta$ recovers the original labels. Its image
is supported on $\operatorname{supp}\kappa$ because
the original label law has full support and the grid
map is continuous. Permuting labels separately on each
axis while fixing $i$ merely permutes the free lines
and fixes the incident ones, so the laws have the
stated symmetries of Theorem~\ref{thm:localized}.

For every continuous cylinder test $G$ the function
$w\mapsto Q_w(G)$ is continuous. Hence the map
$\alpha\mapsto \int Q_w\,d\alpha(w)$ is weakly
continuous on all word probabilities. For each fixed
$w$, almost every grid $z$ under $Q_w$ satisfies
\[
       \frac1N\sum_{n=1}^N
       \big(G(S^n z)-Q_{S^n w}(G)\big)\longrightarrow0
\]
for all cylinder indicators at once. Split the sum
into residue classes of step larger than the time
span of the cylinder. Within each class these are
bounded centered independent variables, so the
strong law applies. Thus the empirical limit set
of $z$ is the image of that of $w$ under this map.

Choose $w$ with every stationary sign law as an
empirical limit. Indeed periodic orbit laws are dense
in the stationary laws of the full sign shift.
For finitely many cylinder tests, average their
long block frequencies under the desired law and
approximate this average by an equal-weight list of
such blocks. Concatenate and repeat periodically,
losing only the vanishing proportion near joins.
On the positive side of $w$ use successive runs of
periodic words, listing each periodic word infinitely
often. Make each run a whole number of periods with
length at least the stage index times the sum of its
period and all previous lengths. At the run endpoints
the preceding letters and boundary errors then have
vanishing relative cost. Fill the negative side and
zero arbitrarily. All limits are invariant, proving
the claim. Compactness now gives item 3, since the
indicated projections have the same law at every
limit point.
\end{proof}

For each $i$ choose such a grid. A single typical grid
under $\kappa$ can approach all of them along separate
sequences of positive time shifts, since almost every
orbit visits every open set meeting the support infinitely
often. For countably many vertices the shifts can be
chosen with pairwise distances tending to infinity by
successive choices on growing finite lists.
The divergent word is obtained in an exceptional grid.
The original product averages converge almost surely to zero.

\subsection{A weakly mixing example of entropy zero}
\label{sec:zerogrid}

Keep the lines and vertex $i$ of
Section~\ref{sec:independentgrid}. We now obtain two
distinct pivot laws with the same support while keeping
the entire law of each line complement unchanged.

\begin{theorem}\label{thm:zerogrid}
There are weakly mixing invariant probabilities
$\kappa_0,\kappa_1$ of entropy zero on compatible grids
with identical supports. All vertex marginals of
$\kappa_0$ are one sign law $\nu_0$ of mean zero.
Under $\kappa_1$ the pivot has a law $\nu_1$ of mean
$1/2$ and $\operatorname{supp}\nu_1=\operatorname{supp}\nu_0$.
On the complement of each line through $i$ the two
joint laws agree. In particular all nonpivot marginals
remain $\nu_0$.

There is a single grid in the common support whose
empirical laws have both $\kappa_0$ and $\kappa_1$
as limit points, while every line complement through
$i$ is generic for its common ergodic law.
The canonical law $\kappa_0$ is realized by aligned
products from commuting probability automorphisms.
\end{theorem}

\begin{proof}
\textbf{The shared clock.}
Use the tower transformation $U$ and increment $c$
of Subsection~\ref{sec:tracking}. Write
$c_t=c(U^t x)$ and let $u_0=0$,
$u_{n+1}-u_n=c_n$ for all $n\in\mathbb Z$.
Thus $|u_n|\le |n|$. The clock is weakly mixing
and by \eqref{eq:visitbound}, almost surely
\[
          \max_t N^{-1}\#\{1\le n\le N:u_n=t\}\to0 .
\]
Independently of $x$ take independent fair sign arrays
$D_L(t)$ as before. Under $\kappa_0$ the words are
\[
             z_v(n)=\prod_{j=1}^k D_{L_j(v)}(u_n).
\]
For $\kappa_1$ let $W_1(t)$ be independent signs with
probability $3/4$ of being positive, independent of
the clock and all free arrays. Set
\[
          D_{L_k(i)}(t)=W_1(t)\prod_{j<k}D_{L_j(i)}(t).
\]
Using independent fair $W_0(t)$ in place of $W_1(t)$
gives $\kappa_0$ again. The two pivot words are
$W_a(u_n)$, $a=0,1$, giving the stated means.
Conditional on the clock and the pivot scenery, the
labels on all lines except any one incident line are
independent and fair, by the same bijection as before.
This proves equality of the projections. Compatibility
holds pointwise.

\paragraph{Laws and supports.}
The time map advances $x$ by $U$ and translates every
free array and the pivot scenery by $c(x)$, using
$(\theta_b D)(t)=D(t+b)$. It preserves the product
law and advances the grid by one. It is weakly mixing.
Indeed realize $W_1$ from two further independent fair
arrays, taking the negative sign only when both bits
are negative. For any bounded base function times a
centered cylinder of finitely many fair arrays, the
absolute autocorrelation at lag $n$ is bounded by a
constant times the probability that $u_n$ lies in a
fixed finite difference set of sites. Condition on $x$
and use independence outside that event. The Ces\`aro
mean of these bounds vanishes by the visit estimate.
Together with weak mixing of the base, this suffices
by density and the weak mixing criterion on correlations.
Each sampled fair array by itself has entropy rate zero
by Theorem~\ref{thm:oddtests}, using the odd reading
$D(0)$. The joint process of the sampled arrays has
entropy zero by subadditivity for every finite collection
and approximation by finite cylinders. Both grids are
factors of such joint processes.

At fixed clock, every finite cylinder of grid words
uses finitely many scenery bits. Either choice of
$W_a$ gives positive probability to every specification
of the free bits and the pivot bits on these sites.
Thus the conditional grid laws have the same support,
and so do the unconditional laws and the two pivot laws.
The separate spatial symmetries fixing $i$ still hold.

For the commuting realization of $\kappa_0$ use the
original independent line labels. With $s(u)=\sum_j u_j$
the action at $u\in\mathbb Z^k$ sends
\[
   x\mapsto U^{s(u)}x,\qquad
   D_L(t)\mapsto D_{L+u}\big(t+u_{s(u)}(x)\big).
\]
This is a probability-preserving action by the additive
cocycle identity for the displacements. With the same
origin observations as in Section~\ref{sec:independentgrid},
resetting at vertex $v$ by $-s(v)$ gives precisely $z_v$.
In particular the ordinary product word is generic for
$\nu_0$ almost surely.

\paragraph{One grid with both limits.}
Use the same clock, free arrays and two independent
pivot sceneries $W_0,W_1$ for the two comparison grids.
Almost surely both grids are generic for their respective
laws. Put $N_0=0$. Given $N_{j-1}$ take the first
$N_j>N_{j-1}$ with
\[
      \frac1{N_j}\#\{1\le n\le N_j: |u_n|\le N_{j-1}\}
                       \le 1/j .
\]
These times exist almost surely by the visit estimate
and depend only on the clock. At site zero take $W_0(0)$.
On $N_{j-1}<|t|\le N_j$ take the bit of $W_{j\bmod 2}$
at site $t$. Use this single combined scenery in the
formula for the last incident line. On the prefix through
$N_j$ the entire grid at each time agrees with the
corresponding comparison grid except at a fraction at
most $1/j$, since $|u_n|\le N_j$ there. For a test using
a fixed time window, only a fixed multiple of this
fraction and a vanishing endpoint term are lost.
Thus the even and odd subsequences give exactly
$\kappa_0$ and $\kappa_1$, respectively.

The combined scenery is independent of the free lines
conditionally on the clock. Hence each line complement
still has its canonical distribution and is almost surely
generic by ergodicity. Every cylinder null for $\kappa_0$
has conditional probability zero for almost every clock
and is then impossible for any choice of its finitely
many bits. There are countably many such cylinders, so
the combined grid belongs to the common support almost
surely. Fix a realization with all these properties.
\end{proof}

The stationary restrictions in Theorem~\ref{thm:localized}
therefore allow even this change of marginal. To retain
the entire pivot cluster set, start with all joint empirical
limits of the last grid. They share the projections on
the line complements and their pivot projections exhaust
the pivot cluster set by compactness. If desired, for each
limit average over finite label permutations fixing $i$
in increasing boxes and take a subsequential limit.
This preserves its pivot projection and the common
projections, which are already symmetric. Taking the
closure of the resulting family adds no new pivot laws.
The two displayed laws can be kept since both already
have the symmetries. The exceptional grid is a support
point, and no positive measure of divergence for the
commuting system is asserted.

\paragraph{Sharp limitation of the bound.}
For the real coordinate $f(z)=z_0$ on sign words,
and also for its negative, both examples have
$B_m(f,\eta)=1$ at every $m\ge2$ and every
$1\le s<k$, where $\eta$ is the canonical pivot law.
In the first example take the new pivot to be the
appropriate constant sign. In the second take its
scenery to be that constant. This last change need
not preserve equality of supports. Inclusion suffices
in the optimization, and follows because every finite
choice of bits is allowed under the fair law at the
same clock. The conditional bijection still gives
all required common projections. Restrict the two
stationary grids to the finite box to obtain an
admissible pair. The canonical mean is zero, and
the new mean is one for the chosen test. No greater
value is possible. In both cases the actual scalar
averages have almost sure limit zero.

\section{Pointwise convergence for commuting products with random clocks in the limiting array}
\label{sec:randomclocks}

For bounded observations $g_j$ we ask about the
averages of $\prod_j g_j(T_j^n y)$ for commuting
probability automorphisms and a common starting
point $y$. The stationary comparisons in
Theorems~\ref{thm:independentgrid} and~\ref{thm:zerogrid} allow divergent
exceptional words even with all the specified
projections and supports. Our hypothesis retains
the space and time labels of the entire array in
that comparison, in their original positions.
In particular we impose more than a hypothesis
on the limiting law of the single word at the origin.

We recover the partition of time into visits to the
same site and then lift the individual observations.
On the recurrent part, inducing at a return separates
the fields. On the transient part we use relative
entropy and the replacement theorem of Paik and
Shmalo \cite[Theorem~21]{PS}. Neither argument needs
an almost sure convergence theorem at one fewer map.
Section~\ref{sec:separateclocks} treats distinct clocks
under the shorter convergence hypothesis. At $k=2$, pointwise convergence already follows from \cite[Theorem~1.1]{GXZ} and \cite{VDRST}, and the new content is the limit identification and equality of laws; for $k\ge3$ the unrestricted common-start problem remains open.

\subsection{Recovering the clock and lifting the line labels}
\label{sec:clocklift}

Let $k\ge2$. Let $T_1,\ldots,T_k$ be commuting probability
automorphisms with measurable inverses on $(Y,\lambda)$,
and let $g_1,\ldots,g_k$ be measurable signs.
For $u\in\mathbb Z^k$ write $T^u=\prod_j T_j^{u_j}$,
$s(u)=\sum_j u_j$ and let $\pi_j$ omit coordinate $j$,
with range $\Lambda_j=\mathbb Z^{\{1,\ldots,k\}\setminus\{j\}}$.
For $v\in\Lambda_j$ and $t\in\mathbb Z$ put
\[
        F_j(v,t)=g_j(T^w y),\qquad \pi_j w=v,\quad s(w)=t.
\]
The two conditions determine $w$ uniquely. Let $Z$ be
the full aligned grid
\[
        Z(u,t)=\prod_{j=1}^k F_j(\pi_j u,t)
               =\prod_{j=1}^k g_j(T_j^{t-s(u)}T^u y).
\]
Under $T^h$ the arguments of $F_j$ advance by
$(\pi_j h,s(h))$ and those of $Z$ by $(h,s(h))$.
Write $S$ for the shift of the time argument alone.

On a standard probability space $(X,\mu)$ take a
probability automorphism $U$ and a measurable
integer-valued function $c$. Define
\[
    u_0(x)=0,\qquad u_{n+1}(x)-u_n(x)=c(U^n x)
                           \quad(n\in\mathbb Z).
\]
Thus $u_{n+t}(x)=u_n(x)+u_t(U^n x)$.
Let $\kappa$ be the law of the model grid
\begin{equation}\label{eq:clockmodel}
       Z^*(u,t)=\prod_j D_j(\pi_j u,u_t(x)),
\end{equation}
where $x$ has law $\mu$ and all signs
$D_j(v,a)$, $v\in\Lambda_j$, $a\in\mathbb Z$, are
independent and fair, independently of $x$.
The law is invariant under $S$, by advancing the
clock and translating the scenery sites by $c(x)$.
Our hypothesis concerns one subsequential limit
on the space of whole grids,
\begin{equation}\label{eq:clocklimit}
       \frac1{N_b}\sum_{n=1}^{N_b} (S^n)_*\operatorname{law}(Z)
                        \ \longrightarrow\ \kappa
                    \quad\text{weakly},\qquad N_b\to\infty .
\end{equation}

On sign arrays on $\Lambda_j$ write
\[
       (\partial_j f)(v)
        =\prod_{\epsilon\in\{0,1\}^{\{1,\ldots,k\}\setminus\{j\}}}
                    f(v+\epsilon).
\]
With a second argument this operation acts on the
first argument alone.

\begin{theorem}\label{thm:clocklift}
Under \eqref{eq:clocklimit} there is a probability
extension of the action carrying a clock $x$ of law
$\mu$ and arrays $A_j(v,a)$ of signs such that for
each $j$ separately the entries of $A_j$ are independent
and fair, independently of $x$. Under $T^h$ the new
coordinates become
\[
        U^{s(h)}x,\qquad
        \big(A_j(v+\pi_j h,a+u_{s(h)}(x))\big)_{j,v,a}.
\]
For the masks
\[
           M_j(v,t)=F_j(v,t) A_j(v,u_t(x))
\]
we have $\partial_j M_j=1$, and their arguments advance
under $T^h$ by $(\pi_j h,s(h))$. Almost surely for all
$u,t,t'$ with $u_t(x)=u_{t'}(x)$,
\begin{equation}\label{eq:maskrepeat}
        Z(u,t)=Z(u,t'),\qquad
        \prod_j M_j(\pi_j u,t)=\prod_j M_j(\pi_j u,t').
\end{equation}
\end{theorem}

\begin{proof}
\textbf{One derivative field at a time.}
Write $B_j=\partial_j F_j$. This is read from $Z$ by
multiplying its values at the vertices of the unit box
in all directions except $j$, at any fixed $j$-th
coordinate. Every factor except $F_j$ cancels in pairs.
The same operation on the model gives
\[
        B_j^*(v,t)=(\partial_j D_j)(v,u_t(x)).
\]
The law of $B_j$ is already stationary in time, since
$T_j$ shifts its time by one without moving its spatial
argument. The reading from $Z$ is continuous and
commutes with time shifts. Thus \eqref{eq:clocklimit}
gives equality of the entire laws of $B_j$ and $B_j^*$.

The continuous group homomorphism $\partial_j$ on
$\{-1,1\}^{\Lambda_j}$ is onto. It is a composition of
the differences $f(v)f(v+e_\ell)$ for $\ell\ne j$.
Each has a continuous right inverse obtained by setting
the value at coordinate zero on each parallel line to
one and solving recursively in both directions.
Consequently $\partial_j$ carries product fair signs,
the Haar probability, to product fair signs.
In the model, conditional on $x$, the spatial arrays
$B_j^*(\cdot,t)$ are therefore one independent array
of fair signs per distinct site $u_t(x)$.

\paragraph{Equality of time partitions.}
Let $P_j$ be the equivalence relation on $\mathbb Z$
defined by equality of the whole spatial arrays
$B_j(\cdot,t)$ at two times. Denote by $P(x)$ the
relation defined by equality of $u_t(x)$.
Since $\Lambda_j$ is infinite, independent arrays at
distinct sites almost surely differ. Thus in the model
all $P_j^*$ equal $P(x)$, simultaneously over all pairs
of times. In the original system the joint law of
$(P_1,\ldots,P_k)$ is stationary in time, since
$T^h$ translates each relation by $s(h)$ and a spatial
translation does not affect equality of entire arrays.

To pass these readings through \eqref{eq:clocklimit},
test equality first on a finite spatial box and increase
it to $\Lambda_j$. For each fixed pair of times the
probability of an erroneous equality tends to zero
uniformly in simultaneous shifts of those times by
stationarity of the individual $B_j$. The same bound
holds in the model. Approximating finitely many
such tests therefore shows that \eqref{eq:clocklimit}
also holds jointly with the relations, using time
translation on both arguments of each relation.
By their joint stationarity all the actual $P_j$
coincide almost surely, with common value $P$ of
the same law as $P(x)$.

\paragraph{Repetitions at actual starts.}
Fix $u,t,t'$. The event
\[
             t\mathrel P t',\qquad Z(u,t)\ne Z(u,t')
\]
has time-averaged probability tending to zero along
$N_b$ by the joint limit and \eqref{eq:clockmodel}.
If the event had positive probability, take a positive
measure subset $C$ on which the $2k$ signs
$F_j(\pi_j u,t),F_j(\pi_j u,t')$ are fixed.
For $y\in C\cap\bigcap_j T_j^{-n}C$ these same
values occur at $t+n,t'+n$ since $T_j^n$ shifts
only the time of $F_j$. Also $(t+n)\mathrel P(t'+n)$,
using $T_1^n y\in C$. By multiple recurrence
\cite[Theorem~A]{FKcorners} the measures of the
intersections have positive lower Ces\`aro mean,
a contradiction. This proves repetition of $Z$
at every pair of equivalent times.

\paragraph{Clock and scenery on an extension.}
Draw $x$ using the conditional law of $\mu$ given
$P(x)=P$, independently of the remaining data given
$P$. This uses disintegration on the standard clock
space over the space of relations. Since $P(U^n x)$
is $P(x)$ translated by $n$, uniqueness of conditional
probabilities makes this extension invariant under
$(y,x)\mapsto(T^h y,U^{s(h)}x)$. Equivariance is
needed only for countably many shifts.

For each $j$, conditional on $P$, the law of $B_j$ is
one independent spatial array of fair signs for each
class. Indeed $P$ is read from $B_j$ itself, and the
corresponding model conditional law depends only on
the partition. By our choice of extension this remains
the law conditional on $x$. At every visited site $a$
set
\[
           H_j(\cdot,a)=B_j(\cdot,t)
                     \quad\text{for any }t\text{ with }u_t(x)=a.
\]
Use the first such time in a fixed enumeration of
$\mathbb Z$. The value is independent of that choice.
At all unvisited sites supply fresh independent arrays
of fair signs, independently across $j$ and of the
earlier data. Conditional on $x$ each $H_j$ separately
is a full array of independent fair signs.
This extension is invariant under translating these
arrays by $(\pi_j h,u_{s(h)}(x))$. In fact the visited
set for the new clock is the old set translated by
$-u_{s(h)}(x)$, the prescribed values transform as
required by the cocycle identity, and the fresh entries
have the product law on the complement.

Finally lift $H_j(\cdot,a)$ to $A_j(\cdot,a)$ under
$\partial_j$ by the uniform probability on its fiber,
independently for each $j,a$ given all the data.
This is Haar probability on the kernel translated by
the continuous right inverse above. It is measurable
and equivariant under all spatial shifts by uniqueness
of Haar probability on a coset. The stated action on
$A_j$ therefore preserves this last extension and
satisfies the group law by the cocycle identity.
For each $j$ the conditional law given $x$ is product
Haar since lifting Haar on the image by uniform fibers
recovers Haar on the domain. Hence
$\partial_j M_j=B_j^2=1$ and the claimed action on
the masks follows. The sampled labels repeat on each
class, so repetition of $Z$ gives \eqref{eq:maskrepeat}.
\end{proof}

\subsection{Independence at returns}
\label{sec:clockind}

Use the extension and notation of Theorem~\ref{thm:clocklift}.
Write $\mathcal B$ for the factor generated by $x$ and
all the arrays $M_j$. It is invariant under every map
and its inverse. We first prove that no single scenery
field has any dependence on this factor.

\begin{lemma}\label{lem:maskind}
For each $i$, the entire array $A_i$ is independent
of $\mathcal B$.
\end{lemma}

\begin{proof}
Let $\Gamma=\{u:s(u)=0\}$ and $d=k-1$.
The restriction of $\pi_i$ identifies $\Gamma$ with
$\Lambda_i$. On $A_i$ these shifts act by translations
of the spatial index alone. On $\mathcal B$ they fix
the clock and translate the spatial index of each
mask $M_j$ by $\pi_j u$.

For $H\ge1$ let $Q_H$ correspond under $\pi_i$
to the cube $\{0,\ldots,H-1\}^d$. Fix a finite reading
$V$ consisting of finitely many mask entries and a
finite partition of the clock. The entropy of the list
$V_H=(V\circ T^u)_{u\in Q_H}$ is $O_V(1+H^{d-1})$.
Indeed the clock need be given just once. At each of
the finitely many mask times and for each $j$ the
required sites lie in a translated box of side
$O_V(H)$ in $\Lambda_j$. The mixed difference identity
determines every entry from the entries on the union
of the lower faces. At an interior site use the unit
cube ending there, working in order of increasing
coordinate sum. This proves the entropy bound also
for $d=1$.

Fix a finite list $W$ of entries of $A_i$. On a
subset $E_H$ of $Q_H$ of size at least $c_W H^d$
the translates $W\circ T^u$ are independent, by
spacing their spatial windows disjointly. By the
chain rule and conditional subadditivity,
\[
  |E_H| I(W;V)
    \le \sum_{u\in E_H} I(W\circ T^u; V_H)
    \le I\left((W\circ T^u)_{u\in E_H}; V_H\right)
    \le H_{\rm Sh}(V_H),
\]
where $I$ is mutual information and $H_{\rm Sh}$ is
Shannon entropy. The first inequality uses invariance
and inclusion of $V\circ T^u$ in the list. Divide by
$|E_H|$ and take the limit. Independence of all finite
readings proves the lemma.
\end{proof}

Call the clock recurrent if almost surely
$\tau(x)=\min\{n\ge1:u_n(x)=0\}$ is finite.

\begin{lemma}\label{lem:jointind}
On a recurrent clock the fields $A_1,\ldots,A_k$
are jointly independent of one another and of
$\mathcal B$.
\end{lemma}

\begin{proof}
Fix $i$ and put $R_i=T^{\tau(x)e_i}$, meaning the
map which applies this iterate at the given point.
This is a probability automorphism modulo null sets.
Indeed on the product of the extension with counting
measure on $\mathbb Z$ take the transformation
$(y,a)\mapsto(T_i y,a+c(x))$, with $y$ now denoting
the extended point. It preserves the product measure
and $R_i$ is the first-return map to $a=0$.
The return domains at each time partition that
section modulo null sets. Their images are disjoint
and of equal respective measures, hence cover the
section modulo null sets. The same argument applies
on the factor $\mathcal B$.

The map $R_i$ fixes $A_i$ pointwise. On each $A_j$
for $j\ne i$ it shifts the spatial index by
$\tau(x)\pi_j e_i$ and leaves the site index unchanged.
The vector $\pi_j e_i$ is nonzero. On iteration the
sum of the positive return times tends to infinity,
and depends only on the clock.

Induct on the size of a subcollection, the singleton
case being Lemma~\ref{lem:maskind}. Take $i$ in the
subcollection. By induction the other fields in the
subcollection and $\mathcal B$ have product law.
On this product every $R_i$-invariant function in
$L^2$ is $\mathcal B$-measurable. To see this, test
a bounded base function times a centered cylinder
of the other fields against its iterates. After
conditioning on $\mathcal B$ the two cylinders
eventually involve disjoint variables, since each
of the spatial displacements grows at least linearly.
Their conditional correlation then vanishes.
The averages tend to zero in $L^2$ by expansion of
the square, and these products span a dense subspace
of the orthogonal complement of $\mathcal B$.

Project any bounded function of $A_i$ onto the
factor generated by $\mathcal B$ and these other
fields. The projection is $R_i$-invariant because
the factor is invariant in both directions and $A_i$
is fixed. Thus it is $\mathcal B$-measurable and by
Lemma~\ref{lem:maskind} equals the constant mean.
This completes the induction.
\end{proof}

\begin{theorem}\label{thm:clockrigid}
Under the hypotheses of Theorem~\ref{thm:clocklift}
with a recurrent clock, the original aligned array
$Z$ itself has law $\kappa$. In particular the product
averages at the common starting point converge almost
surely. If almost surely the fraction of visits to
site zero tends to zero, the limit is zero.
\end{theorem}

\begin{proof}
For each site $a$ visited by the two-sided path choose
one integer time $t(a)$ at that site, using a fixed
enumeration of $\mathbb Z$. Define
\[
         A'_j(v,a)=A_j(v,a)M_j(v,t(a))
\]
at visited sites and leave unvisited entries unchanged.
Conditional on $\mathcal B$ this is multiplication by
fixed signs, so Lemma~\ref{lem:jointind} preserves the
entire independent fair law. By the last conclusion
of Theorem~\ref{thm:clocklift}, simultaneously for
all $v,t$,
\[
       Z(v,t)=\prod_{j=1}^k A'_j(\pi_j v,u_t(x)).
\]
This uses constancy of the product of the masks on
each time class, without requiring that the masks
separately be constant there. Hence the asserted
equality of laws holds. Birkhoff applies to the
time-stationary law $\kappa$. For the last claim
the correlation of the origin product at a time
lag $n$ with itself is $\Pr(u_n=0)$ by independence.
These correlations have vanishing Ces\`aro mean by
bounded convergence, so the averages tend to zero
in mean square and the almost sure limit is zero.
\end{proof}

In particular the weakly mixing clock of
Subsection~\ref{sec:tracking} is recurrent.
In general it suffices that the number of distinct
sites visited up to time $N$ be $o(N)$ almost surely.
Indeed that number counts last visits in the finite
interval $[0,N]$, so its expectation is
\[
             \sum_{j=0}^N \Pr(\tau>j)
\]
by stationarity of increments. Divide by $N+1$ and
use bounded convergence to obtain $\Pr(\tau=\infty)=0$.
For the indicated clock the cumulative displacement
in base steps has mean-zero increments by bounded
convergence of the sums of periodic differences.
Equivalently in tower time the integral of $c$ is the
integral of that base increment divided by the mean
roof height. Thus $u_n/n\to0$ by ergodicity, so
$\max_{0\le n\le N}|u_n|=o(N)$ and the criterion
applies. The visit bound in \eqref{eq:visitbound}
gives the zero limit. In particular the two possible
pivot means exhibited in Theorem~\ref{thm:zerogrid}
cannot both occur on a positive measure set of actual
starts with this full integrated array law.

\subsection{Finite visits and empirical laws}
\label{sec:fullclock}

Call a clock transient if almost surely each site
receives only finitely many visits at nonnegative times.

\begin{lemma}\label{lem:clockparts}
The clock splits modulo null sets into two invariant
parts, one recurrent and the other transient.
\end{lemma}

\begin{proof}
Let $E$ be the event of infinitely many positive
returns to zero. The first return on $E$ preserves
its restricted measure by the counting-measure
argument of Lemma~\ref{lem:jointind}, now using
$U$ and the section $E\times\{0\}$.
Indeed after returning the path still has infinitely
many returns. For each integer $t$ and each integer
$a$, almost every point of $E\cap\{u_t=a\}$ returns
there infinitely often under this induced map.
At the corresponding increasing ordinary times $n$
we have $u_n=0$ and $u_{n+t}=a$. Thus almost everywhere
on $E$ every visited site is visited infinitely often
in forward time. This proves invariance of $E$ modulo
null sets under every power of $U$. Outside $E$, an
infinite number of visits to any visited site would
give membership in $E$ after translating to one of the
visits. This proves the other assertion.
\end{proof}

Restrict to a transient clock for the next lemma.
Work on the standard factor generated by all arrays
and the clock, retaining just their joint law.
Retain $\mathcal B$ from Section~\ref{sec:clockind}.
Write $\mathcal P$ for the relative Pinsker factor
over $\mathcal B$ for the whole $\mathbb Z^k$ action.
Thus each finite reading $V$ of $\mathcal P$ has
conditional entropy $o(H^k)$ for its translates in
$Q_H=\{0,\ldots,H-1\}^k$ given $\mathcal B$.

\begin{lemma}\label{lem:transient}
For fixed $j$ any finite tuple $W$ of the signs
$F_j(v,t)$ has the same conditional law given
$\mathcal P$ as given $\mathcal B$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:maskind}, given $\mathcal B$ the
tuple at a translate $h$ uses fixed sign multipliers
and entries of an independent fair array at indices
\[
           (\pi_j h+v,\ u_{s(h)+t}(x)).
\]
Choose an integer $R$ larger than the maximum
spatial diameter of the finite index list in the
supremum norm. For a positive integer $L$ consider
the deterministic subset $J_H\subset Q_H$ on which
$\pi_j h$ has coordinates divisible by $R$ and
$s(h)$ is divisible by $L$. For integer $R$ this
has size asymptotic to $H^k/(R^{k-1}L)$ since the
last residue fixes $h_j$ after the other coordinates
are chosen.

Call a time $s(h)$ good if the site list there has
no common site with any list at $s(h)+n$ for $n\ge L$,
using the same offsets $t$ in both lists. This event
is measurable on the clock. The probability $b_L$
of a bad time is independent of $h$ by stationarity
and tends to zero by transience, since there are only
finitely many offsets. Given $\mathcal B$, the tuples
$W\circ T^h$ at good indices of $J_H$ are independent.
Indeed unequal spatial translates have disjoint windows.
For equal ones the distinct times differ by at least
$L$ and goodness of the earlier one suffices.

Let $V$ be any finite reading of $\mathcal P$ and
$V_H$ its whole list in $Q_H$. Apply the information
inequality in Lemma~\ref{lem:maskind} on each
conditional law, to just the good indices and the
individual translates of $V$ in $V_H$. At every
discarded index the information is at most the
logarithm of the alphabet size $|\mathcal W|$ of $W$.
Integrating and using invariance gives
\[
 |J_H| I(W;V\mid\mathcal B)
   \le H_{\rm Sh}(V_H\mid\mathcal B)
              + |J_H| b_L\log|\mathcal W|.
\]
First send $H$ and then $L$ to infinity. This gives
conditional independence for every such $V$ and proves
the lemma.
\end{proof}

\begin{theorem}\label{thm:fullclock}
Under \eqref{eq:clocklimit} with any of the stated
integer clocks, the empirical laws
\[
                   \frac1N\sum_{n=1}^N\delta_{S^n Z}
\]
converge weakly almost surely. The distribution of
the limiting probability is the ergodic decomposition
of $\kappa$ under the time shift. In particular the
ordinary averages of the sign products converge
almost surely, with limit zero if the fraction of
visits to zero tends to zero almost surely.
\end{theorem}

\begin{proof}
Use the extension in Theorem~\ref{thm:clocklift},
passing to its standard factor of the arrays and
clock. All assertions about $Z$ descend by its law.
Split by Lemma~\ref{lem:clockparts}, normalizing
each part of positive measure. The action preserves
this split because $T^h$ advances the clock by $s(h)$.
The individual independent field laws given the
clock remain unchanged, as do the identities about
the masks. Thus the proofs after the lift apply on
each part. The model law splits with the same weights.

On the recurrent part Theorem~\ref{thm:clockrigid}
and Birkhoff give the result. On the transient part
take a finite list of grid indices $(v,t)$ and the
monomial $G(Z)=\prod_{(v,t)} Z(v,t)$. Write
\[
       b_j=\prod_{(v,t)} F_j(\pi_j v,t),\qquad
       G(S^n Z)=\prod_j b_j\circ T_j^n .
\]
By Paik and Shmalo \cite[Theorem~21]{PS} the averages
are unchanged up to an almost surely vanishing error
on replacing each $b_j$ by its projection to $\mathcal P$.
Here the acting group is $\mathbb Z^k$, the polynomial
words $-ne_j$ are distinct and nonconstant with zero
initial values, and the sole weight is one. The minus
sign uses the inverse in the Koopman convention of
\cite{PS}.

By Lemma~\ref{lem:transient} the projection is
\[
 \mathbf1_{C_j(x)}\prod_{(v,t)} M_j(\pi_j v,t),
\]
where $C_j(x)$ says every pair $(\pi_j v,u_t(x))$
has even multiplicity in the list. This follows
by averaging the fair independent signs of that
one field. At time $n$ all the tests $C_j$ use
the same clock point $U^n x$. If all hold, group the
terms by the common values of $u_{t+n}(x)$. Within
each group use just one time for every vertex by
\eqref{eq:maskrepeat}, which preserves the product
over $j$ at that vertex. Now each mask entry appears
an even number of times, so the joint projected
product is exactly $\prod_j\mathbf1_{C_j(U^n x)}$.

This last expression is the conditional mean of
$G(S^n Z^*)$ given $x$ in the model. Birkhoff on
the clock gives convergence for the actual averages.
To identify the law of their limits, in the model
the corresponding differences from these conditional
means have averages tending to zero in mean square.
Indeed given the clock, the centered tests at two
times have zero correlation if the two finite sets
of sampled sites are disjoint. For times zero and
$n$ the indicator of any overlap tends to zero almost
surely by transience. Bounded convergence and stationarity
then give the mean-square assertion by expansion.
By Birkhoff on the model the averages have almost sure
limits, hence these agree with the clock limits.

Take the countable family of finite monomials. Their
span contains the cylinder indicators. Therefore the
empirical laws converge and the limiting random measure
has the same law as for the stationary model. This is
its ergodic decomposition, also after combining the two
invariant parts. The mean-square correlation argument
of Theorem~\ref{thm:clockrigid} for the stationary model
gives the final zero-limit claim.
\end{proof}

\subsection{Bounded complex observations}
\label{sec:complexclock}

\begin{theorem}\label{thm:complexclock}
The conclusions of Theorem~\ref{thm:fullclock} for
the aligned grid remain valid for bounded complex
measurable $g_1,\ldots,g_k$, with the same sign model
in \eqref{eq:clockmodel}. More precisely, under
\eqref{eq:clocklimit} there is a probability extension
carrying sign observations whose aligned grid agrees
with the original grid almost surely at every integer
space and time index.
\end{theorem}

\begin{proof}
Take bounded versions of the observations. Interpret
the weak limit on arrays over a closed disk containing
all the products and both signs. First, $Z(0,0)$
is almost surely a sign. Otherwise on a positive measure
set its distance from the two signs is at least some
$\epsilon>0$. Refine to a positive measure set $C$
on which each $g_j$ lies in a fixed small cell, so that
any product taking one value from each cell stays at
distance at least $\epsilon/2$ from the signs. Thus
$Z(0,n)$ has at least this distance on
$C\cap\bigcap_j T_j^{-n}C$. By multiple recurrence
\cite[Theorem~A]{FKcorners} the expected distance has
positive lower Ces\`aro mean, contradicting
\eqref{eq:clocklimit}. The same argument applies at
any fixed $(u,t)$ by using the observations
$g_j\circ T_j^{t-s(u)}T^u$ and the corresponding
coordinate in the weak limit. Take a countable
intersection.

For each fixed time and every binary box the products
of the two parities agree, since the $j$-th factor
omits the $j$-th spatial variable. Hence the product
of all its sign entries is one. Let $\mathcal Z$ be
the compact group of all sign grids with these
identities, with coordinatewise multiplication.
There is a continuous homomorphism onto $\mathcal Z$,
\[
   \Psi:\prod_{j=1}^k\{-1,1\}^{\Lambda_j\times\mathbb Z}
        \longrightarrow\mathcal Z,\qquad
   \Psi(H)(u,t)=\prod_j H_j(\pi_j u,t).
\]
Indeed for $z\in\mathcal Z$ let $u_J$ agree with $u$
on $J\subseteq\{1,\ldots,k\}$ and be zero elsewhere.
The box with opposite corners zero and $u$ gives
\[
         z(u,t)=\prod_{J\subsetneq\{1,\ldots,k\}}
                                   z(u_J,t).
\]
This remains true when coordinates coincide by
counting repeated corners with multiplicity.
Assign each factor on the right to the least $j$
outside $J$. The product assigned to $j$ depends
only on $\pi_j u,t$, defining a continuous right
inverse of $\Psi$.

Given $y$, sample $H$ uniformly in the fiber above
$Z(y)$, using the right inverse times Haar probability
on the kernel. Under $T^h$ translate the arguments of
$H_j$ by $(\pi_j h,s(h))$. The map $\Psi$ intertwines
these translations with translation by $(h,s(h))$
on $\mathcal Z$. Thus the uniform fiber probabilities
are equivariant, giving a probability-preserving
extension. Taking the sign observations $H_j(0,0)$
produces the aligned grid $\Psi(H)=Z(y)$. The
hypothesis is unchanged and conclusions about that
grid descend to the original space.
\end{proof}

\paragraph{Why the recurrence hypothesis matters for equality of laws.}
For $k=2$ take independent fair signs $Y_v$ at the
sites of $\mathbb Z^2$, let $T$ be the shift action
and use the same origin sign in both positions.
Then
\[
 Z((a,b),t)=Y_{(t-b,b)}Y_{(a,t-a)} .
\]
In particular $Z(0,0)=1$. On any fixed finite window
translated sufficiently far forward in time the two
lists of indices from the two factors are disjoint,
since the first coordinate of an index from the first
list tends to infinity while those in the second stay
bounded. Within the lists coincidences are exactly
coincidences of $(b,t)$ and of $(a,t)$ respectively.
Thus the shifted laws converge to \eqref{eq:clockmodel}
for $u_t=t$, where the origin product is fair.
The original law differs despite convergence of the
empirical measures.

\subsection{Separate clocks in the individual directions}
\label{sec:separateclocks}

Here we assume less about the grid and use convergence
at one fewer map. Keep the sign inputs and notation
$F_j,B_j=\partial_j F_j,Z$ of Section~\ref{sec:clocklift}.
For each $j$ take a standard probability space
$(X_j,\mu_j)$ with probability automorphism $U_j$ and
integer increments giving partial sums $u^{(j)}_t(x_j)$
as there. Suppose \emph{separately} for each $j$ that
\begin{equation}\label{eq:separateclock}
 \big(B_j(v,t)\big)_{v,t}\ \stackrel{\rm law}{=}\
 \big(D_j(v,u^{(j)}_t(x_j))\big)_{v,t},
\end{equation}
where on the right $x_j$ has law $\mu_j$ and $D_j$ is
an independent array of fair signs on
$\Lambda_j\times\mathbb Z$. This is a hypothesis on
the entire individual field for each $j$, with no
prescribed coupling between fields. The derivative laws
follow from \eqref{eq:clocklimit} in the common-clock
case, by the first step of Theorem~\ref{thm:clocklift}.

\begin{theorem}\label{thm:separateclocks}
Assume \eqref{eq:separateclock} and almost sure convergence
for all bounded products from a common start with $k-1$
commuting probability automorphisms. Then the empirical
measures of $Z$ under the time shift converge weakly
almost surely. In particular the original scalar averages
converge. Their limit is zero if for some $j$ the fraction
of visits of its clock to zero tends to zero almost surely.
For $k\le3$ the shorter convergence hypothesis is known
by Birkhoff and \cite[Theorem~1.1]{GXZ}, including
the earlier formalization credited there.
\end{theorem}

\begin{proof}
\textbf{Lifting separately.}
Read $P_j$ from $B_j$ by equality of the spatial arrays
as in Section~\ref{sec:clocklift}. Draw each $x_j$
from its conditional law given this partition, independently
across $j$ given the original point. Under $T^h$ the
partitions shift simultaneously by $s(h)$, so the joint
law of $x=(x_j)_j$ is invariant under the common time
map $U=\prod_j U_j$. It may be a dependent joining.
For each $j$ apply the unseen-site filling and uniform
fiber lift of Theorem~\ref{thm:clocklift} to its own
partition. With conditionally independent auxiliary
choices we obtain
\[
    F_j(v,t)=M_j(v,t)A_j(v,u^{(j)}_t(x_j)),
                     \qquad \partial_j M_j=1.
\]
The arguments of $A_j$ translate by
$(\pi_j h,u^{(j)}_{s(h)}(x_j))$, and those of $M_j$
by $(\pi_j h,s(h))$. Each $A_j$ separately has the
product fair law. At this point we only used its own
marginal construction to conclude this.

Use the standard factor of these arrays and clocks,
and let $\mathcal B$ be generated by all clocks and
all masks. Lemma~\ref{lem:maskind} applies verbatim.
Indeed the zero-sum subgroup fixes every clock and
acts on each array by spatial shifts. Thus each $A_j$
is independent of the \emph{whole} $\mathcal B$.
Split by Lemma~\ref{lem:clockparts} simultaneously
for the $k$ clocks and normalize each positive part.
These are invariant restrictions in $\mathcal B$.
On one such part write $J$ for the recurrent indices.

The fields $(A_j)_{j\in J}$ are jointly independent of
one another and of $\mathcal B$. Use the induction of
Lemma~\ref{lem:jointind} restricted to these fields.
For $i\in J$ induce $T_i$ at a return of clock $i$.
This fixes $A_i$. After cumulative return time $n$
the other fields $A_j$ have shifted by
$(n\pi_j e_i,u^{(j)}_n(x_j))$. The second shift can
vary but disjointness for the cylinder argument follows
from the spatial shift alone. Both shifts are fixed
when conditioning on $\mathcal B$. This proves the
same induction step.

\paragraph{Finite patterns.}
Write $\mathcal P$ for the relative Pinsker factor
over $\mathcal B$. For $j\notin J$ the proof of
Lemma~\ref{lem:transient} uses only clock $j$ and
independence of $A_j$ from $\mathcal B$, so it still
applies. For $j\in J$ every $F_j(v,t)$ is itself
$\mathcal P$-measurable. Indeed its translates in
$[0,H)^k$ use at most $H^{k-1}$ spatial indices and
sites visited over $[t,t+kH]$. The expected number of
distinct such sites is $o(H)$ by the last-visit formula
following Theorem~\ref{thm:clockrigid} and recurrence.
Given $\mathcal B$ only one bit per spatial index and
visited site is needed, giving conditional entropy
$o(H^k)$.

For a fixed finite list $E$ of grid indices $(v,t)$
use the monomial $\prod_{(v,t)\in E}Z(v,t)$.
As in Theorem~\ref{thm:fullclock}, apply
\cite[Theorem~21]{PS} to the corresponding $k$ slot
products with paths $-ne_j$ and weight one.
After projection the summand at time $n$ is
\[
 \left(\prod_{j\notin J}\mathbf1_{C_j}(U_j^n x_j)\right)
 \left(\prod_{j\in J}\prod_{(v,t)\in E}
          A_j(\pi_j v,u^{(j)}_{n+t}(x_j))\right)
 \prod_{j=1}^k\prod_{(v,t)\in E} M_j(\pi_j v,n+t),
\]
where $C_j$ is the even multiplicity condition on
$(\pi_j v,u^{(j)}_t(x_j))$ for the list $E$.
No common partition of the times is used.

\paragraph{Reading the projected product with one fewer map.}
Keep just $\mathcal B$ and the recurrent arrays with
their product law over $\mathcal B$. Modify the action
on those arrays by dropping the spatial translations.
In other words $T^h$ acts there by site displacement
$u^{(j)}_{s(h)}(x_j)$ alone. This preserves the law
by the joint independence proved above and gives an
action by the cocycle identities. Thus the first two
parentheses in the display together are a single fixed
observation after $n$ iterates of \emph{any} generator.

For each $j$ lift $M_j$ uniformly to a product of
$k-1$ fields
\[
        M_j(\pi_j v,t)=\prod_{\ell\ne j}
                          H_{j,\ell}(\pi_{j,\ell}v,t),
\]
where $\pi_{j,\ell}$ deletes both coordinates.
This is the box factorization in the proof of
Theorem~\ref{thm:complexclock} on the remaining
$k-1$ spatial axes. The unit mixed difference identity
implies the box identity at arbitrary side lengths by
multiplying all intervening unit identities and cancelling
interior repetitions. For $k=2$ the mask is constant
in the one spatial coordinate. Use the uniform fiber
probabilities independently given the masks. They are
equivariant when $H_{j,\ell}$ translates by
$(\pi_{j,\ell}h,s(h))$.

Consequently each mask factor at time $n+t$ can be
read at the $n$-th iterate of either generator $j$
or $\ell$. Choose one different from $1$, and attach
the two parentheses to generator $2$. Grouping gives
a product for the $k-1$ generators other than $1$.
The projected averages converge by hypothesis, and
this is a statement about the joint law of the original
clocks, masks and recurrent fields, which we have
preserved. The projection error tends to zero almost
surely. Intersect over the countably many monomials
to obtain empirical convergence.

For the scalar assertion the projected summand vanishes
if any index is transient. Otherwise condition on
$\mathcal B$. The absolute second moment of the average
is bounded by the proportion of pairs of times with
equal sites for the specified clock $j$, by independence.
After integration this tends to zero by stationarity
of the increments and the assumption on visits to zero.
Thus the almost sure scalar limit vanishes.
\end{proof}

\section{Independent spatial copies of stationary processes and block factors}
\label{sec:spatialcopies}

Write $P(r)$ for almost sure convergence of
\[
        \frac1N\sum_{n=1}^N\prod_{j=1}^r g_j(T_j^n y)
\]
on any probability space for each fixed tuple of bounded
measurable complex functions and commuting invertible
probability-preserving maps with measurable inverses.
Birkhoff gives $P(1)$. For $P(2)$ see Guo, Xiao and Zhang \cite[Theorem~1.1]{GXZ} and the earlier formalization \cite{VDRST}. We seek conditions ruling out a first failure
at $k\ge3$. The general problem remains open.

Let $k\ge2$. Let $T_1,\ldots,T_k$ be commuting probability
automorphisms with measurable inverses on $(Y,\lambda)$,
and let $g_1,\ldots,g_k$ be measurable signs (i.e., $\{-1,1\}$-valued measurable functions).
For $u\in\mathbb Z^k$ write $T^u=\prod_j T_j^{u_j}$,
$s(u)=\sum_j u_j$ and let $\pi_j$ omit coordinate $j$,
with range $\Lambda_j=\mathbb Z^{\{1,\ldots,k\}\setminus\{j\}}$.
For $v\in\Lambda_j$ and $t\in\mathbb Z$ put
\[
        F_j(v,t)=g_j(T^w y),\qquad \pi_j w=v,\quad s(w)=t.
\]
The two conditions determine $w$ uniquely. Let $Z$ be
the full aligned grid
\[
        Z(u,t)=\prod_{j=1}^k F_j(\pi_j u,t)
               =\prod_{j=1}^k g_j(T_j^{t-s(u)}T^u y).
\]
Under $T^h$ the arguments of $F_j$ advance by
$(\pi_j h,s(h))$ and those of $Z$ by $(h,s(h))$.
Write $S$ for the shift of the time argument alone.
We seek weak convergence of $N^{-1}\sum_{n=1}^N\delta_{S^n Z}$
on the product of the discrete sign spaces. Testing the
coordinate $(0,0)$ recovers the ordinary product averages.
The subgroup $\ker s$ acts without changing time and
maps bijectively onto each $\Lambda_j$ under $\pi_j$.

On sign arrays on $\Lambda_j$ write
\[
       (\partial_j f)(v)
        =\prod_{\epsilon\in\{0,1\}^{\{1,\ldots,k\}\setminus\{j\}}}
                    f(v+\epsilon).
\]
With a second argument this operation acts on the
first argument alone.
We call $B_j=\partial_j F_j$ the mixed spatial difference.
It can also be read from $Z$ by multiplying its letters
on a unit face normal to $e_j$, since all other inputs
cancel in pairs. In Subsection~\ref{sec:separateclocks} the model
for each such difference uses a common random time change
across its spatial sites. Here each site can have a separate
time process. The main step identifies what remains of each
array after the relative Pinsker replacement of Paik and
Shmalo \cite[Theorem~21]{PS}. A finite reading below means
a finite-valued measurable function, and factors are completed
modulo null sets. A cylinder reading depends on finitely many
entries of the indicated arrays.

\subsection{Independent rows of zero time entropy}
\label{sec:zerorows}

Use the spatial and time coordinates of Subsection~\ref{sec:clocklift},
with $k\ge2$ and sign inputs. For each $j$ suppose that
$B_j=\partial_j F_j$ has the law of $\partial_j A_j$,
where the rows $A_j(v,\cdot)$ for $v\in\Lambda_j$ are
independent copies of a stationary sign process $\nu_j$.
There is no assumption on the coupling across $j$.
Record all original spatial names, so we can work on
a standard space. Lift each $B_j$ by sampling from
the conditional law of the row process array given
its spatial derivative. Use independent choices
conditional on the original data. The derivative map
commutes with translations of space and time and the
array law is translation invariant. Uniqueness of
conditional probabilities gives equivariance on a
conull set for all countably many translations.
This gives a probability extension on which
\[
       F_j(v,t)=A_j(v,t)M_j(v,t),\qquad \partial_j M_j=1.
\]
Both fields translate by $(\pi_j h,s(h))$ under $T^h$.
Write $\mathcal B$ for the factor generated by all masks.
Each entire $A_j$ is independent of $\mathcal B$.
Indeed use the proof of Lemma~\ref{lem:maskind} under
$\ker s$. Spaced translates of any cylinder reading of
$A_j$ use disjoint spatial rows, so that independence
in time within each row is unnecessary. The mask
boundary entropy estimate is unchanged.

\begin{lemma}\label{lem:rowzero}
If all but at most one $\nu_j$ have entropy rate zero,
the arrays are jointly independent of each other and
of $\mathcal B$.
\end{lemma}

\begin{proof}
Induct on subcollections, starting from the individual
statement just proved. In a subcollection of size at
least two choose $i$ of zero entropy rate.
Under $T_i$ the entire array $A_i$ moves by time
translation alone. Any reading $V$ on finitely many
entries therefore satisfies
\[
                H((V\circ T_i^n)_{1\le n\le N})=o(N)
\]
by subadditivity over the finitely many rows involved.
In the complementary part of the subcollection take a
cylinder reading $W$. Its translates by $T_i^{Ln}$ use
disjoint spatial rows for a sufficiently large fixed
$L$, since $\pi_j e_i\ne0$ for every $j\ne i$. By
induction those translates are independent, jointly
independent of $\mathcal B$.

Conditional on $\mathcal B$ apply the information
bound of Lemma~\ref{lem:maskind} to these independent
readings. Invariance of $\mathcal B$ gives
\[
   N I(W;V\mid\mathcal B)
      \le H((V\circ T_i^{Ln})_{1\le n\le N}\mid\mathcal B)
      \le H((V\circ T_i^n)_{1\le n\le LN})=o(N).
\]
Thus $V$ and $W$ are conditionally independent.
Each is independent of $\mathcal B$, so passing to
the factors generated by these cylinders gives the induction step.
\end{proof}

\begin{theorem}\label{thm:zeroarity}
Assume the hypotheses of Lemma~\ref{lem:rowzero}.
On an extension of the joint array and mask law there
are $k-1$ commuting probability automorphisms such
that every finite monomial in the time-shifted $Z$
is represented by a product of observations of these
maps, simultaneously for all time indices. In particular
under $P(k-1)$ the empirical laws of $Z$ converge
almost surely.
\end{theorem}

\begin{proof}
Keep the action on the masks. On the independent
arrays replace translation by $(\pi_j h,s(h))$ by
translation by $(0,s(h))$. The new action preserves
the joint law by Lemma~\ref{lem:rowzero}.
Lift each mask as in the proof of Theorem~\ref{thm:complexclock} and Subsection~\ref{sec:separateclocks} to a
product of fields omitting two coordinates. Indeed
the mixed difference identity telescopes over every
box. Taking a box from zero to the argument expresses
the mask as a product of proper faces, and uniform
probabilities on the fibers of this compact group
homomorphism give an equivariant lift. For $k=2$
the masks are spatially constant.

In a product of letters $Z(v,n+t)$, each factor
$A_j(\pi_j v,n+t)$ is now read using the $n$-th
power of generator two. Each factor from a lifted
mask is read using either of its two missing generators.
Choose one different from the first. Multiplying
together observations assigned to each generator
gives the claimed representation. The word as a
function of the initial arrays has not changed.
Apply $P(k-1)$ to the countable family of monomials
and use density of their span.
\end{proof}

\subsection{Rows of arbitrary time entropy}
\label{sec:rowpinsker}

Keep the individual row hypotheses and the lift of
Section~\ref{sec:zerorows}, with no restriction on the
entropy rates. Write $\mathcal P$ for the relative
Pinsker factor of the full $\mathbb Z^k$ action over
$\mathcal B$. For each $j$ let $\mathcal K_j$ be the
Pinsker factor of the time shift on one row of law
$\nu_j$. Write $\mathcal R_j$ for the join of the
copies of $\mathcal K_j$ on all the rows of $A_j$.

\begin{lemma}\label{lem:rowpinsker}
For every bounded measurable test $f$ of the entire
array $A_j$,
\[
             \mathbb E(f\mid\mathcal P)
                    =\mathbb E(f\mid\mathcal R_j).
\]
\end{lemma}

\begin{proof}
Fix $j$ and write $A=A_j$, $\Lambda=\Lambda_j$.
Use the group coordinates $(v,t)=(\pi_j h,s(h))$
and write $V_{v,t}$ for the translate of any reading
$V$ by the corresponding $T^h$. Take cubes $Q_H$
of side $H$ in these coordinates. We use Shannon
entropy $H_{\rm Sh}$ in bits.

First $\mathcal R_j\subseteq\mathcal P$. For a finite
reading of the Pinsker factor on one row, the list of
its translates on $Q_H$ has entropy at most $H^{k-1}$
times the entropy of its length-$H$ time name, hence
$o(H^k)$. Conditional entropy over $\mathcal B$ can
only be smaller. These readings generate $\mathcal R_j$.

\paragraph{Information at one site.}
Order the sites first by time, then lexicographically
in $\Lambda$. Write $A_-$ for the strict past at
$(0,0)$, and let $h_0$ be the entropy rate of one row.
Independence of rows and the ordinary chain rule give
\[
 \lim_{H\to\infty}|Q_H|^{-1}H_{\rm Sh}(A|_{Q_H})
       =h_0=H_{\rm Sh}(A(0,0)\mid A_-).
\]
Indeed the whole past of the row at zero is included,
and the other rows give no additional information.
For any finite reading $V$ of $\mathcal P$ write
$V_Q=(V_{v,t})_{(v,t)\in Q_H}$. Since $A$ is
independent of $\mathcal B$,
\[
 \begin{split}
 H_{\rm Sh}(A|_{Q_H}\mid V_Q)
   &\ge H_{\rm Sh}(A|_{Q_H}\mid\mathcal B,V_Q)\\
   &\ge H_{\rm Sh}(A|_{Q_H})-
                          H_{\rm Sh}(V_Q\mid\mathcal B)
    = H_{\rm Sh}(A|_{Q_H})-o(H^k).
 \end{split}
\]
On the other hand, fix a finite set $E$ of strict past
offsets. Expand the left side in the given order.
At every site whose translated $E$ lies in $Q_H$,
retain in the conditioning just that past and the
single translate of $V$. By stationarity the upper
bound per such site is
$H_{\rm Sh}(A(0,0)\mid A|_E,V)$.
The boundary costs $o(H^k)$ bits. Divide by $H^k$,
let $H$ grow and exhaust the strict past.
Taking the infimum over $V$ gives
\[
       H_{\rm Sh}(A(0,0)\mid A_-,\mathcal P)=h_0.
\]
Thus the conditional law given the strict past and
$\mathcal P$ equals that given the past of this row
alone, by the equality case of conditional entropy.
The same assertion holds at every site.

\paragraph{A whole time layer.}
Let $\mathcal H_t$ be generated by all entries at times
at most $t$. Given $\mathcal H_{t-1}\vee\mathcal P$,
the conditional law of the layer at $t$ equals that
given $\mathcal H_{t-1}$ alone. Indeed take any finite
list of rows in lexicographic order and test a product
of one function per entry. Condition at the last entry
on its strict past joined with $\mathcal P$. This
replaces that factor by a function of its own earlier
times. Proceed backwards through the finite list.
The resulting product of predictions is precisely the
conditional expectation given $\mathcal H_{t-1}$,
by independence of rows. This proves the assertion
on cylinders and hence on the whole layer.

It follows that for any bounded $\mathcal H_t$-measurable
test $g$,
$\mathbb E(g\mid\mathcal H_{t-1}\vee\mathcal P)
=\mathbb E(g\mid\mathcal H_{t-1})$.
Iterating and testing against $\mathcal P$ gives
\[
 \mathbb E(g\mid\mathcal P)=
       \mathbb E\big(\mathbb E(g\mid\mathcal H_a)\mid
                         \mathcal P\big)\qquad(a<t).
\]
In particular this holds for every cylinder and all
sufficiently negative $a$.

\paragraph{Remote time pasts.}
For one row $w$ let
$\mathcal T=\bigcap_a\sigma(w_n:n\le a)$, with
completions. This factor has zero time entropy.
Indeed for a finite reading $W$ of $\mathcal T$ the
whole list $W_1,\ldots,W_N$ is measurable in the
past through zero. Thus
\[
 H_{\rm Sh}(w_1,\ldots,w_N\mid W_1,\ldots,W_N)
        \ge Nh_0 .
\]
Also $H_{\rm Sh}(W_1,\ldots,W_N\mid w_1,\ldots,w_N)
=o(N)$ by approximating $W$ on a fixed finite window,
using conditional subadditivity and then enlarging the
window. The chain rule gives
$H_{\rm Sh}(W_1,\ldots,W_N)=o(N)$, proving the claim.

For a cylinder product $g$ over finitely many rows,
$\mathbb E(g\mid\mathcal H_a)$ is the product of the
rowwise predictions. As $a\to-\infty$ they converge
in $L^2$ to their respective projections onto the row
tails by reverse martingale convergence. The product
therefore has an $\mathcal R_j$-measurable limit since
$\mathcal T\subseteq\mathcal K_j$. The preceding
identity and $\mathcal R_j\subseteq\mathcal P$ show
that $\mathbb E(g\mid\mathcal P)$ is itself
$\mathcal R_j$-measurable. Projection onto
$\mathcal R_j$ gives the stated equality. Linear
combinations and density finish the proof.
\end{proof}

\begin{theorem}\label{thm:rowarity}
Under the individual derivative hypotheses of
Section~\ref{sec:zerorows}, assume $P(k-1)$.
Then the empirical laws of the entire aligned grid
$Z$ converge weakly almost surely. In particular the
ordinary product averages converge almost surely.
If some row coordinate has conditional mean zero
given its time Pinsker factor, the scalar limit is
zero. The result is unconditional for $k\le3$.
\end{theorem}

\begin{proof}
The factors $\mathcal R_1,\ldots,\mathcal R_k$ are
jointly independent of one another and of $\mathcal B$.
Indeed apply the proof of Lemma~\ref{lem:rowzero}
to these factors. Use finite lists of finite Pinsker
readings on individual rows. They have zero time
entropy, and disjoint spatial row sets give independence
even for readings using infinitely many time positions.
Such lists generate the factors.

For a finite list $E$ of grid indices $(v,t)$ let
\[
        a_j=\prod_{(v,t)\in E} A_j(\pi_j v,t),\qquad
        m_j=\prod_{(v,t)\in E} M_j(\pi_j v,t).
\]
Apply \cite[Theorem~21]{PS} on the lifted standard
system to $a_jm_j$ with the coordinate paths $-ne_j$
in the inverse Koopman convention and constant weight
one. The averages of the monomial in $S^n Z$ differ
by a term tending almost surely to zero from the
averages using the inputs
\[
             m_j\,\mathbb E(a_j\mid\mathcal R_j)
\]
by Lemma~\ref{lem:rowpinsker}. As in
Theorem~\ref{thm:zeroarity}, keep the mask action
and let each generator act on all the row factors
by time translation alone. This preserves their
joint law by independence. It also preserves the
sequence of projected products, since $T_j$ already
acts by time translation alone on $\mathcal R_j$.
One may realize each row factor by the time names
of countably many generating readings. Lift the masks
as in that theorem and group the factors under the
$k-1$ generators other than the first, attaching all
the projected row observations to generator two.
This gives convergence by $P(k-1)$. Intersecting over
the countably many monomials proves the result.
For the scalar average a zero conditional mean in any
one row makes the corresponding projected input zero.
\end{proof}

\subsection{Cancellation from one observation}
\label{sec:singlearray}

\begin{theorem}\label{thm:singlearray}
At any arity $k\ge2$ assume the derivative hypothesis
of Section~\ref{sec:zerorows} only for one sign
observation $g_j$. Suppose the coordinate at zero of
$\nu_j$ has conditional mean zero on its time Pinsker
factor. The averages
\[
       \frac1N\sum_{n=1}^N w_n\prod_{i=1}^k g_i(T_i^n y)
\]
tend to zero almost surely, for arbitrary bounded complex
observations in every other position. This holds
uniformly at each $N$ over any prescribed nonempty finite
list of length-$N$ weights in the closed unit polydisc
whose logarithmic cardinality is $o(N)$. No shorter
pointwise theorem is assumed.
\end{theorem}

\begin{proof}
Pass to the standard spatial name system including all
the other observations. Lift just $A_j$, and generate
$\mathcal B$ by $M_j$ alone. The boundary count giving
independence of $A_j$ from $\mathcal B$ uses no other
input. The proof of Lemma~\ref{lem:rowpinsker} likewise
uses only this independence, the individual array law
and the entropy condition on an arbitrary finite
relative Pinsker reading. Hence it applies on this
whole extension. In particular
\[
      \mathbb E(g_j\mid\mathcal P)=M_j(0,0)
                          \mathbb E(A_j(0,0)\mid\mathcal R_j)=0
\]
by independence of rows and the hypothesis.
Apply \cite[Theorem~21]{PS} with the prescribed lists.
The projected product is identically zero. The
assertion involves only the original observations
and therefore descends.
\end{proof}

\paragraph{An example with overlapping windows.}
On each spatial row independently take a two-sided
sequence of independent fair signs $(e_t)$ and read
\[
             w_t=\operatorname{sgn}(e_t+e_{t+1}+e_{t+2}).
\]
The law is stationary. The coordinate is centered
and has zero conditional expectation on the time
Pinsker factor. To check this directly, let $V$ be
any finite reading of that factor. The variables
$w_{3n}$ are independent. Thus $N I(w_0;V)$ is at
most the entropy of the list of translates of $V$
at times $3,6,\ldots,3N$, which is $o(N)$ by the
zero entropy property. Use the information inequality
of Lemma~\ref{lem:rowzero} with trivial base.
The array can itself be used as $F_j$, with the action
translating indices by $(\pi_j h,s(h))$ and $g_j$
reading the origin. One can also multiply it by any
mask with trivial mixed difference on a simultaneous
extension.

This derivative law cannot come from the individual
clock condition of Subsection~\ref{sec:separateclocks}. At any
spatial site, adjacent letters of the underlying row
have correlation $1/2$. Indeed conditional on the two
shared signs they are independent, and their conditional
means are their common shared sign if these signs agree
and zero otherwise. Thus in the mixed difference field
the adjacent correlation is $2^{-2^{k-1}}$ by independence
of the rows. Yet the two whole spatial layers disagree
almost surely, since disjoint unit boxes give independent
comparisons with positive probability of disagreement.
In the clock model the adjacent correlation equals the
probability of a repeated site, which would force
equality of the whole layers with at least that
probability.

\subsection{Spatial blocks and measurable factors}
\label{sec:rowblocks}

For each $j$ let $X_j$ be a stationary array on
$\Lambda_j\times\mathbb Z$ over a finite alphabet.
Allow any measurable sign reading of this array,
translating the reading in space and time to form
$A_j$. In particular the reading may use infinitely
many sites. Suppose separately that $B_j$ has the law
of $\partial_j A_j$. As before this prescribes only
individual laws.

For each finite nonempty $E\subset\Lambda_j$ assume
that for all sufficiently large $H$ there is a set
$L_H\subset\{0,\ldots,H-1\}^{k-1}$ with
$|L_H|\ge c_{j,E} H^{k-1}$, $c_{j,E}>0$, such that
\begin{equation}\label{eq:blockcopies}
       \big(X_j|_{(v+E)\times\mathbb Z}\big)_{v\in L_H}
                      \quad\text{are mutually independent}.
\end{equation}
This holds for independent spatial rows with any
stationary time law. It also holds under finite-range
dependence in space for the entire rows. Namely, if
the fields over any two spatial sets separated by
more than $R_j$ in supremum distance are independent,
use a sublattice with spacing larger than
$R_j+\operatorname{diam}_\infty E$. Each block is
then independent of all the other blocks together.
Neither the alphabet, the range nor the reading
needs to be common to different slots.

\begin{theorem}\label{thm:rowblocks}
Under these hypotheses and $P(k-1)$ the empirical
laws of $Z$ converge weakly almost surely. In particular
one may mix arbitrary measurable factors of independent
rows with arrays having finite-range dependence in space.
\end{theorem}

\begin{proof}
Lift the underlying $X_j$ by its conditional law given
$\partial_j A_j$ as in Section~\ref{sec:zerorows}.
This uses equivariance of the reading and uniqueness of
conditional probabilities. Each $X_j$ is independent
of the whole mask factor $\mathcal B$. Indeed a cylinder
reading on a spatial window $E$ has at least
$c_{j,E}H^{k-1}$ independent translates in the
zero-sum subgroup by \eqref{eq:blockcopies}.
The information argument for the individual arrays
in Section~\ref{sec:zerorows} applies without change.
Use the relative Pinsker factor $\mathcal P$ over
$\mathcal B$ on the joint system of underlying arrays
and masks.

\paragraph{The factor generated by block readings.}
For fixed $j,E$ put $W_t=(X_j(v,t))_{v\in E}$.
This is a stationary process on the finite product
alphabet. Let $\mathcal K_{j,E}$ be its time Pinsker
factor pulled back to the underlying array. Put
\[
                  \mathcal R_j^*=\bigvee_E\mathcal K_{j,E}.
\]
The factors increase under inclusion of windows
since pulling back a finite reading preserves its
time entropy. For a finite reading $R$ of the join
and any $\epsilon>0$, increasing finite windows give
a finite reading $R'$ of one $\mathcal K_{j,E}$ with
$H_{\rm Sh}(R\mid R')<\epsilon$ by martingale convergence.
Conditional subadditivity bounds the time entropy rate
of $R$ by that of $R'$ plus $\epsilon$. Thus the join
has zero time entropy. Spatial translations
permute the block factors, so $\mathcal R_j^*$ is
invariant under the full action. It is contained
in $\mathcal P$ since the name on a side-$H$ cube
in $(\pi_j h,s(h))$ coordinates of any one finite
reading has entropy at most $H^{k-1}$ times that of
its length-$H$ time name.

For every bounded $f$ of $X_j$ we claim
\begin{equation}\label{eq:blockprojection}
       \mathbb E(f\mid\mathcal P)
              =\mathbb E(f\mid\mathcal R_j^*).
\end{equation}
Fix a finite reading $V$ of $\mathcal P$, and use
the space-time coordinates just specified. Write
$Q=\{0,\ldots,H-1\}^k$, $V_Q$ for its name on $Q$
and $V_{v,t}$ for a single translate.
Let $W^v$ be the length-$H$ block process name on
$v+E$ at times $0,\ldots,H-1$ and $V^v$ the
corresponding list of $V_{v,t}$ at that spatial offset.
Then, writing $\mathbf W=(W^v)_{v\in L_H}$, we have
\[
 \begin{split}
 |L_H|I(W^0;V^0)
   &\le\sum_{v\in L_H}I(W^v;V_Q)
       \le I(\mathbf W;V_Q)\\
   &\le I(\mathbf W;V_Q\mid\mathcal B)
       \le H_{\rm Sh}(V_Q\mid\mathcal B)=o(H^k).
 \end{split}
\]
The first inequality uses stationarity and $V^v$
being included in $V_Q$. The next two use independence
of the $W^v$ and independence of $\mathbf W$ from
$\mathcal B$, respectively. Hence $I(W^0;V^0)=o(H)$.

Let $h_E$ be the time entropy rate of $W$. Expand
$H_{\rm Sh}(W^0\mid V^0)$ in temporal order. At
every time beyond a fixed initial length $l$, retain
only the preceding $l$ symbols and the current $V$.
After division by $H$ and passage to the limit this
gives
\[
   h_E\le H_{\rm Sh}(W_0\mid W_{-l},\ldots,W_{-1},V).
\]
Send $l$ to infinity and take the infimum over $V$.
Thus adjoining $\mathcal P$ does not change the
conditional law of $W_0$ given its past. The time
iteration and remote past argument of
Lemma~\ref{lem:rowpinsker}, now with one finite
alphabet symbol $W_t$ at each time, shows that the
projection of every bounded test of this block
process onto $\mathcal P$ lies in $\mathcal K_{j,E}$.
Every cylinder of $X_j$ is such a test for some $E$.
By density and $\mathcal R_j^*\subseteq\mathcal P$
this proves \eqref{eq:blockprojection}.

\paragraph{Common translates for the independence induction.}
Apply the proof of Lemma~\ref{lem:rowzero} to the
$\mathcal R_j^*$. At the step separating index $i$
take one finite reading in a block factor per other
index $j$. We verify the required simultaneous
independence along a positive proportion of the times
$0,\ldots,H-1$ under $T_i$. For each $j\ne i$ in
this step, slice its set $L_H$ parallel to
$\pi_j e_i$. Some slice has at least $c_{j,E}H$
members. Translating it to the line through zero
gives a set $J_j\subset[0,H)$ of integer times with
independent translated blocks of whole rows.
The same holds for any translate of $J_j$.
The time shifts in $T_i^n$ leave the readings
measurable in the corresponding whole rows.

There exist translates of all these sets whose
intersection with $[0,H)$ has at least $cH$ elements
for a fixed $c>0$. Indeed shift each independently
and uniformly by an integer in $[-H,H]$. Each given
time in $[0,H)$ belongs to every shifted set with
probability at least the product of $|J_j|/(2H+1)$.
Use the resulting common set of times in the conditional
information inequality of Lemma~\ref{lem:rowzero}.
By induction the other factors are jointly independent
and independent of $\mathcal B$, and the cost on
the $i$-th side is bounded by its time name entropy
$o(H)$. This proves joint independence of all the
$\mathcal R_j^*$ and $\mathcal B$, by exhausting
the block readings.

Finally the projected inputs of
Theorem~\ref{thm:rowarity} have the same form with
$\mathcal R_j^*$ replacing $\mathcal R_j$, by
\eqref{eq:blockprojection} applied to the measurable
readings. The change of action on these independent
factors and the mask factorization therefore give
the same conclusion.
\end{proof}

\section{Spectral overlap on relative squares at a first failure}
\label{sec:squareoverlap}

Write $P(m)$ for almost sure convergence of the averages of
$\prod_{j=1}^m f_j(T_j^n x)$ over $1\le n\le N$, for every fixed
tuple of bounded measurable complex functions and commuting
probability automorphisms with measurable inverses on arbitrary
probability spaces.

At the first possible failure we have $P(k-1)$. For triples this hypothesis is available by \cite[Theorem~1.1]{GXZ} and \cite{VDRST}. A choice of
length at each point gives a stationary law with a special
conditional product structure by \cite[Lemma~33]{PS}.
The cover comparison below uses independent copies
conditional on one endpoint. Our spectral estimate uses
two copies conditional on the other endpoints, and relates
all the squares by interpolation. The final subsection of this section distinguishes what can be excluded by the stationary marginal conditions alone. The common-start problem
remains open.

\subsection{Approximating orbit words on the directional fibers}
\label{sec:covertransfer}

Let $k\ge3$ and assume $P(k-1)$. On a standard probability
space $(X,\mu)$ with commuting probability automorphisms
$T_1,\ldots,T_k$, write $\mathcal W_i$ for the maximal
$T_i$-distal extension of the box factor for
$(T_jT_i^{-1})_{j\ne i},T_i$ inside this system.
Write $w_i$ for its coordinate and $q_i$ for conditional
expectation onto it. A selected law $\lambda$ on $X^k$ is
a limit against bounded product tests of the empirical
laws of $(T_1^n x,\ldots,T_k^n x)$, integrated in $x$
after averaging over $1\le n\le N_l(x)$ for measurable
$N_l(x)\ge l$. We use \cite[Theorem~28 and Lemma~33]{PS}.
Every sequence of lengths has such a subsequence.
The law is invariant under $R=T_1\times\cdots\times T_k$
and has marginals $\mu$. Given $w=(w_i(x_i))_i$, any
proper subcollection of slots has the product of its
individual fiber laws.

For a finitely supported probability $p$ on $\mathbb Z$
put $F=\operatorname{supp}p$ and
\[
        v_{i,p}(f,x)=(f(T_i^t x))_{t\in F},\qquad
        \|v\|_p^2=\sum_{t\in F}p(t)|v_t|^2 .
\]
For real $|f|\le1$ let $C_i(f,p,\epsilon)$ be the logarithm
of the least number $K$ of measurable centers
$c_a(w_i)\in[-1,1]^F$ for which
\[
       \int\min_{a\le K}
          \|v_{i,p}(f,x)-c_a(w_i(x))\|_p^2\,d\mu(x)<\epsilon^2 .
\]
The minimum number is finite by a deterministic mesh.
Only the selected index costs information. All centers
are specified from the indicated base.

\begin{lemma}\label{lem:covertransfer}
Fix different $i,j$ and real $|g_l|\le1$ at all other slots.
For a selected law put
\[
 U f(x_j)=\mathbb E_\lambda
       \left(f(x_i)\prod_{l\notin\{i,j\}}g_l(x_l)\,\middle|\,x_j\right).
\]
For every real $|f|\le1$, every $p$, every $\epsilon>0$ and every integer $m\ge1$,
\[
 C_j\big(U f,p,\sqrt{\epsilon^2+1/m}\big)
                                  \le m C_i(f,p,\epsilon).
\]
\end{lemma}

\begin{proof}
Take $K$ centers as above and at $x_i$ choose the closest
one, breaking ties by index. Let $V$ be $v_{i,p}(f,x_i)$
multiplied coordinatewise by
$G_t=\prod_{l\notin\{i,j\}}g_l(T_l^t x_l)$.
Write $\widehat V$ for the same vector with the chosen
center in place of the $f$ word.
The mean squared error is less than $\epsilon^2$.
By invariance, $\mathbb E_\lambda(V\mid x_j)=v_{j,p}(Uf,x_j)$.

Draw $m$ independent copies of all remaining coordinates
given $x_j$. The sample mean of the $\widehat V$ vectors
has expected squared distance from $v_{j,p}(Uf,x_j)$ less
than $\epsilon^2+1/m$. Indeed its conditional bias is
$\mathbb E_\lambda(\widehat V-V\mid x_j)$ and its
conditional variance in this norm is at most $1/m$.
Given the side data
\[
                   \left(w,(x_l)_{l\notin\{i,j\}}\right)
\]
of all copies, this sample mean is one of at most $K^m$
specified vectors. Each uses one center per copy multiplied
by the corresponding $G$ and averaged across copies.
Crucially, by the proper marginal omitting $i$, the law
of these side data given $x_j$ depends only on $w_j$.
This follows first for one copy by conditioning in the
opposite order, then for the independent draws.

Consequently, conditionally on $w_j$, the random list is
independent of the target word. Realize the list from
$w_j$ and one independent uniform variable using a measurable
probability kernel on a standard space. The expected
squared distance to the nearest entry is less than
$\epsilon^2+1/m$. Fix a value of the uniform variable
with error below this bound by integration. The resulting
centers depend only on $w_j$, as required.
\end{proof}

\paragraph{Comparing factors.}
For each slot choose an invariant intermediate factor
$\mathcal W_i\subseteq\mathcal V_i\subseteq X$.
We allow all of $X$ or the relative time Pinsker over
$\mathcal W_i$. Let $\mathfrak S$ be any nonempty family
of selected laws. For each $j$ let $\mathcal E_j$ be the
factor generated by $\mathcal W_j$ and the readings
\[
    q_{\mathcal V_j}\,
    \mathbb E_\lambda\left(\prod_{l\ne j}g_l(x_l)\,\middle|\,x_j\right),
   \qquad \lambda\in\mathfrak S,\qquad
               g_l\in L^\infty(\mathcal V_l),
\]
where $q_{\mathcal V_j}$ is conditional expectation in
the $j$th marginal. Here invariant means under the
individual $T_j$ in each slot. These generated factors
are invariant by $R$-invariance of the laws. In the
next theorem use the same $C_i$ as above, with centers
on $\mathcal W_i$.

\begin{theorem}\label{thm:coverfactors}
For every real $|f|\le1$ on $\mathcal E_j$, every $\eta>0$
and every other $i$, there are finitely many real $|b_s|\le1$
on $\mathcal E_i$, a $\delta>0$ and a finite $M$ with
\begin{equation}\label{eq:coverfactors}
         C_j(f,p,\eta)\le M\sum_s C_i(b_s,p,\delta)
                       \qquad\text{for every }p .
\end{equation}
If the $\mathcal V_i$ are invariant under all the original
maps and $\mathfrak S$ consists of all selected laws, the
$\mathcal E_i$ are invariant under all the maps as well.

If some tuple on these $\mathcal V_i$ has divergent averages
on a set of positive measure, taking all selected laws yields
$\mathcal E_i\ne\mathcal W_i$ in every slot. The divergence
can be witnessed by a tuple on the $\mathcal E_i$.
\end{theorem}

\begin{proof}
First replace the $i$th input in a generator of $\mathcal E_j$
by its projection onto $\mathcal E_i$. Testing against bounded
$\mathcal V_j$ functions proves equality, since the functional
at $i$ is represented by one of the defining generators there.
Use real tests bounded by one, which suffice by rescaling and
expansion. Lemma~\ref{lem:covertransfer} still applies to this
generator after the outer projection to $\mathcal V_j$.
Indeed work on the joint law of the $\mathcal V_l$ coordinates
instead, where all proper marginal formulas still hold.
The word and all possible centers have the same joint law
as on the full individual system.

For a finite product of generators, multiply centers
coordinatewise over the list of all choices. The logarithms
of the list sizes add and the root mean squared errors add
as upper bounds by telescoping and Minkowski. The same
argument with coefficients works for linear combinations,
clipping the resulting centers to $[-1,1]$ when approximating
a clipped combination. Base functions cost zero.
Such clipped combinations approximate $f$ in $L^2$, hence
its words to the same root mean squared accuracy uniformly
in $p$, by invariance. Approximate first within $\eta/3$,
then choose large $m$ and small $\delta$ in the lemma
for the finite expression to make its remaining error
less than $\eta/3$. This proves \eqref{eq:coverfactors}.

The simultaneous translation of a selected law by an original
map is another selected law by a change of starting point in
the lengths. Applying this also to inverses proves the
full invariance assertion.

Finally a divergent tuple gives two selected laws with
different product integrals by choosing lengths approaching
the upper and lower limits in one real component and using
bounded convergence. Replacing inputs successively by their
projections onto the $\mathcal E_i$ preserves both integrals,
by the same generator identity. If any $\mathcal E_i$ were
its base these integrals would agree by
\cite[Theorem~28]{PS}. This also shows that the projected
tuple still diverges on a set of positive measure.
\end{proof}

In particular a necessary condition for failure is a family
of nontrivial extensions above the $\mathcal W_i$ with
matching growth of these covering numbers in both directions
for all finite weighted time sets, in the sense of
\eqref{eq:coverfactors}. This comparison concerns nonlinear
approximation by lists. The word transfer in
\cite[Lemma~15.4]{GoelCommon} concerns conditional linear operators
and their spectral bounds.

\subsection{A spectral measure common to all the relative squares}
\label{sec:squarepath}

Use the selected laws and directional factors of
Section~\ref{sec:covertransfer}. In each slot take a complex
input $f_i$ with $|f_i|\le1$ and $q_i f_i=0$.
Write $\mu_{i,w_i}$ for the fiber laws over $\mathcal W_i$.
On the relative square with law
$\int\mu_{i,w_i}^{\otimes2}\,d\mu(x)$, $w_i=w_i(x)$, use
the diagonal map $T_i\times T_i$. Denote its Koopman
operator by $U_i$ and the spectral measure of a vector $K$
by $\sigma_K$, using $\widehat\sigma_K(n)=\langle U_i^nK,K\rangle$.
Inner products are linear in the first variable. Use
\[
       F_u(x,x')=u(x)\overline{u(x')},\qquad
       \sigma_i=\sigma_{F_{f_i}} .
\]
Thus
\[
       \widehat\sigma_i(n)=
          \|\mathbb E((f_i\circ T_i^n)\overline{f_i}
                                \mid\mathcal W_i)\|_2^2 .
\]
Multiplying $f_i$ by any unimodular function of $w_i$ does
not affect this measure.

In $L^2(\mu_{i,w_i})$ take the closed linear span $H_i(w_i)$
of $f_i\circ T_i^t$, $t\in\mathbb Z$. Let $\mathcal H_i$
consist of square integrable kernels lying fiberwise in
$H_i(w_i)\otimes\overline{H_i(w_i)}$. These are Hilbert--Schmidt
operators on $H_i(w_i)$ extended by zero on the orthogonal
complement. The projections $Q_i(w_i)$ onto $H_i(w_i)$
are measurable by Gram--Schmidt on the countable list,
and equivariant since the list contains all integer shifts.
Thus $\mathcal H_i$ is invariant in both directions.
Let $\tau_i$ be a finite measure of maximal spectral type on
$\mathcal H_i$. For instance, take a positively weighted
summable combination of the spectral measures of a dense
sequence in its unit ball, using zero for the zero space.

\begin{theorem}\label{thm:squarepath}
For any selected law $\lambda$ write
$c=|\int\prod_i f_i(x_i)\,d\lambda|$.
Choose a list $i_1,\ldots,i_l$ of distinct slots, $l\ge2$.
For any finite measure $\nu$ dominating the $\tau_i$, put
$E=\bigcap_{1<r<l}\{d\tau_{i_r}/d\nu>0\}$, with the whole
circle used for $l=2$. Then
\begin{equation}\label{eq:squarepath}
 c^{\,2(l-1)}\le
     \int_E
       \sqrt{\frac{d\sigma_{i_1}}{d\nu}
             \frac{d\sigma_{i_l}}{d\nu}}\,d\nu .
\end{equation}
In particular a failure for this centered tuple requires
a nonzero measure absolutely continuous with respect to
both endpoint measures and all intermediate maximal types,
for every ordering of the slots. No periodicity or absolute
continuity hypothesis on the common motion of the bases
is imposed.
\end{theorem}

\paragraph{One pair of relative squares.}
Use different slots $i,j$. Under $\lambda$ let $D$ record
$w$ and all $x_a$ for $a\notin\{i,j\}$. For a value $d$
let $\gamma_d$ be the conditional law of $(x_i,x_j)$.
Its marginals are exactly $\mu_{i,w_i}$ and $\mu_{j,w_j}$
by the two proper marginal identities. Take two independent
draws of this pair given $D$. This produces an invariant
joining of the two relative squares, since disintegration
commutes with the action modulo null sets. Conditional
expectation from the $i$ square onto the $j$ square gives
a contraction $L_{ji}$ intertwining their unitaries.

Let $P_d$ be the contraction from $L^2(\mu_{i,w_i})$ to
$L^2(\mu_{j,w_j})$ given by conditional expectation in
$\gamma_d$. On a fiber of the target, $L_{ji}$ sends a
kernel $K$ to
\[
     \mathbb E\big(P_D K(w_i)P_D^*\mid w_j\big).
\]
Indeed, given $D$ the two target coordinates have law
$\mu_{j,w_j}^{\otimes2}$, independent of the other data
once $w_j$ is fixed. The formula on elementary tensors
then follows by the independent draws, and the general
case follows by $L^2$ approximation.
In particular this operation preserves the order of
positive semidefinite kernels on the fibers.

Compose $L_{ji}$ with transposition of the two target
variables and with compression $K\mapsto Q_j K Q_j$.
Denote the resulting map on $\mathcal H_i$ by $M_{ji}$.
Transposition is a complex linear isometry preserving
positivity, since on a positive kernel it acts by conjugation.
Compression preserves positivity and contracts the
Hilbert--Schmidt norm. Both operations commute with time
translation. Thus $M_{ji}$ is a contraction intertwining
the two restricted unitaries and preserving positivity.

\paragraph{The spectral comparison.}
Compose the transfers as
$M=M_{i_l i_{l-1}}\cdots M_{i_2 i_1}$.
This construction uses the joining path idea in
\cite[Lemma~15.6]{GoelCommon} on relative squares with compression
to the indicated fiber spaces. Put
$D=\langle M F_{f_{i_1}}, F_{f_{i_l}}\rangle$,
a nonnegative number since both kernels are positive.
Here we integrate the Hilbert--Schmidt inner product on
fibers, nonnegative by the spectral decomposition of either
positive compact operator.
Each intertwiner commutes with the corresponding Borel
spectral projections, first for polynomials in the
unitaries and their inverses and then by spectral calculus.
Thus the image of the initial vector has spectral measure
dominated by $\sigma_{i_1}$ and supported on $E$. The
cross spectral measure of this image and the final vector
has absolute density bounded by the geometric mean of
their two spectral densities. This follows from positivity
of the two-by-two matrix of spectral measures, tested on
a countable dense set of scalar pairs. Its total mass is
the last inner product.
It follows that $D$ is at most the right side of
\eqref{eq:squarepath}, which we denote by $B$.
The lower bound for $D$ follows from the next theorem.
Indeed choose the original tests along the path and
pair the conditional product with the product of the
remaining bounded inputs. The absolute value is at most
the conditional product's $L^2$ norm by Cauchy--Schwarz.
If $B=0$, all selected integrals vanish. Choosing lengths near successive tail extrema in real and imaginary parts then gives almost sure convergence to zero (by \cite[\S11]{PS}, which upgrades almost sure convergence of centered averages to limit zero via $L^2$ convergence to zero).

\subsection{The product conditional on all unused slots}
\label{sec:pathinterpolation}

Write $\mathcal C$ for the factor under $\lambda$ of all
bases $w$ and all slots outside the chosen path. Relabel
the path $1,\ldots,l$ for this section. Keep the two
endpoint tests fixed. The following estimate also permits
the intermediate tests to vary within their fiber spaces.

\begin{theorem}\label{thm:pathinterpolation}
Let $u_r\in H_r(w_r)$ be measurable sections, each over
its own $w_r$ alone, with fiber norms at most one for $1<r<l$, and put $u_1=f_1$,
$u_l=f_l$. For the same transfer $M$ and spectral integral
$B$ as in Theorem~\ref{thm:squarepath},
\[
  \left\|\mathbb E_\lambda\left(\prod_{r=1}^l u_r(x_r)
                    \,\middle|\,\mathcal C\right)\right\|_2^{2(l-1)}
  \le \langle M F_{f_1},F_{f_l}\rangle\le B.
\]
\end{theorem}

\begin{proof}
Write $M_r=M_{r+1,r}$ and define $G_1=F_{f_1}$,
$G_{r+1}=M_r G_r$. These are positive contractions
on the fibers. This follows from the conditional formula
for $L_{ji}$, transposition and compression. Put
$A_r=G_r+\delta I$ on $H_r(w_r)$ for $1<r<l$, with
$0<\delta<1$. These operators have bounded measurable
logarithms on their fibers by continuous functional calculus.
Write $D_r$ for all the bases and the slots other than
$r,r+1$, as in the pair construction.

\paragraph{An edge bound.}
On an edge $r,r+1$ take source test $v_r=A_r^{1/2}z_r$
if $r>1$ and $v_1=f_1$ otherwise. Take target test
$v_{r+1}=A_{r+1}^{-1/2}z_{r+1}$ if $r+1<l$ and $v_l=f_l$
otherwise. Each $z_i$ is a measurable section of the unit
ball in its fiber space. Let
\[
 b_r=\mathbb E_\lambda(v_r(x_r)v_{r+1}(x_{r+1})\mid D_r)
       =\langle P_{D_r}v_r,\overline{v_{r+1}}\rangle_{w_{r+1}}.
\]
Then
\[
 \mathbb E_\lambda(|b_r|^2\mid w_{r+1})
    \le \langle (G_{r+1}+\delta I)v_{r+1},v_{r+1}
                                              \rangle_{w_{r+1}} .
\]
Indeed $F_{v_r}\le G_r+\delta I$ on the source fiber,
extending the operators by zero on its orthogonal complement.
Apply $P_{D_r}$ on the left and its adjoint on the right,
transpose, compress, then average given the target base.
The term from the identity is bounded by $\delta I$ since
each $P_{D_r}$ is a contraction. This proves the inequality
without requiring the identity operator to be Hilbert--Schmidt.
Thus $\|b_r\|_2\le1$ except at the last edge, where it is
at most $(D+\delta)^{1/2}$ with
$D=\langle G_l,F_{f_l}\rangle$.

For any $\mathcal C$-measurable $a$ of $L^2$ norm at most
one, the same bounds apply to
$\left|\int a\prod_{i=1}^l v_i\,d\lambda\right|$
when the other path tests have fiber norms at most one.
Indeed the product of $a$ and these other tests is
$D_r$-measurable, with $L^2$ norm at most one by the proper
marginal law conditional on all bases. Condition first on
$D_r$ and use Cauchy--Schwarz. This already proves the
theorem for $l=2$ on letting $\delta$ decrease to zero.

\paragraph{Interpolation.}
For real $t=(t_2,\ldots,t_{l-1})$ let $N(t)$ be the
supremum of this absolute integral with tests $A_i^{t_i}z_i$
at all intermediate slots and fixed endpoints, over the
same $a$ and all unit-ball sections $z_i$. This is finite.
Indeed the product omitting both endpoints, including $a$,
has bounded $L^2$ norm by the proper marginal formula.
The endpoints are bounded by one.

The function $N$ is logarithmically convex in the sense
of the geometric mean inequality, allowing zero bounds.
Between two vectors $t,t'$ substitute
$A_i^{(1-z)t_i+zt_i'}z_i$ in the multilinear integral,
$0\le\operatorname{Re}z\le1$. The resulting scalar
function is bounded and analytic in the open strip and
continuous on the closure by the bounded logarithms
and the same integral estimate. Imaginary powers preserve
the fiber norms. The three-lines theorem followed by the
supremum proves the assertion.

For edge $r$ use the vector with entries
$(\mathbf1_{\{i=r\}}-\mathbf1_{\{i=r+1\}})/2$
at the intermediate indices $i$. These $l-1$ vectors
have mean zero. The edge bounds and logarithmic convexity
give
\[
                      N(0)\le (D+\delta)^{1/(2(l-1))}.
\]
Let $\delta\downarrow0$ and use duality on $\mathcal C$.
This proves the first bound, and the second is the preceding spectral comparison.
\end{proof}

\paragraph{Scope of the exponent.}
For the transfer inequality itself, equality is possible
for an abstract invariant coupling with the prescribed
proper marginals. Take independent time vectors of $k$
signs, each uniform given its product, with product of
mean $c\in(0,1)$. Use trivial bases, the two-sided shifts
and the coordinate signs. On each edge the conditional
mean of the source sign given the target and the side
data is $c$ times the target sign times the other signs
at zero. Thus the transfer takes the source rank-one
kernel to $c^2$ times the target one, while the conditional
product on the path has modulus $c$. This gives equality
in the first inequality. We claim neither sharpness in
the spectral comparison nor realization of this coupling
by a choice of lengths on a common starting system.

\begin{corollary}\label{cor:squarerigid}
Suppose for one input $f_i$ there are integers $n_m\to\infty$
and unimodular $\mathcal W_i$-measurable functions $b_m$ with
$\|f_i\circ T_i^{n_m}-b_m f_i\|_2\to0$.
For any selected law $\lambda$ with nonzero product integral of modulus $c=\bigl|\int\prod_\ell f_\ell(x_\ell)\,d\lambda\bigr|>0$, in every other slot $j$ the orthogonal projection of $F_{f_j}$ onto the
vectors rigid along this same sequence in $\mathcal H_j$
has norm at least $c^2/\|F_{f_i}\|_2$.
\end{corollary}

Indeed $F_{f_i}$ is rigid by telescoping the two factors
and canceling the phases on each fiber. Its image under
$M_{ji}$ is rigid, and the two-slot inner product bound
and contraction give the assertion. Thus absence of any
such projection in one other slot suffices for convergence.
The comparison here uses the separate time maps $T_j$
on their own relative squares.

\subsection{A criterion for independent labels on time partitions}
\label{sec:classmatching}

Let $(W,\eta,S)$ be a standard probability system with an
invertible measure-preserving transformation with measurable inverse.
Suppose $k\ge2$
measurable partitions $\mathcal P_i(w)$ of the integers vary
equivariantly, so that the classes at $Sw$ are the classes at
$w$ translated by $-1$. Measurability means measurability
of all pair comparisons. Write $C_i(t)$ for the class of $t$
and $C(t)=\bigcap_i C_i(t)$. We suppress $w$.

Consider stationary laws of $w$ and $k$ sign paths $X_i$
with the following properties. The base law is $\eta$.
Conditionally on $w$, the law at slot $i$ is that of
independent fair signs on the classes of $\mathcal P_i$,
read at all times of those classes. Every proper subcollection
of slots has the product of these laws conditionally on $w$.
Stationarity means invariance under $S$ and the simultaneous
left shift. Write $b$ for the supremum over such laws of
$|\mathbb E\prod_i X_i(0)|$.

For a finite $C_i(t)$ put $d_i(t)=|C(t)|/|C_i(t)|$.
For an infinite $C_i(t)$ enumerate its elements from $t$
onwards as $t=t_0<t_1<\cdots$, and put
\[
 d_i(t)=\lim_{N\to\infty}\frac1N
             \#\{0\le n<N:t_n\in C(t)\},\qquad
 q(t)=\min_i d_i(t).
\]
Use this same minimum with the finite-class convention.

\begin{theorem}\label{thm:classmatching}
All these frequencies exist almost surely, simultaneously
for every time. The stationary supremum satisfies
\[
             k^{-1}\mathbb E_\eta q(0)\ \le\ b\
                    \le\sqrt{k\,\mathbb E_\eta q(0)}.
\]
In particular a nonzero mean is possible exactly when,
with positive probability, the joint class has positive
frequency inside every one of the classes containing zero.
\end{theorem}

\paragraph{Frequencies inside a class.}
For any of the individual partitions or their joint refinement,
almost surely every infinite class is unbounded in both
directions. Indeed let each member of an infinite class with
a maximum send unit mass to that maximum. By stationarity
the expected mass received at zero equals the expected mass
sent from zero, by interchanging the sum over displacements
with expectation and translating. The latter is at most one,
so zero cannot receive infinite mass with positive probability.
Use all translates and then reverse the order.

For any such partition, advancing from zero to its successor
in the class and shifting the whole base accordingly preserves
$\eta$. Wrap the last member of a finite class to the first.
The operation is a permutation within each class, equivariant
under translation. Partition the space by the displacement
of zero and use invariance of $\eta$ under each fixed power
of $S$. The images of the pieces partition the space by
the displacement of the inverse permutation. This proves
the assertion even when $S$ has periodic points.

For an infinite joint class, use the successor map of the
joint refinement. Count the number of steps in the individual
class from one joint visit to the next. This positive integer
function has an almost sure limiting average in $[1,\infty]$
under the joint successor. To see this, take conditional
means of its truncations on the invariant algebra. Where
their limit is infinite use the lower bounds from Birkhoff
for each truncation. On each invariant set where the limit
is bounded the function is integrable, so ordinary Birkhoff
applies. Taking the reciprocal gives the claimed frequency
by inversion of successive visit times, with reciprocal
zero at infinity. Finite joint classes inside infinite
individual classes have frequency zero. Countable translation
gives the assertions at all times. Each $d_i$ is constant
on each joint class. Within any individual class the sum
of $d_i$ over its distinct joint classes is at most one,
by considering finitely many at a time.

\begin{proof}[Upper bound]
Fix a law as above and work conditionally on $w$. Form a
$k$-partite hypergraph with vertices the classes in each
slot, tagged by slot. Each distinct joint class is an edge
joining the $k$ individual classes containing it. Let
$m_e(w)$ be the conditional mean of the sign product
on the edge $e$. All these data are equivariant by
stationarity and uniqueness of conditional laws. At any
vertex $v$ in slot $i$ one has
\[
                      \sum_{e\ni v}|m_e|^2\le1 .
\]
Indeed the products of the labels at the other $k-1$
vertices in these edges form an orthonormal family.
Two distinct edges through $v$ differ in at least one
other vertex. Use the proper marginal omitting $i$ and
Bessel's inequality against the label at $v$.

Denote by $m(t)$ the value on the edge of $t$. For each
$i$ one has $m(0)=0$ almost surely on $\{d_i(0)=0\}$.
In fact, in the class of zero at slot $i$ there are at
most $\delta^{-2}$ edges with $|m_e|>\delta$ for each
$\delta>0$. The ones of zero frequency together occupy a
fraction tending to zero along the individual successor
orbit. That orbit has the same law at every step.
Integrating and using bounded convergence proves the claim.

Next,
\[
     \mathbb E_\eta\frac{|m(0)|^2}{d_i(0)}\le1 ,
                          \qquad 0/0=0 .
\]
First retain just the edges with $|m_e|>1/L$ and $d_i>0$.
The resulting reading is nonnegative and its averages
along the individual successor tend to the sum of $|m_e|^2$
on these finitely many edges through the starting vertex.
This also holds for a cyclic finite class. The sum is at
most one. Apply Birkhoff to bounded truncations of the
reading, whose limiting averages are bounded by the same
sum, and use monotone convergence, first in the truncation
and then in $L$. Thus
$\mathbb E_\eta(|m(0)|^2/q(0))\le k$.
Cauchy--Schwarz gives the upper bound.
\end{proof}

\begin{proof}[Lower bound]
Conditionally on $w$, give every edge $e$ of positive
$q_e$ an independent exponential variable of rate $q_e$.
Select that edge if its variable is strictly smaller than
those of all other edges of positive rate incident to any
of its vertices. Selected edges have disjoint vertex sets.
The sum of rates through a vertex is at most one by the
frequency sum, so the selection probability is at least
$q_e/k$. Indeed for finitely many competitors the probability
is the rate divided by the total rate including the given
edge. Exhaust the countable list.

On each selected edge give its vertices a uniform sign
vector of product one. Use independent such vectors and
independent fair signs on the remaining vertices. Every
proper set of slots still has all its labels independent
and fair conditionally on $w$ and the selection. The
product mean is one on a selected edge and zero on every
other edge. In fact an unselected edge uses at most a
proper subset of each selected vector, since the hypergraph
has no repeated edges. The construction is measurable by
enumerating classes by their first member in a fixed
enumeration of the integers. The law is independent of
this enumeration and is equivariant, proving stationarity.
Integrating the selection probability gives the result.
\end{proof}

\paragraph{Application to the common starting point.}
Assume $k\ge3$ and $P(k-1)$. Take signs $a_i$ such that
the path $(a_i\circ T_i^t)_{t\in\mathbb Z}$ conditionally
on $\mathcal W_i$ has the indicated independent label
law on a partition determined by $w_i$ and equivariant
under $T_i$. Take for $\eta$ the canonical joint law of
the $w_i$ at the moving endpoints, with $S$ their product
transformation. Then
\[
 \int\left(\limsup_N\frac1N\sum_{n=1}^N\prod_i a_i(T_i^n x)
          -\liminf_N\frac1N\sum_{n=1}^N\prod_i a_i(T_i^n x)\right)d\mu(x)
            \ \le\ 2\sqrt{k\,\mathbb E_\eta q(0)} .
\]
Indeed the lengths approaching the two extrema give selected
laws to which the theorem applies by \cite[Lemma~33]{PS}.
If $q(0)=0$ almost surely this proves convergence to zero (again via \cite[\S11]{PS}), since the signs are centered over their directional bases. Compare also \cite[\S12.2]{PS} for concrete non-realizable joining obstructions, and Guo, Hu, Wan, Xiao and Zhang \cite[Lemma~3.2, Step~1]{Linear} near the two-copy argument above (which here needs neither their bounded-density condition nor their spectral conclusion).

Conversely every stationary law in the theorem for these
base data can be lifted to a stationary joining of the full
endpoints having the prescribed proper conditional marginals.
Draw each endpoint independently given its base and sign
path by its original conditional law. Equivariance holds by
uniqueness, and the proper marginal assertion by integrating
the independent paths. This converse concerns stationary
joinings with the indicated marginals. It gives no assertion
that a joining arises by choosing lengths at the common start.

For instance, suppose under $\eta$ two of the time partitions
are independent, $C_i(0)$ is almost surely infinite, and
$\Pr_\eta(n\in C_j(0))\to0$ as $n\to\infty$. Condition on
the $i$th partition. The expected fraction among its first
$N$ visits belonging also to $C_j(0)$ tends to zero by
Ces\`aro averaging. Hence $d_i(0)=0$ almost surely.
Only pairwise independence of these two partitions is needed.

\section{Frequent approximate returns and sharp oscillation bounds over a common factor}
\label{sec:frequentreturns}

Write $P(r)$ for almost sure convergence of
\[
             \frac1N\sum_{n=1}^N\prod_{i=1}^r f_i(T_i^n x)
\]
for every fixed tuple of bounded measurable complex functions
and commuting probability automorphisms on any probability
space. All automorphisms have measurable inverses. We use
$P(1)$ by Birkhoff and $P(2)$ by Guo, Xiao and Zhang
\cite[Theorem~1.1]{GXZ}, also proved in the earlier
formalization by van Doorn, Durcik, Roos, Slav\'ikov\'a
and Thiele \cite{VDRST} credited there. We keep the $P(r)$ hypothesis
explicit for larger $r$. The unrestricted problem remains open.

Throughout, $T_1,\ldots,T_k$ on $(X,\mu)$ have a common
factor $\pi:X\to(B,\beta,S)$ with $\pi T_i=S\pi$ for
each $i$. Both spaces are standard probability spaces,
and $S$ too is a probability automorphism. All return
functions are measurable. We use integers $1\le r<k$.
We first relate the distances to the compact extensions
over this factor. We then give a direct proof for exact
returns and characterize the contribution of classes of
frequency zero. Our converse results about choices made
after fixing the start do not give divergent fixed tuples.
We call $\lim_{l\to\infty}\sup_{m,n\ge l}|z_m-z_n|$
the tail diameter of a bounded sequence $(z_n)$.

We write $\mathcal I$ for the invariant sigma algebra
of the indicated transformation. All assertions about
typical starts are made on common conull sets, including
the countably many required translates, approximations,
class frequencies and weighted truncations. Labels chosen
afterwards require no measurable selection across starts.

\paragraph{Relation to earlier convergence theorems.}
For fixed observations the convergence conclusion after
identifying compactness also follows from stronger results
of Paik and Shmalo. For two unrestricted inputs their
Theorem~31 \cite[\S10.6]{PS} permits separate distal
extensions over factors containing the two ratio-invariant
algebras. Indeed the common factor $B$ is fixed by
$T_a T_j^{-1}$ for either unrestricted index $a$ and
each restricted index $j$. Enlarging a module base
preserves the finite rank bound. Thus our compact
observations fall within their theorem, which also permits
simultaneous nilsequence weights. This covers the fixed
inputs with positive-frequency returns below as well,
since each return to the class of zero gives fiber distance
zero by disintegration.

For general $r\ge2$, assume $P(r)$. In \cite[Theorem~48]{PS}
use the coordinate generators of $\mathbb Z^k$, allowing
all systems in the first $r$ slots and systems with identical
generator actions in each remaining slot. Both classes
are closed under finite joinings. In any joining of such
bases, multiply all the latter readings into the first
one and apply $P(r)$ on the joining. The simultaneous
nilsequence version follows by \cite[Theorem~30]{PS}.
Theorem~48 then allows separate relatively distal extensions
in the respective directions. The compact factors we use
are invariant under the full action by commutation and
invariance of $B$, so their joint distribution with the
unrestricted systems is such a joining. For $r=1$ the
same grouping on the bases uses the one-map simultaneous nilsequence theorem of Host and Kra \cite[Theorem~2.22]{HK} and Eisner and Zorin-Kranich \cite[Theorem~1.5]{EZK}, recalled in \cite[\S\S10.4--10.5]{PS} (or pad by an
identity map for their Theorem~29). We give a direct
Haar argument for the unweighted implication. The joint
distance law, simultaneous return statement and the
optimization results in Sections~\ref{sec:sharpassignments}
and~\ref{sec:assignmentlimit} require no $P(r)$ hypothesis.

\subsection{Frequent approximate returns over a common factor}
\label{sec:fiberreturns}

Let $T_1,\ldots,T_k$ be commuting probability automorphisms
of a standard space $(X,\mu)$ with a common factor
$\pi:X\to(B,\beta,S)$ on which they all induce $S$.
Use measurable inverses and let $\mu_b$ denote the conditional
law given $b=\pi(x)$. By invertibility and uniqueness of
disintegration, $(T_j^n)_*\mu_b=\mu_{S^nb}$ simultaneously
for all integers $n$ and all slots almost surely. Fix $1\le r<k$ and bounded complex
observations $f_j$, normalized by $|f_j|\le1$. At each
$j>r$ measure the squared distance on the starting fiber,
\[
           D_{j,n}(b)=\int|f_j(T_j^n x)-f_j(x)|^2\,d\mu_b(x).
\]
Let $\mathcal K_j$ be the maximal compact extension of
$B$ inside $X$ for the individual transformation $T_j$.
Put $g_j=\mathbb E(f_j\mid\mathcal K_j)$, $u_j=f_j-g_j$
and $e_j(b)=\int|u_j|^2\,d\mu_b$.

\begin{theorem}\label{thm:fiberreturns}
For almost every $b$ the empirical laws of
$(D_{j,n}(b))_{j>r}$, $1\le n\le N$, converge weakly.
The support of the limiting law is contained in
$\prod_{j>r}[e_j(b),4]$ and contains the point
$(2e_j(b))_{j>r}$. In particular the following are equivalent.
\begin{enumerate}
\item At almost every $b$, for every $j>r$ separately and
every $\epsilon>0$, the times $n$ with $D_{j,n}(b)<\epsilon$
have positive upper density.
\item For every $j>r$, $f_j$ is $\mathcal K_j$-measurable.
\item At almost every $b$ and every $\epsilon>0$, the times
with $\max_{j>r}D_{j,n}(b)<\epsilon$ have positive lower density.
\end{enumerate}
Under any of these conditions $P(r)$ implies almost sure
convergence of the original product averages. The first
$r$ observations are unrestricted.
\end{theorem}

When a slot has a countable group clock and is equal at
equal sites, every visit to identity gives distance zero
on that fiber, off a common null set by disintegration.
The first condition allows approximation at arbitrarily
small tolerances without exact equality.

\paragraph{Compact modules and the orthogonal part.}
We recall the module formulation of
\cite[\S10.3]{PS} and \cite[\S2.3]{Linear}. See also the Furstenberg--Zimmer
description and invariant kernel criterion in
\cite[Theorem~A.1 and Proposition~A.3]{Z}, and the use
of invariant cuts in \cite[\S18]{PS}.
For one transformation $T$ the subspace
$L^2(\mathcal K)$ is spanned densely by finite-rank
invariant modules over $B$. On a piece of constant
rank such a module has a column $F$ of fiberwise
orthonormal functions, zero outside the piece, with
\[
                 F(Tx)=A(b)F(x)
\]
for a measurable unitary matrix, extended by identity
off the piece. The piece is $S$-invariant. Bounded
columns with this description suffice for approximation.
Indeed truncate a column where its Euclidean norm
exceeds $L$, an invariant restriction. Keep the fibers
where the truncated Gram matrix is at least half the
identity on the original rank piece. These sets are
invariant since the matrices transform by unitary
conjugation. Orthonormalize by inverse square root there.
The removed mass tends to zero on the rank piece and
the columns converge in $L^2$ by conditional convergence
of the Gram matrices and the fixed fiber norms.
The new columns may generate different invariant modules.
The closed module span of finitely many such modules still
has bounded finite rank.

If $u$ is bounded and orthogonal to $\mathcal K$, then
on the relative square over $B$ the kernel
$u(x)\overline{u(x')}$ is orthogonal to every diagonal
$T$-invariant function. In fact an invariant square
integrable kernel gives a field of Hilbert--Schmidt
operators transported by the fiber unitaries.
On the invariant regions where the Hilbert--Schmidt
norm is bounded, the spectral subspaces of the operator
times its adjoint above a fixed positive threshold have
uniformly bounded finite rank. They give invariant
modules by measurable spectral calculus. Exhausting
the regions and decreasing the threshold shows the
ranges lie in $L^2(\mathcal K)$, giving the claimed
orthogonality by testing the kernel against
$u(x)\overline{u(x')}$.

Apply Birkhoff on this square, multiply by the conjugate
of the original kernel and integrate on the fibers.
Bounded convergence gives for almost every $b$
\[
        \frac1N\sum_{n=1}^N
            \left|\int u(T^n x)\overline{u(x)}\,d\mu_b(x)
            \right|^2\longrightarrow0 .
\]
The mixed terms between $u$ and translates of $g$ vanish
on each fiber almost surely, by invariance of $\mathcal K$
and inclusion of $B$. Consequently, simultaneously in the
finitely many slots, $D_{j,n}(b)$ differs by a sequence
tending to zero in Ces\`aro mean absolute value from
\begin{equation}\label{eq:fiberdistance}
      \int|g_j(T_j^n x)-g_j(x)|^2\,d\mu_b(x)
                               +e_j(b)+e_j(S^n b).
\end{equation}

\paragraph{The limiting distance law.}
Approximate each $g_j$ in $L^2$ by a sequence of bounded
readings $g'_j=G_j(b,F_j(x))$ on finite columns as above,
with $G_j$ a bounded measurable linear combination of
the entries clipped to the unit disk. More precisely,
use bounded base coefficients in a linear functional
of the column variable and then project its value to
the disk. This retains $L^2$ approximation and gives
a uniform Lipschitz bound in the column variable for
each fixed approximant.

Use a product of the unitary groups of these columns
with product Haar probability and the automorphism
\[
      (b,(U_j)_{j>r})\mapsto
                     (Sb,(A_j(b)U_j)_{j>r}).
\]
Write $A_{j,n}(b)$ for the product along $n$ steps in
this order. At almost every $b$ the joint empirical
laws of the matrices $A_{j,n}(b)$, the base coefficients
at $S^n b$ and the values $e_j(S^n b)$ converge weakly.
Indeed take a countable dense set of continuous tests on
the compact ranges, using closed balls for the coefficients.
Birkhoff and Fubini first give convergence with matrices
$A_{j,n}(b)U_j$ for almost every initial group point.
At each such base point right multiplication by the
fixed inverses takes a convergent empirical law to the
desired one. For fixed $b$ the squared distances for
$g'_j$ are continuous functions of these data by integration
against the fixed fiber law. This gives joint convergence
for \eqref{eq:fiberdistance} with these replacements.

For passage to the limit put
$r_j(b)=\int|g_j-g'_j|^2\,d\mu_b$. The difference of
the two squared distances is bounded by
$4(\sqrt{r_j(b)}+\sqrt{r_j(S^n b)})$. Take approximants
with summable $L^2$ errors. By Birkhoff on the base the
limiting means of these bounds tend to zero almost surely,
since their integrals are summable. Testing Lipschitz
functions on a fixed compact cube proves convergence
for the original vector. The lower support bound follows
from \eqref{eq:fiberdistance}.

\paragraph{A simultaneous support point.}
For each fixed approximation and almost every $b$, the
matrices return arbitrarily close to identity, simultaneously
with the base coefficients, $r_j$ and $e_j$ returning close
to their initial values, on sets of positive lower density.
To see this, record these base data and the initial matrices
on the Haar system above. On a countable base of open sets,
Birkhoff gives positive limiting visit frequency to each set
for almost every point in it. Indeed the invariant conditional
probability of the set is positive almost everywhere on it.
Fubini and invariance of the matrix metric under right
multiplication give the assertion for the identity start.
On such returns the distances of the approximating readings
can be made arbitrarily small, by boundedness of the columns
and continuity in the coefficients and the matrices.
At a good $b$ choose the approximants so all $r_j(b)$ are
small, then choose the return tolerance. The distance error
bound and \eqref{eq:fiberdistance} now put the original vector
in every prescribed neighborhood of $(2e_j(b))_{j>r}$ with
positive lower density. The Ces\`aro errors remove only
a set of density zero for each fixed tolerance. Using a smaller
closed neighborhood proves membership in the limiting support.
This proves the equivalences.

\paragraph{Convergence with the compact readings.}
Use the same product of unitary groups, now over $X$.
Lift each $T_i$, $i\le r$, by
\[
       (x,(U_j)_{j>r})\mapsto
                 (T_i x,(A_j(\pi x)U_j)_{j>r}).
\]
These probability automorphisms commute since the base
motion is common. For each vector of parameters $v_j$ in
closed balls containing the ranges of the columns, multiply
the first lifted observation by
$\prod_{j>r}G_j(\pi x,U_jv_j)$.
Apply $P(r)$ for a countable dense parameter family.
At almost every $x$ this gives convergence for almost
every initial matrix tuple and all parameters by the
uniform Lipschitz bounds. At any such tuple take
$v_j=U_j^{-1}F_j(x)$, using the initial matrices.
The evaluated columns at time $n$ are then exactly
$F_j(T_j^n x)$. Thus the product averages converge with
the approximating readings. Birkhoff applied to each
absolute approximation error and telescoping the bounded
products give convergence with the original readings
when $g_j=f_j$, as asserted.

\subsection{Removing positive recurrent slots}
\label{sec:positivereturns}

There is a different reduction when individual clock
classes have positive frequency. It works with distinct
clocks and arbitrary dependence between their increments.
We keep the common factor $(B,\beta,S)$ of the commuting
maps $T_1,\ldots,T_k$ on $(X,\mu)$ and write $\pi$ for
the factor map. Fix $1\le r<k$. For each $j>r$ let
$p_j(b,n)$ be a measurable clock with values in a countable
group $G_j$, with $p_j(b,0)=1$ and
\[
        p_j(b,n+t)=p_j(b,n)p_j(S^n b,t).
\]
Assume the bounded measurable path $f_j(T_j^n x)$ agrees
at equal values of $p_j(\pi x,n)$ almost surely. For
$j\le r$ use arbitrary bounded measurable functions.

\begin{theorem}\label{thm:positivereturns}
Suppose almost surely for every $j>r$,
\[
       \limsup_{N\to\infty}\frac1N
         \#\{1\le n\le N:p_j(b,n)=1\}>0.
\]
Then $P(r)$ implies almost sure convergence of the original
product averages. No uniform positive bound, simultaneous
return assumption, ergodicity or mixing is needed.
In particular one may leave two arbitrary slots.
\end{theorem}

\begin{proof}
On $B\times G_j$ with the product of $\beta$ and counting
measure, use the invertible measure-preserving map
$R_j(b,g)=(Sb,gp_j(b,1))$. Write $u_j$ for the indicator
of the identity section. The time averages of $u_j$ converge
almost everywhere to a nonnegative invariant function $a_j$,
with integral at most one. Indeed the pointwise ergodic theorem
for an integrable function also holds on this sigma-finite
space. For clarity, for the indicator of any finite-measure
section, take its subset of points returning infinitely
often. The first-return map there is injective and
measure preserving on its countably many return domains,
hence onto modulo zero by finiteness. Birkhoff on this
subset gives convergence of the average return length
in $[1,\infty]$. Indeed take conditional means of
bounded truncations, use lower bounds where their limit
is infinite and apply Birkhoff directly on each invariant
part where this limit is bounded. Invert the cumulative
return times to obtain the frequency. Translate the
conclusion to points eventually hitting this recurrent
subset, and all remaining points have frequency zero.
Fatou gives the integral bound.
By the hypothesis $a_j(b,1)>0$ almost surely.

Put $G=\prod_{j>r}G_j$ and $p=(p_j)_{j>r}$.
In $B\times G$ take the invariant set
\[
           E_m=\{(b,g):a_j(b,g_j)\ge1/m\text{ for every }j>r\}.
\]
The integral bounds alone on the separate spaces need not
give a finite product integral. Instead use the fiber sum.
For every finite subset $K\subset G_j$ we have
$\sum_{g\in K}u_j(R_j^n(b,g))\le1$ at every time.
Taking averages and exhausting the group gives
$\sum_g a_j(b,g)\le1$ almost surely. Thus each fiber of
$E_m$ has at most $m^{k-r}$ elements almost surely.
The increasing union contains the joint identity section
up to a null set.

Pull $E_m$ back to $X\times G$. On this finite measure
space each
\[
         (x,g)\longmapsto(T_i x,gp(\pi x,1)),\qquad 1\le i\le r,
\]
is an invertible measure-preserving map and all commute,
since their base moves coincide. For any fixed $g'\in G$
apply $P(r)$ on the normalized restriction, when nonnull,
to the functions $f_i$ pulled back from $X$, multiplying
the first by the indicator of the section at $g'$.
Also apply it with all functions one except for this
indicator. Restrict the conclusions to the identity
section and use countability. At almost every original
start, we obtain convergence for every site $g'$ both of
its visit frequency and of the averages of the first $r$
factors restricted to those visits.

The limiting frequencies sum to one there. Indeed exhaust
$G$ by finite subsets, and on each fixed finite restriction
above apply Birkhoff to the indicators of their complements.
The limiting tail frequencies decrease to zero by monotone
convergence of the conditional expectations. This holds also
on the identity section, and we may exhaust in $m$.
On visits to any given site each remaining factor has a
single value depending on the start. Thus a finite set of
sites contributes a convergent sequence. The absolute tail
cost is at most the product of all uniform bounds times
the tail frequency. This proves convergence.
\end{proof}

The argument gives simultaneous positive return frequency
to the joint identity almost surely, by ordinary recurrence
and Birkhoff on the same finite restrictions. In particular
under $P(r)$, if all restricted slots share a recurrent
clock whose first return to the identity section is ergodic,
a failure would require infinite mean first return length.

\subsection{Classes of positive frequency}
\label{sec:positiveclasses}

Keep the setting of Theorem~\ref{thm:positivereturns}, but
for each $j>r$ replace the clock by a measurable partition
$\mathcal P_j(b)$ of $\mathbb Z$, with
$\mathcal P_j(Sb)=\{C-1:C\in\mathcal P_j(b)\}$.
Measurability means measurability of pair comparisons.
Suppose the path $f_j(T_j^n x)$ is constant within each
class at $b=\pi x$. There is no independence assumption.

\begin{theorem}\label{thm:positiveclasses}
Suppose $P(r)$ and $|f_j|\le1$ for all slots. Let $D$ be the
event in the base that for some $j>r$ the class of zero
has zero upper frequency among the positive integers.
Then almost surely the limiting tail diameter of the
product averages is at most
\[
                    2\mathbb E_\beta(1_D\mid\mathcal I(S))(\pi x).
\]
In particular the averages converge almost surely when
$D$ is null. Here one
conull set works for the given first $r$ inputs and all
assignments of numbers of modulus at most one to the classes at each
such start, even if the assignments are made after choosing
the start.
\end{theorem}

\begin{proof}
Compare the class frequencies in Subsection~\ref{sec:classmatching}.
For each $j>r$ use the space of pairs $(b,C)$ with
$C\in\mathcal P_j(b)$, counting classes over $\beta$.
It is measurable and sigma-finite by indexing each class
by its first element in a fixed enumeration of $\mathbb Z$.
The invertible shift $(b,C)\mapsto(Sb,C-1)$ preserves
this measure. The indicator of $0\in C$ has integral one.
By the pointwise ergodic theorem its averages converge
almost everywhere. Consequently for almost every $b$
every class has a frequency. Denote it by $a_j(b,C)$.
It is invariant under the shift. At most $m$ classes
per slot can have frequency at least $1/m$, by disjointness.

On the extension of $X$ by a tuple of classes $C_j$ of
frequencies at least $1/m$, use counting measure over $\mu$.
As in Theorem~\ref{thm:positivereturns}, this is a finite
measure space. Each of the first $r$ maps acts as $T_i$
on $x$ and shifts every class by $-1$. These maps commute.
Apply $P(r)$ with the first input multiplied by the
indicator that every chosen class contains zero.
The result at $(x,(C_j))$ is convergence of
\[
      \frac1N\sum_{n=1}^N\prod_{i\le r} f_i(T_i^n x)
                                      \prod_{j>r}1_{C_j}(n).
\]
By counting and exhaustion in $m$ this holds at almost
every $x$ for every tuple of positive-frequency classes.

Let $D_m$ be the event that some class of zero has
frequency less than $1/m$. At a fixed good start, retain
only the finitely many tuples of classes with every
frequency at least $1/m$. Their sum with any assigned
unit-disk coefficients converges. The error in the full
average is bounded by the visit proportion to $D_m$ along
the base orbit. By Birkhoff these bounds tend, first in
the averaging length and then in $m$, to
$\mathbb E_\beta(1_D\mid\mathcal I(S))$ since $D_m\downarrow D$
modulo null sets. Taking differences proves the bound.
The bound on the discarded contribution and the conull set are independent of all assignments.
\end{proof}

A group clock gives the partition by equality of its sites.
The class argument also works for partitions carrying no
specified group structure.

\subsection{A sharp converse for sign assignments}
\label{sec:sharpassignments}

Keep the stationary partitions of
Theorem~\ref{thm:positiveclasses} and take the first $r$
observations equal to one. Put $J=\{r+1,\ldots,k\}$ and
$s=|J|$. At each time $n$ let $A_n\subseteq J$ consist of
the slots whose class containing $n$ has frequency zero.
At almost every start all classes have frequencies and the
frequencies $d_A$ of $A_n=A$ exist simultaneously by
Birkhoff. Put
\[
   d=\sum_{\varnothing\ne A\subseteq J}d_A,\qquad
   P(v)=\sum_{A\subseteq J}d_A\prod_{j\in A}v_j
                              \quad(v\in\{-1,1\}^J).
\]
Thus $d$ is the conditional probability of $D$ in
Theorem~\ref{thm:positiveclasses}.

\begin{theorem}\label{thm:sharpassignments}
At almost every start, the supremum of the limiting tail
diameters over sign assignments to all the classes satisfies
\[
     \sup\operatorname{diam}_{\rm tail}
            \ \ge\ 1-\min_v P(v)
            \ \ge\ \frac{2^s}{2^s-1}\,d .
\]
The first lower bound is sharp for every prescribed probability
table $(d_A)$, including irrational entries. The second is
sharp for each $d\in[0,1]$.
\end{theorem}

\begin{proof}
Fix all positive-frequency classes at sign one. Alternate
between the all-plus vector and a vector minimizing $P$.
At each stage take a longer prefix where the frequencies
of all $A$ are within the reciprocal of the stage number
of $d_A$ and the fraction occupied by any of the finitely
many previously assigned zero-frequency classes together
is less than that reciprocal. Give each fresh zero-frequency
class meeting the prefix the current sign of its slot.
Assign any unused classes arbitrarily. The successive
limits along the two parities of stages are $1$ and
$\min_v P(v)$. Averaging any nonconstant sign character
over all vectors except the all-plus vector gives
$-1/(2^s-1)$, proving the second bound.

\paragraph{Realizing the table.}
Use a two-sided independent simple symmetric walk on
$\mathbb Z$, started at zero, with sites $p_n$ from
the two-sided increments. Independently take a two-sided
independent sequence of subsets $B_n$ of $J$ with the
prescribed probabilities $d_A$. Use the shift of the two
sequences of increments and subsets as base. For slot $j$
put all times when $j\notin B_n$ in a single class when
nonempty. Among the other times use equality of $p_n$.
These partitions are equivariant since changing origin
translates all sites together. Each nonempty first class
has positive frequency almost surely by the strong law.
Every single site has frequency zero almost surely.
Indeed the binomial bound gives expected visits through
$N$ at most $C\sqrt N$, so Markov's inequality and
Borel--Cantelli on dyadic lengths give the assertion
for every fixed site, then use countability. Hence
$A_n=B_n$ at every time almost surely.

By the strong law the number $R_N$ of sites visited
in $1\le n\le N$ is $o(N)$ almost surely, since
$\max_{1\le n\le N}|p_n|=o(N)$. Condition on such a walk.
Factor out the fixed product of the signs assigned to
the first classes, using one when absent. Every resulting
product at time $n$ has the form
\[
                   \prod_{j\in B_n}v_j(p_n)
\]
with a sign vector $v(a)$ at each site. Indeed divide
each assigned site sign by the sign of its first class
in that slot. Unused signs can be filled arbitrarily.
For any fixed choice of vectors on the visited sites
the displayed variables are conditionally independent
and have respective means $P(v(p_n))$. The bounded
independent sum estimate and a union bound over all
$2^{sR_N}$ choices give conditional probability at most
\[
              2^{1+sR_N}\exp(-N\epsilon^2/2)
\]
that any of their averages differs from the corresponding
average of means by more than $\epsilon$. This is summable
for each $\epsilon>0$. Thus simultaneously for all assignments,
including choices after seeing the subsets, the averages
after removing the fixed sign have all their limits between
$\min_v P(v)$ and $1$. This proves the first sharpness claim.
For the second distribute $d$ uniformly over the nonempty
subsets and put mass $1-d$ on the empty set. Then $P(v)$
is constant off the all-plus vector, so the two displayed
lower bounds coincide.
\end{proof}

These statements concern the stronger test allowing the
assignments to depend on the chosen starting point.

\subsection{The exact diameter for a given family of partitions}
\label{sec:assignmentlimit}

Use the stationary partitions on the base $(B,\beta,S)$ as in
Theorem~\ref{thm:positiveclasses} with slot set $J=\{r+1,\ldots,k\}$.
Take any nonempty compact label set $K$ in the closed unit disk.
Allow a fixed bounded measurable weight $w$ on $B$, $|w|\le1$.
Thus $w=1$ gives the case of constant first inputs. A single
stationary input can also be used by including its space in
the base and pulling back the partitions.

At a fixed start $b$ write $C_j(n)$ for the class at time
$n$ in slot $j$. Use assignments $a$ of labels in $K$ to all
classes, tagged by slot. Put
\[
       M_N(a)=\frac1N\sum_{n=1}^N w(S^n b)
                                 \prod_{j\in J}a_j(C_j(n)).
\]
Write $a\sim a'$ when they agree on all positive-frequency
classes. Let
\[
       D_N=\max_{a\sim a'}|M_N(a)-M_N(a')|.
\]
This is a finite optimization over the labels on classes
that meet the prefix, with each class marked according to
whether its frequency is positive. Determining those marks
can use the whole partition.

\begin{theorem}\label{thm:assignmentlimit}
At almost every $b$ one has
\[
 \max_a\ \lim_{L\to\infty}
              \sup_{m,n\ge L}|M_m(a)-M_n(a)|
                       =\lim_{N\to\infty}D_N .
\]
Both the right limit and a maximizing infinite assignment
exist. For each prescription $p$ on the positive-frequency classes
there is one assignment $a$ extending $p$ with
\[
 \limsup_N \Re(\zeta M_N(a))
    = \lim_N\max_{a'\ {\rm extending}\ p}\Re(\zeta M_N(a'))
                           \qquad (|\zeta|=1).
\]
The attaining subsequences may depend on $\zeta$.
\end{theorem}

\paragraph{Limits with prescribed labels.}
At a point where all frequencies exist, denote the labels
on positive-frequency classes by $p$. For $|\zeta|=1$ let
\[
          H_N(p,\zeta)=
                \max_{a\ {\rm extending}\ p}
                         \operatorname{Re}(\zeta M_N(a)).
\]
We show that at almost every start these functions converge
uniformly in $p,\zeta$ to a continuous function on the compact
product of the label spaces and the circle.

First fix a threshold $1/L$ and a nonempty finite label mesh
$K_0\subseteq K$. On the base record all choices of $K_0$ labels
for every class of frequency at least $1/L$ in each slot.
Use counting measure on each fiber. This is a finite invariant
extension, since there are at most $L$ such classes per slot
and time shift bijects the marked classes carrying their
labels. Classes can be enumerated as in the proof of
Theorem~\ref{thm:positiveclasses}. At a point of this extension
maximize the real projection over all remaining labels
in $K$, including those on smaller positive-frequency
classes. The unnormalized maximum $F_N$ is measurable by
compactness and a countable dense family of labels, and
subadditive under splitting the time interval. Indeed the
separate optimizations can ignore coincidences of classes
across the split.

Here is the pointwise argument on this finite extension,
with transformation $R$. We have $|F_N|\le N$ and
$|F_N\circ R-F_N|\le2$ since only the two end terms change
for each assignment. Thus $g=\liminf_N F_N/N$ is invariant.
For fixed $\epsilon>0$ let $B_m$ be the event that no length
$n\le m$ gives $F_n\le n(g+\epsilon)$. These sets decrease
to the empty set. Split a long interval greedily, choosing
such a length at each new start, and length one on $B_m$.
Stop within $m$ of the end. By subadditivity the upper limit
of $F_N/N$ is at most $g+\epsilon$ plus twice the limiting
visit frequency of $B_m$. By Birkhoff these frequencies
decrease to zero almost surely. Use countably many
$\epsilon\downarrow0$. This proves convergence for the
restricted maximum. Counting measure gives the conclusion
at almost every original start for every mesh assignment.

Take a common full set over $L$, meshes of sizes tending
to zero in the sense of covering radius, and a countable
dense set of directions. The maxima are $1$-Lipschitz
in $\zeta$, hence convergence for fixed $L$ and mesh is
uniform over directions and the finitely many assignments.
For arbitrary $p$, round the frequent labels to the mesh
and ignore constraints on the smaller positive classes.
This changes $H_N$ by at most $|J|$ times the mesh radius
plus twice the proportion of times with a class of frequency
strictly between zero and $1/L$ in some slot. The latter
proportions have limits decreasing to zero by Birkhoff
on the base. This proves uniform convergence by the Cauchy
criterion. Continuity follows since at each $N$ only finitely
many coordinates of $p$ are used. Denote the limit by $H$.

\paragraph{Attainment.}
Fix any $p$. For every assignment extending $p$,
$\limsup_N\operatorname{Re}(\zeta M_N(a))\le H(p,\zeta)$.
To attain equality simultaneously, list a countable dense
family of directions with each repeated infinitely often.
At step $l$ choose an increasing prefix length so large
that the projection maximum in the current direction is
within $1/l$ of its limit and the previously assigned
zero-frequency classes together occupy less than $1/l$
of the prefix. Use a maximizing assignment on all fresh
classes there. The change from the maximum costs at most
$2/l$. Fill any remaining classes arbitrarily. This single
assignment gives equality on the dense family, hence on
the entire circle by the Lipschitz bound.

The diameter of a compact set of complex numbers is the
maximum of its widths in unit directions. Apply this to
the set of subsequential limits of the averages. At fixed
$p$ the largest possible diameter is therefore
$\max_\zeta(H(p,\zeta)+H(p,-\zeta))$. By continuity one
may maximize also over $p$. At length $N$ the same formula
with $H_N$ gives $D_N$. Uniform convergence proves
Theorem~\ref{thm:assignmentlimit}.

\paragraph{The sign formula.}
For $K=\{-1,1\}$ and $w=1$ this simplifies to
\[
          D_N=1-\min_{a:\,a=1\ {\rm on\ positive\ classes}} M_N(a).
\]
Indeed the absolute difference of two sign products is
one minus the product of their pointwise ratios. The ratio
assignment equals one on all positive classes. Comparing
the minimizing assignment with all plus gives equality.
Thus the exact diameter is obtained using only a sequence
of finite sign minimizations with prescribed positive
labels.

\paragraph{The full disk at prescribed frequencies.}
For $K$ the closed unit disk and $w=1$, the sharp lower
bound at the given probability table in
Theorem~\ref{thm:sharpassignments} is
\[
           \operatorname{diam}\{P(v):v\in\mathbb T^J\},
                \qquad \mathbb T=\{z\in\mathbb C:|z|=1\}.
\]
Indeed assign one to all positive classes and alternate
two maximizing phase vectors on fresh classes as before.
For sharpness take the walk and independent subset marks
from that theorem. In each finite optimization $D_N$
we may restrict all labels to the unit circle. The difference
is a polynomial in the finitely many labels, with shared
variables on the positive classes, so the maximum modulus
principle applies in each variable. Factor out the common
product of positive-class phases and divide the site
assignments by these phases. The same concentration argument
applies on any fixed finite mesh of the circle, using both
real and imaginary parts. Conditional on the walk there are
only $\exp(o(N))$ such assignments to visited sites.
Approximation on successively finer meshes gives the bound
simultaneously on all phase choices by telescoping, uniformly
in $N$. Thus both normalized averages are within $o(1)$ of
the convex hull of $P(\mathbb T^J)$, whose diameter equals
that of the original set. The finite-prefix formula gives
the asserted sharpness.

\subsection{One extra slot and the return within its class}
\label{sec:classprojection}

Return to the setting of Theorem~\ref{thm:positiveclasses}
with $k=r+1$. Put $w_n=\prod_{i\le r}f_i(T_i^n x)$,
$|f_i|\le1$. Use $\mathcal P=\mathcal P_k$ and write $C(n)$
for its class of $n$. Mark every time in a zero-frequency
class by $d_n=1$ and all other times by $d_n=0$. For a
given start put
\[
  L_N=\frac1N\sum_{\substack{C\in\mathcal P\\
                           {\rm freq}(C)=0}}
                   \left|\sum_{n\in C\cap[1,N]}w_n\right|.
\]
Only classes meeting the prefix contribute. For labels $a$
in the closed unit disk put $M_N(a)=N^{-1}\sum_{n=1}^N
w_na(C(n))$.

Use the compact space of triples of a partition (coded
by its pair comparisons), a binary mark path and a unit
disk path, all indexed by $\mathbb Z$. Write $U$ for their
simultaneous left shift, $W$ for the time-zero weight and
$d$ for the time-zero mark. On a stationary law advance
to the next time in the class of zero, wrapping the last
time to the first on a finite class. Denote this map by $R$.
For a stationary probability $\lambda$ define
\[
       Q(\lambda)=
          \int|\mathbb E_\lambda(dW\mid\mathcal I(R))|\,d\lambda .
\]

\begin{theorem}\label{thm:classprojection}
Assume $P(r)$. There is a single conull set of original
starts on which the empirical laws of the triples $(\mathcal P,(d_t),(w_t))$ under $U$
converge weakly to a stationary law $\lambda_x$ and the following holds
\[
 \max_a\ \lim_{l\to\infty}\sup_{m,n\ge l}|M_m(a)-M_n(a)|
                  =2\limsup_N L_N\ \le\ 2Q(\lambda_x).
\]
In particular if the indicated invariant projection vanishes
almost surely in the limiting laws, convergence holds
simultaneously for all assignments. Convergence of empirical laws alone is not the definition
of the conull set here. If the whole starting triple
itself has stationary law $\lambda$, then almost surely $L_N$
has a limit and
\[
            \lim_N L_N
       = \mathbb E_\lambda\big(
            |\mathbb E_\lambda(dW\mid\mathcal I(R))|
                                 \mid\mathcal I(U)\big)
       = Q(\lambda_x).
\]
\end{theorem}

\begin{proof}
Every monomial in finitely many weight entries and their
conjugates evaluated at time $n$ factors into $r$ bounded
readings at $T_i^n x$. Any finite test on the partition
and marks at this time can be included in the first
reading since the common factor advances by $S$. A countable
dense algebra of continuous tests and $P(r)$ give the first
claim. The partition and mark marginal is that of a typical
base trajectory, including the frequency interpretation of
its marks. Indeed Birkhoff gives its ergodic component,
which retains every fixed almost sure property almost surely.

At these starts the contribution of unmarked times converges
for every assignment by the finite truncations in the proof
of Theorem~\ref{thm:positiveclasses}. Here the discarded
times with frequency strictly between zero and $1/m$
have limiting proportions decreasing to zero. Thus only
the marked classes affect the tail diameter. Their
contribution is bounded in modulus by $L_N$. On a
subsequence approaching its upper limit choose prefixes
so that previously labeled marked classes occupy a
vanishing proportion, possible because only finitely many
have been labeled at each stage. On each fresh marked class
use the phase making its sum real nonnegative on this prefix,
with an additional sign alternating by stage. Fill unused
classes arbitrarily. This attains the stated diameter.

For the projection bound, as in Subsection~\ref{sec:classmatching},
the successor construction is
measure preserving and invertible modulo null sets. In fact
almost surely all infinite classes are unbounded in both
directions. For example, send one unit from each member of
an infinite class with a maximum to its maximum. Expected
incoming and outgoing masses at zero coincide by summing
over displacements and shifting. Since outgoing mass is at
most one, zero is almost surely no such maximum. Translate
and reverse to conclude. The successor permutation is
equivariant, so the images under $U^h$ of its displacement
pieces $h$ partition the space by predecessor displacement
$-h$. This proves the assertion, also on periodic orbits.

Take a subsequence realizing $\limsup L_N$. Append a disk
path constant on classes, with phases optimizing the marked
sum on each chosen prefix. Pass to a weak limit of the
augmented empirical laws. The new law is stationary, has
marginal $\lambda_x$, and its additional path is constant
on classes, a closed condition. Its time-zero label is
invariant under the lifted successor. Thus its conditional
expectation given the triple is $R$-invariant, since the
projection intertwines invertible measure-preserving maps.
Integrating the product of this label with $dW$ gives
$\limsup L_N$, at most $Q(\lambda_x)$.

In the stationary case the inner conditional expectation
in the theorem is the limit of the ordinary averages of
$dW$ along $R$ by Birkhoff. This description applies
simultaneously under $\lambda$ and almost every ergodic
component for $U$, since $R$ uses the same successor
permutation on each. The empirical laws are these
components almost surely. This gives the last equality.
The conjugate phase of that conditional expectation, taken
as one at zero, is an admissible label on every class along
a typical path by $R$-invariance and countably many shifts.
The $U$-averages of its product with $dW$ converge to the
indicated outer conditional expectation, since every
$U$-invariant event is $R$-invariant. This gives the
matching lower bound for $\liminf L_N$.
\end{proof}

\paragraph{Why genericity alone loses information.}
Even if all shifted continuous tests converge, the identity
$\lim_N L_N=Q(\lambda_x)$ can fail for a general path.
Consider the partition by sites $p_n$ of a two-sided simple
symmetric walk, as in Theorem~\ref{thm:sharpassignments}.
All marks are one. Independently give each interval
$[j^2,(j+1)^2)$, $j\ge1$, a fresh fair sign, used as
$w_n$ throughout that interval. Fill $n\le0$ with ones.
Almost surely the empirical law is the stationary walk
partition law times a fair choice of a constant sign path.
Indeed for each fixed window the fraction of terms crossing
a block boundary tends to zero. For bounded partition tests
the average without the sign converges by ergodicity of
the increments. For the signed average, condition on the
walk. The variance for tests bounded by one is at most
the largest block length divided by $N$, hence
$O(N^{-1/2})$. Use Chebyshev and Borel--Cantelli along
$N=l^4$ and interpolate by boundedness. A countable set
of cylinder tests suffices. Thus the limiting law has $Q=1$.

Yet $L_N\to0$ almost surely. Write $B_a=\sum_{n=1}^N 1_{p_n=a}w_n$. Independence between block signs and the
bound $\Pr(p_m=p_n)\ll(1+|m-n|)^{-1/2}$ give
\[
    \mathbb E\sum_a |B_a|^2
        \ll N \sum_{h\le 2\sqrt N+1}(1+h)^{-1/2}
        \ll N^{5/4}.
\]
The expected number of visited sites is $O(\sqrt N)$
by the $L^2$ maximal inequality for the walk
(or by reflection). Cauchy--Schwarz gives
$\mathbb E L_N\ll N^{-1/8}$. Apply Markov and
Borel--Cantelli on $N=l^{16}$ and use
$|N L_N-M L_M|\le|N-M|$ for interpolation.
This example concerns a general weight path. We make
no claim of realizing it by fixed commuting observations
at typical starting points.

\subsection{Exact projection formula for two unrestricted inputs}
\label{sec:classattain}

The upper bound of Theorem~\ref{thm:classprojection}
is always attained when $r=2$. More generally let $r\ge2$,
assume $P(r)$ and consider a standard factor $(Z,\zeta)$
containing $B$ on which the first $r$ maps all induce
the same motion $S_Z$. Write $\mu_z$ for the conditional
law given $z$. Suppose for bounded measurable $g_i$ that
\begin{equation}\label{eq:classproductlaw}
 \lim_N \int\frac1N\sum_{n=1}^N\prod_{i=1}^r g_i(T_i^n x)\,d\mu(x)
        = \int\prod_{i=1}^r g_i(x_i)\,d\eta,
 \qquad \eta=\int\mu_z^{\otimes r}\,d\zeta(z).
\end{equation}
For $r=2$ take $Z=\mathcal I(T_1T_2^{-1})$, which
contains $B$. The maps agree on it by definition and
commutation. The identity follows by changing variables
by $T_2^n$ and applying the mean ergodic theorem to the
ratio, as in \cite[(15.2)]{GoelCommon}.

\begin{theorem}\label{thm:classattain}
In the one-partition setting of Theorem~\ref{thm:classprojection},
under \eqref{eq:classproductlaw} and $P(r)$, almost surely
\[
          \lim_N L_N=Q(\lambda_x).
\]
In particular, with two arbitrary bounded inputs this holds
unconditionally, even without stationarity of the joint
starting law. The maximum tail diameter for disk labels
is $2Q(\lambda_x)$.
\end{theorem}

\begin{proof}
On the relative product with law $\eta$ use the motion
$U_0=\prod_{i=1}^r T_i$ acting coordinatewise.
It preserves $\eta$ by conditional transport. Read the
partition and marks from the common factor $B$, and the
weight from $W_0=\prod_i f_i(x_i)$ and its translates.
The law $\nu$ of this triple is $\int\lambda_x\,d\mu(x)$.
Indeed use \eqref{eq:classproductlaw} for the same
determining tests as in Theorem~\ref{thm:classprojection}
and bounded convergence. We have
\[
                       Q(\nu)=\int Q(\lambda_x)\,d\mu(x),
\]
by writing each $Q$ as the limit of the integrals of
absolute values of finite successor averages of $dW$
and applying bounded convergence.

Write $h(b)$ for the signed integer displacement to the
class successor at zero, with the same wrapping convention.
On the individual spaces set $R_i x=T_i^{h(\pi x)}x$.
These are probability automorphisms by the permutation
argument in Theorem~\ref{thm:classprojection}. They induce
the same successor motion $R_Z$ on $Z$. Hence their
coordinatewise product preserves $\eta$ and induces $R$
on the triple. Pull back the conjugate phase of
$\mathbb E_\nu(dW\mid\mathcal I(R))$ to a bounded
invariant function $K$ on this relative product, using
one at zero. In particular
\[
                    \int d W_0 K\,d\eta=Q(\nu),
\]
with the mark read at the common base.

\paragraph{Invariant approximations valid at original starts.}
An identity holding $\eta$-almost everywhere need not be
valid on the actual tuples $(T_i^n x)_i$. We approximate
$K$ by kernels for which invariance holds on all products
of good marginal points over a good common $z$.

Fix $0<\delta<1$. On each fiber regard $K_z$ in turn as a
Hilbert--Schmidt kernel from all coordinates except $i$
to the $i$th coordinate, acting by integration against
the input without conjugation. Write $A_{i,z}$ for this
operator. Project the $i$th variable onto the spectral
space of $A_{i,z}A_{i,z}^*$ for $[\delta^2,\infty)$.
These spaces have ranks at most $\delta^{-2}$ and are
transported by $R_i$ because $K$ is invariant. Measurable
spectral calculus and Gram--Schmidt give measurable
orthonormal frames on the rank pieces, as in
Section~\ref{sec:fiberreturns}. Each unit vector there
has an essentially bounded representative of bound
$\delta^{-1}$. Indeed it is $A_{i,z}v$ for some $v$
of norm at most $\delta^{-1}$ by the cutoff, and the rows
of the kernel have norm at most one.

Apply all $r$ projections to $K_z$. They commute as they
act on different tensor coordinates. Their product applied
to $K$ tends to $K$ in $L^2(\eta)$ as $\delta\downarrow0$.
For a single mode the squared error is the sum of the
discarded squared singular values, tending to zero on
each good fiber and bounded by one. Telescope and integrate.
The projected kernel remains invariant. Write it explicitly
in the products of frame entries with the fiber Fourier
coefficients as functions of $z$. There are boundedly many
terms for fixed $\delta$ and each coefficient has modulus
at most one. Take zero when a rank is zero.

The frames at $R_i x_i$ equal the frames at $x_i$
multiplied by unitary matrices depending only on $z$,
outside individual marginal null sets. After this change of
basis the coefficient tensors at $R_Z z$ and $z$ agree
by invariance and orthonormality for almost every $z$.
This is an equality of finite arrays. Substitution thus
gives pointwise invariance of the explicit sum for
\emph{every} tuple of good marginal points above each good
$z$. Project its value onto the closed unit disk to get
$K_\delta$. This preserves the invariance just obtained
and convergence in $L^2$.

\paragraph{Evaluation and comparison.}
Use countably many cutoffs decreasing to zero. For almost
every original $x$, at every integer $n$ the points
$T_i^n x$ have common factor point $S_Z^n z$ and satisfy
all the preceding marginal and base requirements.
Consequently $K_\delta((T_i^n x)_i)$ is constant on each
class of the starting partition. Indeed applying the
$R_i$ advances the common time to the successor in that
class. These values are admissible labels.

On these tuples and $\eta$-almost surely, $K_\delta$
is uniformly approximable by finite sums of bounded
separated tests. Use polynomial approximation in the real
and imaginary parts of the bounded finite sum before
clipping, reading coefficients in $z$ from the first
coordinate. The same applies after multiplication by
$dW_0$. Hence its ordinary averages at actual starts
converge almost surely by $P(r)$, with limiting integral
$\int dW_0 K_\delta\,d\eta$ by \eqref{eq:classproductlaw}.
Their real parts are bounded above by $L_N$, so
\[
   \int\liminf_N L_N\,d\mu
      \ \ge\ \lim_{\delta\downarrow0}\Re\int dW_0 K_\delta\,d\eta
      \ =\ Q(\nu).
\]
The opposite inequality for the integrated upper limit
follows from Theorem~\ref{thm:classprojection} and the
mixture formula above. Since the pointwise upper bound
has integral $Q(\nu)$, equality holds almost surely.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}